\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,top=25mm,bottom=25mm,left=28mm,right=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns}
\definecolor{ink}{HTML}{182C42}
\definecolor{sea}{HTML}{006B70}
\definecolor{rust}{HTML}{9C441F}
\definecolor{linkblue}{HTML}{193F6A}
\usepackage[colorlinks=true,citecolor=sea,linkcolor=linkblue,urlcolor=linkblue,bookmarksnumbered,bookmarksopen=false]{hyperref}
\usepackage{fancyhdr}
\hypersetup{bookmarksdepth=2,pdfdisplaydoctitle=true}

\setlist[enumerate]{leftmargin=*,topsep=4pt,itemsep=2pt}
\setlist[itemize]{leftmargin=*,topsep=4pt,itemsep=2pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\im}{im}
\newcommand{\A}{\mathfrak A}

\newcommand{\C}{\mathcal C}

\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\CC}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\VecCat}{\mathrm{Vec}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\FF}{\mathbb F_2}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\articlefront}[2]{%
\thispagestyle{plain}
\begingroup\centering
{\LARGE\bfseries\color{ink}#1\par}
\vspace{.8em}
{\large #2\par}
{\small School of Physics, Sun Yat-sen University\quad
\href{https://orcid.org/0009-0001-4551-8490}{ORCID 0009-0001-4551-8490}\par}
\endgroup
\vspace{.45em}}

\newcommand{\runningtitle}{Witt triviality}
\hypersetup{pdftitle={Witt triviality of two-dimensional commuting-projector models},pdfauthor={Dehao Lin}}
\begin{document}
\articlefront{Witt triviality of two-dimensional\\[2pt]commuting-projector models}{Dehao Lin}
\begin{abstract}
Suppose a periodic two-dimensional commuting-projector model is
frustration free on all large compatible square tori. Under local
indistinguishability and a buffered equality of reduced supports on
squares, the complete finite-statistics category of physical cone
sectors of the plane vacuum is modular and Witt trivial.
Transport from finite punctures gives all simple sectors. Two
intersecting rings invert the matrix of normalized double-exchange traces.
A cut gives an algebra of endpoint preparations. Two paths around
a gap measure which pairs can be prepared separately. Testing a
vacuum pair next to a variable preparation determines the full
multiplicity matrix and identifies the category as an ordinary
Drinfeld center. A range-one surface code with a fixed ray defect
has torus regularizations passing both tests up to half the side
length. On the plane it has just two simple sectors. Even its
fusion category cannot be a center.
\end{abstract}

\section{The bulk question}\label{s:intro}
A string net starts from a fusion category of labels and has bulk
particles described by its center. The inverse question starts from
commuting local checks on spins. Which part of this description follows
from the checks and the ground space alone? Chien-Hung Lin and Michael Levin posed the
problem of going beyond string nets with commuting projectors
\cite[Sec.~XI]{CHLL}. The Witt obstruction also occurs in the study of
surfaces of three-dimensional systems \cite{Shirley}. Here we obtain the
center directly from the physical transport of charges.

\subsection{Microscopic hypotheses}
Work on the oriented plane, with the positive orientation of the
ordered coordinate axes. After one fixed finite grouping, the spin
algebra is the norm completion $\A$ of
$\A(B)=\bigotimes_{x\in B}B(h_x)$, $B\subset\Z^2$ finite.
On infinite sets $\A(B)$ denotes the norm closure of the local union.
All site dimensions are finite and bounded. A check $P_j$ is the
orthogonal projection onto the passing subspace of a local term
$1-P_j$. The checks commute, have diameter at most an integer $r$ in the sup
metric and have bounded incidence. The sites and checks have finitely
many translation types under a full-rank lattice of periods.

A square torus of side $L$ is compatible if both $L$-fold coordinate
translations are periods. Its Hamiltonian $H_L$ contains the actual
descended terms, with their multiplicities. Write $P_L$ for the product
of all the passing projections, $\G_L=\operatorname{ran}P_L$, and $P_B$
for the product of the checks supported in $B$, extended by identities
as needed. On \emph{every} sufficiently large compatible torus suppose
$P_L\ne0$. There are constants $c>0$ and $b_0<\infty$ independent of
$L$ such that at every placement of a contractible coordinate square
$K$ of side at most $cL$, with $K^+$ its $b_0$-enlargement,
\begin{subequations}\label{b:e:tqo}
\begin{align}
 P_L O P_L &= z_L(O)P_L \quad (O\in\A(K)),\label{eq:tqo1}\\
 \ker\Tr_{K^+\setminus K}P_{K^+}&=\ker\Tr_{K^c}P_L .
 \label{eq:tqo2}
\end{align}
\end{subequations}
We may decrease $c$ to keep the enlarged squares embedded. These are
the square TQO-1 and TQO-2 conditions of Bravyi, Hastings and
Michalakis \cite{BHM}. The second compares \emph{supports} of two
reduced positive matrices. We derive all bounds on the ranks of the
closed codes below.

Fix a specified pure frustration-free plane state $\omega$ obtained
as a local limit of torus ground states. Denote its GNS triple by
$(\pi_0,\HH_0,\Omega)$. A nonzero nondegenerate representation $\pi$
is selected when
\[
 \pi|_{\A(C^c)}\simeq\pi_0|_{\A(C^c)}
\]
unitarily for every translated straight cone $C$, in every direction
and for every opening strictly between $0$ and $2\pi$. We allow all
bounded Hilbert-space intertwiners. We use fusion of disjoint
localizations, counterclockwise exchange and the additive and
projection completions. A finite-statistics object admits bounded
conjugate maps satisfying both snake identities. Write $\C_\omega$
for the resulting finite-statistics category. We construct these
operations below, including formal finite sums in the scalar case.

\begin{theorem}[The physical center]\label{th:main}
The category $\C_\omega$ is a unitary braided fusion category. Its transparent objects
are precisely the finite sums of the simple vacuum. With its canonical unitary
ribbon structure it is modular. A cut of the physical plane gives a
connected commutative separable algebra $A$ with
\begin{equation}\label{p:eq:target}
     \FPdim(A)^2=\FPdim(\C_\omega),\qquad
     \C_\omega\simeq_{\rm br} Z(\C_{\omega,A}).
\end{equation}
Here $\C_{\omega,A}$ is the unitary fusion category of right
$A$-modules. The equivalence is unitary and uses the unitary realization
of the ordinary Drinfeld center. In particular $A$ is a
\emph{Lagrangian algebra} and $\C_\omega$ is Witt trivial.
\end{theorem}

Write $\one$ for the tensor unit and $\VecCat$ for finite-dimensional
Hilbert spaces with their usual exchange. In a unitary fusion category
we use $d_X=\FPdim(X)$, the positive spherical trace
$\Tr_X(1_X)=d_X$ and the global dimension $\sum_x d_x^2$, with $x$
running over the simples. Juxtaposition of objects denotes tensor
product. In a composite $fg$ we apply $g$ first. Inner products
are linear in the second variable.

\subsection{Two measurements of a moving charge}
Explicit charge operators alone leave a completeness question.
Could other representations pass all the exterior tests? We start
in an arbitrary selected representation. Applying the criterion on
two exteriors shows that vectors passing all but finitely many
checks span a dense subspace. Sections~\ref{s:disks}--\ref{s:charges}
identify the matrices on these finite punctures. In
Section~\ref{s:statistics} we carry a charge to infinity and bring
the matrices back along the same path. Their limits give \emph{all}
bounded intertwiners, with the physical sense of exchange.
\par
For the Levin--Wen models \cite{LW}, Bols and Kj{\ae}r classify the
irreducible sectors in their realization \cite{BKI} and compute the
fusion and braiding of explicit representatives. Their identification
of the full category uses bounded spread Haag duality
\cite[Thm.~1.1, Remark~2.10]{BKII}. We derive this duality from the
square conditions in Proposition~\ref{pr:spread}.

We use the resulting category in two experiments.
In Section~\ref{s:transparent} a detector on one ring is cut into
two arcs. Taking a charge $a$ past opposite sides of a junction
leaves a double exchange with the charge $x$ read by a second
ring (Proposition~\ref{pr:inverse}).
If $S_{xa}$ is the spherical trace of this exchange, the readings
$F_{bx}$ of the two rings satisfy
\[
       \sum_x F_{bx}\,\frac{S_{xa}}{d_xd_a}=\delta_{ba}.
\]
A transparent simple would give the vacuum column, so it must be the vacuum.

For the second experiment cut the plane, retaining every spin
on the lower side. Write $H(t)$ for the space of ways to prepare a
charge $t$ there. Sections~\ref{s:wall}--\ref{s:prepare} construct
these spaces and their product, represented by the algebra $A$.
In Proposition~\ref{th:gap} two routes around a gap measure the
projection onto pairs that can be prepared separately. Apply this
measurement to a vacuum pair accompanied by a variable preparation.
The first experiment allows us to sum out the vacuum pair. For
one fixed gap, Theorem~\ref{th:matrixgap} gives the matrix
$(d_A d_t/\sum_x d_x^2)1_{H(t)}$ on each multiplicity space.
Its trace is the probability of $t$. Summing these probabilities
and using $\sum_t d_t\dim H(t)=d_A$ gives $d_A^2=\sum_x d_x^2$.
Section~\ref{ss:free} identifies the ordinary center in
\eqref{p:eq:target}.

Theorem~\ref{r:t:main} tests the period hypothesis on the same ambient
spin plane. A fixed magnetic slit can absorb a single flux.
The flux therefore belongs to the vacuum sector, yet the support
needed to remove it grows with its distance from the slit.
The uniform local replacements used at the annulus fail. In
some directions cone duality fails even at every finite spread.

\section{Finite tests and erasure}\label{s:disks}
\subsection{Products of passing projections}
Omitting a check leaves its spins in place and imposes no condition
on its eigenvalue. All other checks are \emph{retained}. Their joint
$+1$ space is the \emph{passing space}. On an open region impose
only the retained checks fully supported there. An \emph{invariant}
matrix commutes with the retained checks individually. For a
region $B$, $P_B$ imposes its internal checks. For a subspace
$K$, $P_K$ is the orthogonal projection onto $K$.

On disjoint physical regions $K_1,\ldots,K_m$, a matrix invariant
under the retained checks is a sum of products $a_1\cdots a_m$
in which each $a_i$ commutes with every retained check missing
the other regions. Indeed, expand in independent matrix coordinates
on the other factors and commute such a check through the expansion.
The coefficients on $K_i$ lie in its indicated local commutant.
Applying this to each factor puts the original matrix in the tensor
product of these commutants. Thus only checks touching more than
one region can be disturbed by an individual coefficient.

For a finite set of sites $X$, let $J(X)$ index the retained checks
meeting it. Their passing flag and their joint spectral projections
are
\[
 s_X=\prod_{j\in J(X)}P_j,\qquad
 s_\sigma=\prod_{j\in J(X)}P_j^{(\sigma_j)},\qquad
 P_j^{(+)}=P_j,\quad P_j^{(-)}=1-P_j .
\]
For $x\in\A(X)$ the pinching
$\mathscr P(x)=\sum_\sigma s_\sigma x s_\sigma$ is invariant.
It enlarges the support by at most $r$ and is unchanged if disjoint
checks are included. On the passing space $K$ of any representation
only the term $s_X x s_X$ contributes. Thus
\begin{equation}\label{eq:pinch}
             P_K\pi(x)h=\pi(\mathscr P(x))h,\qquad h\in K .
\end{equation}
The same formula holds in every joint eigenspace with the
same map $\mathscr P$. If no retained check meets both $U,V$,
then
\[
           P_K x_Ux_VP_K=P_K x_U P_K x_V P_K.
\]
The checks meeting $V$ commute through $x_U$, and all others
already fix $x_VP_K$. Thus separated correctable sets are
jointly correctable, as in \cite[Lemma~10]{HP}. Here
\emph{correctable} means scalar compression of every supported matrix.

\filbreak
\begin{lemma}[Buffered square erasure]\label{lem:erase}
There is a constant $b$ such that for every plane square $K$ and
$x\in\A(K)$,
\[
            P_{K^{+b}}xP_{K^{+b}}=\omega(x)P_{K^{+b}}.
\]
Here $K^{+b}$ adds $b$ lattice layers. The plane frustration-free state
is unique. It has product expectations on finite supports with no
common touching check.
\end{lemma}
\begin{proof}
Use all checks and put $D=K^{+r}$. Choose a compatible torus so
large that $D$ satisfies both square tests and its buffer embeds.
By \eqref{eq:pinch} and \eqref{eq:tqo1}, the invariant
$y=\mathscr P(x)-z_L(x)1$, supported in $D$, annihilates $P_L$.
For any projection $P$ on a system containing $D$,
\[
       yP=0
       \ \Longleftrightarrow\
       \Tr_D\!\big(y^*y\,\Tr_{D^c}P\big)=0
       \ \Longleftrightarrow\
       \operatorname{ran}(\Tr_{D^c}P)\subseteq\ker y .
\]
Here the complement is taken in the system in question. Applying
\eqref{eq:tqo2} to $D$ therefore gives $yP_{D^+}=0$
\cite[Cor.~2.1]{BHM}. Compressing $x$ to this open code restores
the same scalar by \eqref{eq:pinch}. We can take $b=r+\lceil b_0\rceil$.

The open code is nonzero since the closed code passes its tests.
It determines the scalar independently of $L$. Thus all choices of
torus ground states converge locally to the same state $\omega$.
Every frustration-free plane state has these marginals and the
singleton face is pure. For the product assertion insert the closed
projector between the two factors as above and take the local limit.
\end{proof}

\subsection{Counting the two coefficient spaces}\label{sec:ranks}
The unknown number of charge types and the dimensions of their
multiplicity spaces enter the same estimate. The two sides of a
matrix inclusion give opposite bounds on the ranks of the same
vectors. Throughout the paper the compression of a set of operators
to a subspace means restriction of its matrix entries. Its image
need not be an algebra.

\begin{lemma}[Two support ranks]\label{lem:cuts}
Let $N\subset M$ be finite-dimensional unital $C^*$-algebras acting on a
Hilbert space $\HH$. Let $D=(d_{b\alpha})$ be their inclusion
matrix, so $d_{b\alpha}$ counts copies of the simple $N$-space
$V_\alpha$ in the defining space of block $b$ of $M$.
On a nonzero closed $K\subset\HH$ let
a finite-dimensional $\mathcal L=\bigoplus_u B(U_u)$ act faithfully and unitally.
Let $p_t\in\mathcal L$ be nonzero orthogonal projections summing
to one, and $R=(r_{ut})$ their ranks on the $U_u$. Suppose that
\[
   P_KN|_K\subseteq\sum_t\CC p_t,\qquad
   P_KM'|_K\subseteq\mathcal L'.
\]
The commutants are taken on $\HH$ and $K$, respectively. Then
\begin{equation}\label{eq:rank-transfer}
              \|R\|_{2\to2}\le\|D\|_{2\to2}.
\end{equation}
In particular, for scalar compression of $N$,
$\dim_\CC\mathcal L\le\|D\|_{2\to2}^2$. If $\mathcal L=B(K)$,
then $\sum_t(\rank p_t)^2\le\|D\|_{2\to2}^2$.
\end{lemma}

\begin{proof}
Write the physical decomposition as
\[
 \HH=\bigoplus_b\left(\bigoplus_\alpha V_\alpha\otimes
                 \CC^{d_{b\alpha}}\right)\otimes W_b .
\]
The left and right actions are $N$ on the $V_\alpha$ and
$M'$ on the $W_b$. Take one copy of each $U_u$ in $K$ and choose
an orthonormal basis $\xi_{uti}$ of it adapted to the $p_t$.
There are $r_{ut}$ choices of $i$.

For $n\in N$, the first compression assumption gives
\[
 \langle\xi_{uti},n\xi_{v s j}\rangle
   =\delta_{uv}\delta_{ts}\delta_{ij}\,\varphi_t(n).
\]
For $w\in M'$ the same formula holds with a state $\psi_u(w)$
depending only on $u$. Indeed, within each $\mathcal L$-block we
selected one copy, and its commutant acts on the multiplicity
coordinate. Apply these identities also to $n^*n'$ and $w^*w'$.
The cyclic spaces of the listed vectors under $N$ are mutually
orthogonal, and so are those under $M'$.

Let $P_{\alpha t}$ be the rank of the $V_\alpha$ density of
$\varphi_t$, and $Q_{bu}$ the rank of the $W_b$ density of $\psi_u$.
These are the ranks of the unnormalized block marginals. Both
are finite, even for infinite $W_b$, by the Schmidt decomposition.
At fixed $u$ each vector $\xi_{uti}$ generates $P_{\alpha t}$
copies of $V_\alpha$ under $N$. Together they can use only the
common right supports of dimensions $Q_{bu}$. At fixed $t$ count
copies of $W_b$ generated by $M'$ inside the common left supports.
The two counts give, respectively,
\[
 \sum_t P_{\alpha t}r_{ut}\le\sum_b d_{b\alpha}Q_{bu},
 \qquad
 \sum_u Q_{bu}r_{ut}\le\sum_\alpha d_{b\alpha}P_{\alpha t}.
\]
Thus $PR^{\mathsf T}\le D^{\mathsf T}Q$ and $QR\le DP$
entrywise. Since the entries are nonnegative,
$PR^{\mathsf T}R\le D^{\mathsf T}DP$.
Take a nonnegative maximizing unit eigenvector $x$ of
$R^{\mathsf T}R$ (absolute values can only increase its Rayleigh
quotient). Every column of $P$ is nonzero, so $Px\ne0$.
Pair the inequality applied to $x$ with $Px$ to obtain
\eqref{eq:rank-transfer}. The special cases use one column and one
row, respectively.
\end{proof}

If only the represented images of $M,N$ act, discard the absent rows
and columns of $D$. This cannot increase its norm. The second
commutation hypothesis holds whenever the matrices of $\mathcal L$
lift to elements of $M$ reducing $K$. In particular, divide the spins
as $E,S,J$ and take $M=B(h_S\otimes h_J)$ and $N=B(h_S)$ with
their implicit identities. If $S$ compresses scalarly and the
compressed $E$-matrices commute with $\mathcal L$, then
\begin{equation}\label{eq:geometric}
                \dim_\CC\mathcal L\le(\dim h_J)^2 .
\end{equation}
The same conclusion holds with an arbitrary multiplicity for the
physical matrix algebra, provided that the full complementary
commutant is used.

\paragraph{Removing a set of spins.}
Here is one local operation for two purposes. We will read a
charge on a surrounding strip and clear long strips near a cone.
The normalization is that of transpose recovery
\cite[Eq.~(4)]{Transpose}, \cite[(15), Cor.~3.4]{BKKInfinite}.
We need to use only the checks touching the erased set.

\begin{lemma}\label{lem:collar}
For finite $I$ let $q$ be the product of retained checks meeting
$I$, and $J$ their sites outside $I$. There is a completely
positive contraction $R_I$ acting just on $I\cup J$ and erasing
$I$ from the support. In any representation with joint passing
projection $Q$, suppose $x$ reduces $Q$ and its restriction
commutes with $Q\A(I)Q$. Then $R_I(x)Q=xQ$, also for $x^*$.
\end{lemma}
\begin{proof}
Average conjugation over the clock and shift powers $u$ on $I$,
including the identity. The average $\tau(y)=\mathbb E_u\,uyu^*$
replaces the $I$ factor by its normalized trace times one. Put
\[
     z=\tau(q),\qquad a=\tau(qxq),\qquad
     R_I(x)=z^{-1/2}a z^{-1/2}
\]
with inverse zero on the kernel. This completely positive
map is tensored with the identity map outside $I\cup J$.
Every output has the form $1_I\otimes y$, and the image of
$1$ is the support projection of $z$. Let $p$ impose all remaining
retained checks, so $Q=pq$. Then $p$ commutes with $u,q$ and
with $qxq$ since $p qxq=Qxq=xQ=qxQ=qxq p$. Consequently
$p$ commutes with $z,a$ and $zp=\tau(Q)$, $ap=\tau(QxQ)$.

In the middle step below commute $QxQ$ past $Qu^*Q$ on the code.
\[
 aQ=\mathbb E_u\,u(QxQ)(Qu^*Q)
    =\mathbb E_u\,u(Qu^*Q)(QxQ)=zxQ.
\]
Averaging the two ends once more gives $azp=zap$, since
$a,z$ commute with the averaging unitaries. On $p$ we can
therefore move both inverse square roots to the left. Moreover
$\tau(Q)$ dominates a positive multiple of $Q$ by the identity
term. Since $xQ$ has range in $Q$,
\[
 R_I(x)Q=z^{-1}aQ=1_{(0,\infty)}(z)\,xQ=xQ .
\]
Only the finite matrix $z$ on $J$ is inverted.
\end{proof}

\paragraph{The closed torus.}
Choose $q=\max(4,\lceil2/c\rceil)$. On a coordinate circle take the
union $W$ of $q$ bands of width $r+1$ starting at $\lfloor jL/q\rfloor$
and its $r$-neighborhood $W'$. For large $L$ put
\[
 E=W^c\times W^c,\qquad
 S=\big(W\times(W')^c\big)\cup\big((W')^c\times W\big).
\]
Each set is a union of mutually more than $r$-separated rectangles
of side at most $\lceil L/q\rceil\le cL$. In the second set the
trimming separates the perpendicular strips. Each union is
correctable by \eqref{eq:tqo1} and check insertion. The remaining
set $J$ lies in $W'\times W'$, with at most $q^2(3r+1)^2$ sites.
Apply \eqref{eq:geometric} to $K=\G_L$ and $\mathcal L=B(K)$.
We obtain the uniform bound
\begin{equation}\label{b:p1:rank}
                  \rank P_L\le\dim h_J\le g
\end{equation}
for a constant $g$. This is the grid argument of Bravyi,
Poulin and Terhal \cite{BPT} with the square scale in
\eqref{eq:tqo1}.

\paragraph{Passing states and finite witnesses.}
We will need to use a relation in a disk even when its exterior
carries defects. For a retained family on the plane or a half-plane,
let $\mathcal I$ be the union of the finite local algebras of
invariant matrices. A finite box \emph{witnesses} a relation if it
holds on every vector passing the retained checks in that box.
Take the quotient by the ideal of
$x\in\mathcal I$ with $xQ_U=0$ for some finite box $U$, where $Q_U$
is the product of retained checks supported there. The ideal is
two-sided and self-adjoint by commutation. The kernel in each fixed
local algebra stabilizes since its increasing subspaces are finite
dimensional. A single box thus witnesses every relation on a fixed
footprint. Let $B$ be the completion of the increasing finite
quotient images. We use such quotients for families admitting a
passing state.

Every retained check becomes the identity in $B$. The map on
local spin matrices
\[
          \A\longrightarrow B,\qquad
          a\longmapsto\Theta(a)=[s_Xa s_X]=[\mathscr P(a)]
          \quad (a\in\A(X))
\]
is thus independent of the choice of $X$. Using a common $X$ for
a matrix of entries shows complete positivity. Since $\Theta(1)=1$,
it extends by continuity. On invariants it is the quotient
homomorphism. For general $a,b$ we must compress the product $ab$
as a whole, since the intermediate state may violate a check.
\par
Let $\Gamma:\A\to B(\mathcal H)$ be a unital completely
positive map multiplicative on the local invariants. Their images
preserve the common passing space $K$ of the projections
$\Gamma(P_j)$. On $K$ they kill the finite invariant kernel, so
they induce a representation $\beta$ of $B$. The touching
projections belong to the multiplicative domain, giving
\begin{equation}\label{eq:measured-face}
 P_K\Gamma(a)|_K=\Gamma(s_Xa s_X)|_K=\beta(\Theta(a)).
\end{equation}
In the GNS representation of a passing state its cyclic vector
lies in $K$. Thus every such state factors through $\Theta$, and
conversely each state of $B$ gives a passing state. Restriction to
the dense invariant images gives the inverse.
A pure quotient state extends to a pure physical state, since
the passing states form a face.

\paragraph{Lifting a matrix with prescribed input and output.}
Call a projection prescribing a local input or output a \emph{flag}.
For example, one can require an omitted check to pass again.
For a quotient $\pi:D\to L$ of a finite local invariant algebra
take the $*$-section $j$ on its surviving simple summands, with
central unit $d=j(1)$. A lift $j(T)$ acts by zero on the discarded
summands, so $j\pi(b)=db$ for $b\in D$. Include the actual
flags $q_0,q_1$ in $D$ before choosing this section. Then
\begin{equation}\label{eq:finite-flag}
                   j\bigl(\pi(q_1)T\pi(q_0)\bigr)=q_1j(T)q_0 .
\end{equation}
In particular a quotient unitary $u$ lifts to the physical unitary
$j(u)+1-d$. A witnessing box will also be called a \emph{certificate}.
One box works for every invariant relation with fixed support and
omissions, by the kernel stabilization above. If the relation
requires an input flag, apply this assertion to the difference
multiplied on the \emph{right} by the flag. Coefficients may vary
from one period translate to another. The box can still be
translated unchanged, and spectators outside it are unrestricted.

\section{Punctures, markers and spectators}\label{s:charges}
In an irreducible plane representation $\pi_t$ let
\[
 K_{t,S}=\Big(\bigwedge_{j\notin S}\pi_t(P_j)\Big)\HH_t .
\]
Call $t=[\pi_t]$ a \emph{type} if $K_{t,S}\ne0$ for some finite $S$.
At this point we impose no exterior criterion on $\pi_t$. The index
$t$ specifies a representation, whereas a \emph{syndrome} fixes the
check eigenvalues, including those in $S$. A single type may have
many vectors of the same syndrome. Write $L_S$ for the invariant
quotient with $S$ omitted.

\begin{proposition}\label{pr:def}
For omissions in $s$ squares of radius $a$, the invariant quotient is
\begin{equation}\label{eq:def}
                    L_S=\bigoplus_{t:K_{t,S}\ne0} B(K_{t,S}),
\end{equation}
with dimension bounded in terms of $s,a$ and the interaction. A single finite local invariant section realizes all its matrices.
\end{proposition}
\begin{proof}
Surround the omissions by $D=[-n,n]^2$ and let $K$ be the
code on $U=[-4n,4n]^2$ with these omissions. In each coordinate
shade the bands of half-width $a+2r+2b+4$ at the hole centers and
at both ends of $D$. Fill gaps of width at most $10(r+b+1)$.
The number and widths of the bands are bounded in terms of $s,a$
and the fixed microscopic constants. The unshaded rectangles $M$
are jointly correctable. Each fits inside a square in $U$ with its
buffer avoiding every omission. Keep the longer projection and
extend in the other coordinate. The retained projection is already
separated from all hole coordinates in its direction. Apply
Lemma~\ref{lem:erase} and check insertion.

Use the same argument on strips where just one coordinate is in
a band, keeping the other projection. Put strips shorter than the
band width into $J$, along with band intersections and a trim of
$2r+b+2$ at each end of every strip. The remaining strips $S_0$
are mutually more than $r$ apart and jointly correctable. Thus
$D=M\sqcup S_0\sqcup J$ with bounded $|J|$.

Let $\mathcal L$ be the image on $K$ of the invariant algebra in
$D$. Put $F=U\setminus D$. No retained check meets both $M$ and
$F$. For $x$ on $M$ and $y$ on $F$, check insertion gives
\[
     P_Kxy|_K=(P_K x|_K)(P_Ky|_K)=\omega(x)P_K y|_K .
\]
Thus compression of the full complementary algebra on $M\cup F$
gives just the compressed $F$-matrices. These commute with
$\mathcal L$ since the invariants in $D$ reduce $K$ and commute
with $y$ before compression. In \eqref{eq:geometric} use
$E=M\cup F$, the correctable set $S_0$ and the bounded remainder
$J$. This gives $\dim_\CC\mathcal L\le(\dim h_J)^2$. The invariant image in
the plane quotient is a quotient of this image. Increasing $n$
now exhausts it, so it stabilizes in a finite box.

For nonzero $h\in K_{t,S}$, irreducibility gives
$\overline{\pi_t(\A)h}=\HH_t$. Compressing this orbit by
\eqref{eq:pinch} gives $\overline{L_Sh}=K_{t,S}$. Thus the
finite algebra acts there irreducibly, as a full matrix block
with multiplicity one. Every block occurs by pure extension of
a vector state. Conversely, corresponding vectors in two
realizations of the same block agree on all local matrices by
\eqref{eq:pinch}. Cyclicity makes the representations equivalent.
\end{proof}

We can also read the type just outside a square containing the
holes. Here the same check insertion explains both localization
and the bound on the number of types.

\begin{proposition}\label{pr:types}
There are finitely many types. They have distinguishing effects
on shells of fixed width at every sufficiently large radius about
a common omission. A finite-index period lattice fixes all types
individually.
\end{proposition}
\begin{proof}
For any finite list use the direct sum $\pi=\bigoplus_t\pi_t$,
let $S$ be the union of the witnessing omissions, and put
$K=\bigoplus_t K_{t,S}$, $Q=P_K$. Surround $S$ and a section of
$L_S$ by a square $I$ of any sufficiently large radius $R$. Let
$J$ be the sites outside $I$ of retained checks touching $I$.
The central type projections have orthogonal lifts $x_t$ in
$I$ by the section. Their restrictions commute with $Q\A(I)Q$
by the direct sum. Thus $R_I(x_t)$ on $J$ from
Lemma~\ref{lem:collar} still have the required values on $K$.
They sum to at most one. Dephasing by \eqref{eq:pinch} gives
invariant effects $Z_t$ with the same properties, enlarged by
just one range and still clear of the holes.

Take one unit vector $\xi_t$ per type in $K$ and let $K_0$ be
their span. Set $E_t=R_I(x_t)$. For $Y\in\pi(\A(J))'$ and $s\ne t$,
\[
 \langle\xi_t,Y\xi_s\rangle
     =\langle\xi_t,Y E_t\xi_s\rangle=0 ,
 \qquad E_t\xi_s=\delta_{ts}\xi_s .
\]
Thus the full commutant, including any exterior multiplicity,
compresses diagonally on $K_0$. Subdivide
the sides of the strip of width $r$ outside $I$ into a bounded
number of pieces of length at most $R/8$, setting aside bounded
junctions $J_0$ at the cuts and corners. Use just the sites of
$J$ in this partition. The trimmed pieces fit in buffered
squares away from the omissions and can be made mutually more
than $r$ apart. Their union compresses scalarly by
Lemma~\ref{lem:erase} and check insertion. Now take
$M=\pi(\A(J))$, $N$ the matrices of the trimmed pieces and
$\mathcal L$ the diagonal algebra on $K_0$. The inclusion has
multiplicity $\dim h_{J_0}$, so Lemma~\ref{lem:cuts} bounds the
list length by $(\dim h_{J_0})^2$, independently of $R,S$.
Since the list was arbitrary this proves finiteness. Period
translations permute the types. The kernel of this permutation
action has finite index.
\end{proof}

\subsection{Uniform support for matrices and their tests}\label{ss:tree}

Two locality questions go in opposite directions. Can we make
a matrix of $L_S$ close to the holes? Can we detect a false
matrix identity without testing the whole exterior? The same
operation answers both questions. We leave separated openings
along a cut and gather them along a tree on one side of it.

Write $N_h(D)$ for the closed Euclidean $h$-neighborhood of a
plane set, using just its lattice sites for a spin algebra.
A rectangle has sides parallel to the axes. On $K_{t,S}$ we
write $x$ for the action of $\pi_t(x)$, even when $x$ sends
vectors out of this space.

\begin{theorem}[A uniform collar]\label{th:tree}
There is a model constant $c_0$ with the following properties.
Let $D$ be bounded, nonempty and contain the supports of all checks
in the finite omission $S$.
\begin{enumerate}[(i)]
\item If $D$ is path connected, $L_S$ has a local $*$-section
supported in $N_{c_0}(D)$.
\item If $D$ is a rectangle or a disk and $x$ is any matrix in
$\A(D)$, then
\begin{equation}\label{eq:local-test}
 xK_{t,S}=0\quad\text{for every }t
 \quad\Longleftrightarrow\quad
 x\prod_{\substack{j\notin S\\\supp P_j\subset N_{c_0}(D)}}P_j=0.
\end{equation}
\end{enumerate}
In particular the collar is independent of the diameter of $D$
and of the number and density of the omitted checks.
\end{theorem}

\begin{proof}
The initial sections in Proposition~\ref{pr:def} give existence
without control of support. We use them first for a few fixed
omissions only. The resulting local operations will gather many
omissions at a single vertex. Keeping every branch of this
operation will let us put an arbitrary input back together.
\par
\emph{Combining two openings.}
Let $\ell>1$ exceed the Euclidean check diameter and the erasure
buffer. Set $w=10\ell$, $a=10w$. At a vertex $v$ allow a fixed
set $T_v$ of omitted checks including all checks meeting
$N_{2a}(v)$. Make it large enough to admit a reference unit
vector $h_{t,v}$ in every type, with the vacuum vector for
$\one$. Take translates by axial periods fixing the types.

For vertices $v,z$ choose an orthonormal basis $(e_{ti})_i$
of each $K_{t,T_v\cup T_z}$. In $L_{T_v\cup T_z}$ take the matrix
$|h_{t,z}\rangle\langle e_{ti}|$ in block $t$, zero elsewhere.
Lift these matrices by a common section and denote them by
$R_j$, $j=(t,i)$. On the passing space with these two omissions,
\[
     \sum_j R_j^*R_j=1,\qquad
     \left(\prod_{i\in T_v\setminus T_z}P_i\right)R_j=R_j .
\]
The second equality also holds on the full spins if we include
the output flag in the section. The first equality says that
$\xi\mapsto (R_j\xi)_j$ is an isometry. A finite witness makes
this true with arbitrary additional defects outside the witness.
No single branch need preserve the norm.

First use short steps by a common period on either axis in
either direction. Choose a multiple $d$ of this period larger
than twice the reach of all their witnesses, supports and
omitted checks. Use the same construction at distance $d$
for a last step. Fix also a local section at each single
opening by translating one such section. Now choose a square
grid of pitch $L$, a multiple of the period much larger than
$a$ and all these bounds, including those for the last step
and the single opening. To combine two neighboring
grid openings, take short steps from one towards the other
until the last step applies. The parent opening can be occupied throughout.
For the short steps it remains beyond their witnesses.

Consequently on a finite grid tree we can leave only the root
open. Start with the leaves, using every branch of the operation
on each edge. Intermediate vacancies may be added since their
checks already pass. For the resulting words $V_\alpha$ we have
\begin{equation}\label{eq:tree-sum}
                 \sum_\alpha V_\alpha^* V_\alpha=1
\end{equation}
on the input space. Indeed, sum $V_\alpha^*V_\alpha$ over the
last branch first. Its input has exactly the passing flags
needed for the two-opening identity. Iterating removes all the
branches in reverse order. The supports and tests lie within
distance $L$ of the tree, so further omissions outside this
neighborhood are unrestricted. In particular $d$, the tests
for the step of length $d$, and then $L$ have all been fixed
\emph{before} we choose the tree.

\emph{Cutting the plane.}
Take $H=100L$ and call the grid cells meeting $N_H(D)$ inner.
Use closed cells to decide contact, with a fixed assignment
of sites on grid lines to incident cells. The interface with
the outer cells consists of grid edges at distances between
$H$ and $H+2L$ from $D$.
On each such edge take the $w$-neighborhood of the segment
remaining after trimming $a$ from each end. Let $I$ be the
union of these strips (Figure~\ref{fig:cone-strips}).

Allow omissions near $D$ within $3L$, and also beyond
$N_{2H}(D)$. On the corresponding passing spaces $I$ is
correctable. Its pieces are check-separated and fit in
buffered squares missing the omissions. Let $U$ be any
local invariant for these omissions. Apply Lemma~\ref{lem:collar}
to remove $I$, then pinch in the retained checks. Neither
operation changes the action on passing vectors. Expand the
result across the interface as in Section~\ref{s:disks},
\begin{equation}\label{eq:gridcut}
                         \sum_j A_j B_j ,
\end{equation}
with $A_j$ inside and $B_j$ outside. Apart from its own
side's omissions each factor can disturb checks only at
the interface vertices, within the $T_v$. Indeed a check
meeting both supports must cross a grid edge there. Away
from its trimmed ends the strip excludes the check even
after the one-range pinching.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\begin{scope}[x=.91cm,y=.91cm]
\fill[sea!8] (0,0)--(3,0)--(3,1)--(4,1)--(4,3)--(2,3)--(2,4)--(0,4)--cycle;
\draw[step=1,gray!40,thin] (0,0) grid (6,4);
\draw[thick,ink] (3,0)--(3,1)--(4,1)--(4,3)--(2,3)--(2,4);
\foreach \x/\y/\p/\q in {3/0/3/1,3/1/4/1,4/1/4/2,4/2/4/3,4/3/3/3,3/3/2/3,2/3/2/4}{
 \draw[line width=5pt,linkblue!60] ($(\x,\y)!.21!(\p,\q)$)--($(\x,\y)!.79!(\p,\q)$);
}
\draw[line width=1pt,sea,->] (3.86,1.94)--(3,1.94)--(2,1.94)--(1,1.94)--(.22,1.94);
\draw[line width=1pt,rust,->] (4.14,2.06)--(5,2.06)--(5,3)--(5.83,3);
\foreach \x/\y in {3/0,3/1,4/1,4/2,4/3,3/3,2/3,2/4}{
 \filldraw[fill=white,draw=ink,thick] (\x,\y)circle(.112);
}
\node[sea,fill=sea!8,inner sep=2pt] at (1.1,2.48){inner tree};
\node[rust,fill=white,inner sep=2pt] at (4.87,3.48){outer tree};
\node[anchor=east] at (2.55,.48){strip in $I$};
\draw (2.54,.48)--(2.88,.48);
\node at (4.98,1.09){$T_v$};
\draw (4.67,1.09)--(4.14,1.02);
\end{scope}
\begin{scope}[shift={(6.58,.18)}]
\node[ink] at (3.52,3.18){Combining adjacent openings};
\foreach \y in {.28,1.40,2.47}{
 \draw[gray!70] (.32,\y)--(6.68,\y);
 \foreach \x in {.32,6.68}{\filldraw[fill=white,draw=ink,thick] (\x,\y)circle(.12);}
}
\foreach \x/\y in {.32/2.47,6.68/2.47,4.92/1.4,6.68/1.4,6.68/.28}{
 \fill[rust] (\x,\y)circle(.105);
}
\foreach \x in {.53,1.3,2.07,2.84,3.61,4.38}{
 \draw[sea,->,thick] (\x,2.5) to[bend left=32] (\x+.54,2.5);}
\node[below] at (2.83,2.43){short steps};
\draw[linkblue,thick,->] (5.06,1.48) to[bend left=28] (6.48,1.48);
\draw[<->,ink] (4.92,1.09)--(6.68,1.09) node[below,midway]{$d$};
\node[above] at (2.35,.32){child restored};
\node[below] at (6.59,.14){parent};
\end{scope}
\end{tikzpicture}
\caption{A piece of the grid interface and the operation on one
edge. Removing the blue strips leaves possible violations only
in bounded openings. The two trees are used in different
arguments. A filled dot on the right allows the entire omission,
including the possibility of no violation.}
\label{fig:cone-strips}
\end{figure}
\emph{Inward, to make the matrix.}
Take a grid vertex $o$ within $2L$ of $D$.
The inner cells have a connected edge graph since $N_H(D)$
is path connected. Add $T_o$ to $S$. For any
$k\in K_{t,S\cup T_o}$ take a local invariant $U$ with
$U h_{t,o}=k$ by Proposition~\ref{pr:def}. At first this
matrix can have arbitrarily large support. In \eqref{eq:gridcut}
the vectors $B_j h_{t,o}$ pass all checks except at the
interface vertices and $o$. Use an inner grid tree through
these vertices, rooted at $o$. Then
\[
 B_j h_{t,o}
     =\sum_\alpha V_\alpha^* V_\alpha B_j h_{t,o},
       \qquad V_\alpha B_j h_{t,o}\in K_{t,T_o}.
\]
Choose $D_{j\alpha}$ in the fixed section at $o$ with
$D_{j\alpha}h_{t,o}=V_\alpha B_jh_{t,o}$. Substitution removes
the exterior operators from the column.
\[
 k=\sum_j A_j B_jh_{t,o}
   =\left(\sum_{j,\alpha} A_jV_\alpha^*D_{j\alpha}\right)h_{t,o}.
\]
The matrix in parentheses has support in $N_{2H}(D)$. We used the
tree only on the vectors $B_jh_{t,o}$, so it need not commute
with $A_j$.

To get the column alone, first apply the root line projection
and the passing flags in $S\setminus T_o$. On the whole direct
sum with $S\cup T_o$ omitted this selects just $h_{t,o}$.
Pinching the resulting column in the retained checks preserves
its action by \eqref{eq:pinch}. Products with adjoints now give
every matrix. Impose the extra passing flags in $T_o\setminus S$
at both ends and take the section of the resulting local
surjection. This proves (i).

\emph{Outward, to test a matrix.}
Now suppose $x$ kills all $K_{t,S}$. Even for a noninvariant $x$,
$s_Xx^*x s_X$ with $X=\supp x$ is invariant and zero in $L_S$
by Proposition~\ref{pr:def}. A witness containing the touching
checks therefore satisfies
$\|x\xi\|^2=\langle \xi,s_Xx^*x s_X\xi\rangle=0$
on its passing space. This first witness may be very large.

Let $Q$ be the product in \eqref{eq:local-test} with $c_0=3H$.
Vectors $Qb\Omega$ with $b$ local span densely in its range.
Their possible failures lie in $S$ and a finite set outside
$N_{2H}(D)$, since any check reaching inside this neighborhood
lies within $N_{3H}(D)$. By Proposition~\ref{pr:def} write
$Qb\Omega=U\Omega$ for an invariant with these omissions
and apply \eqref{eq:gridcut}.

Each $A_j\Omega$ has omissions only in $S$ and at the interface
vertices. The outer cells connect to infinity. Indeed for a
rectangle or disk one can move any exterior cell out along
a coordinate direction of increasing distance, then join
the paths outside a large square. Use an exterior tree
gathering the interface vertices at a root so far beyond the
first witness that its entire opening misses that witness.
The tree misses $S$ and $x$ with all its margins. Its output
$V_\alpha A_j\Omega$ passes the first test, so
$xV_\alpha A_j\Omega=0$. Now use \eqref{eq:tree-sum} on
$A_j\Omega$. Since $x$ commutes with $B_j$ and the outer tree,
\[
    xQb\Omega
       =\sum_j B_j x A_j\Omega
       =\sum_{j,\alpha}B_j V_\alpha^* x V_\alpha A_j\Omega=0 .
\]
Density and faithfulness on finite spin matrices give $xQ=0$.
The converse follows since $Q$ fixes every $K_{t,S}$.
\end{proof}

\subsection{Localizing all finite defect vectors}\label{ss:cone}
Write $\mathcal R(C)=\pi_0(\A(C))''$. For a straight cone of axis
$u$ and opening $\theta$ let $C[s]$ move the apex back along $u$
by $s/\sin(\theta/2)$. Each bounding line then moves out by $s$.
We allow either boundary convention.

\begin{proposition}[Bounded spread Haag duality]\label{pr:spread}
One constant $s$ works for all straight cones in
\begin{equation}\label{eq:enlarged-duality}
 \mathcal R(C^c)'\subseteq\mathcal R(N_{s/2}(C))\subseteq\mathcal R(C[s]).
\end{equation}
\end{proposition}
The last enlargement uses the convention of
\cite[Sec.~2.2, Assumption~1]{BKII}. It contains the Euclidean
neighborhood with room to spare, for both the intersection
and the union of two half-planes. This assertion concerns
the vacuum representation. A state carrying a single
nonabelian charge can fail even approximate duality
\cite[Thm.~6.2, Cor.~6.3]{WW}. For exact duality on
cone-like regions and after grouping sites see
\cite[Thm.~4.1.4, Cor.~4.1.6]{OPR} and \cite{R98NPW}.
The relation to approximate duality is studied in \cite{Almost}.

\begin{proof}
For any path connected region $B$ and $X\in\mathcal R(B^c)'$,
$X\Omega$ passes all checks missing $B$. The projections allowing
arbitrary finite omissions increase strongly to one on $\HH_0$,
by the local vacuum vectors. Applying them to $X\Omega$ leaves
only finite omissions meeting $B$. Join their contact points
by finitely many paths in $B$ and include their check supports
by adding bounded segments. By Theorem~\ref{th:tree}(i) a
vacuum column on this bounded connected set makes each projected
vector from $\Omega$ within $N_k(B)$, for a fixed $k$ larger
than $c_0$ plus the check diameter. Thus
\[
                   X\Omega\in\overline{\A(N_k(B))\Omega}.
\]
Use this for $B=C$ and for $B=E=N_{s/2}(C)^c$ with $s=10k$.
The latter region is path connected. Distances from a cone
scale along rays from its tip, so one can go out radially
and join by an arc of a sufficiently large circle in the
complementary sector. Take $Y\in\mathcal R(E^c)'$.
The two regions $N_k(C),N_k(E)$ are check-separated. By
the product formula of Lemma~\ref{lem:erase},
\[
                x\Omega\otimes y\Omega\longmapsto xy\Omega
\]
extends to an isometry $W$ on the tensor product of the two
cyclic spaces. For $y$ supported in $N_k(E)$,
$Xy\Omega=yX\Omega=W(X\Omega\otimes y\Omega)$, by first
approximating $X\Omega$ with $y$ fixed. Now approximate
$Y\Omega$ in the second factor. Boundedness of $X$ and $W$
gives
\[
             XY\Omega=W(X\Omega\otimes Y\Omega)=YX\Omega ,
\]
the last equality by reversing the roles. No norm bound on the
approximating operators is needed. For $x,y$ supported in $C,E$
respectively, apply the same argument to $Xx,Yy$. As $x$
commutes with $Y$ and $y$ with $X$, this gives $[X,Y]xy\Omega=0$.
Spins in the remaining strip commute with both, so density
gives $[X,Y]=0$. The bicommutant theorem gives
\eqref{eq:enlarged-duality}.
\end{proof}

\paragraph{A reference line.}
Choose a common finite omission $F$ and a unit vector
$h_t\in K_{t,F}$ of definite syndrome for each type. Use the
plane vacuum for $\one$. For $S\subset U$, restoring checks
gives $L_S=pL_Up$ with $p=\prod_{j\in U\setminus S}P_j$,
by \eqref{eq:def}. Suppose that the algebras $L_S$ act unitally
on spaces $E_S$, with $E_S=pE_U$ and the actions related by
these corners.

A single line suffices to read the multiplicity of an entire
block. In $E_F$ let $M_t$ be the range of the matrix
$|h_t\rangle\langle h_t|$. The same $M_t$ works for every $S$,
including those not containing $F$. There are compatible unitaries
\begin{equation}\label{eq:reference}
 \bigoplus_t K_{t,S}\otimes M_t\longrightarrow E_S,\qquad
             k\otimes v\longmapsto (|k\rangle\langle h_t|)v .
\end{equation}
Here $|k\rangle\langle h_t|$ belongs to the $t$-block for
$S\cup F$ and is zero on the other blocks. In that algebra
\[
 (|k\rangle\langle h_t|)^*\,|l\rangle\langle h_s|
       =\delta_{ts}\langle k,l\rangle\,|h_t\rangle\langle h_t|
\]
with different types interpreted as orthogonal. This gives the
isometry. Summing the range projections over orthonormal bases
of the $K_{t,S}$ gives the $S$-constraint inside $S\cup F$,
proving surjectivity. Enlarging the union extends each matrix
by zero with the extra flags on both sides.

Here is the resulting comparison for two routes $B,C$. Let
$V_{tj}$ and $W_{tj}$ be the actual incoming and outgoing rectangular
reference rows, isometric on their respective reference fibers and
with orthogonal final ranges. If the routes carry each column by
$BV_{tj}=W_{tj}B_t$ and $CV_{tj}=W_{tj}C_t$ on those fibers,
then for $h=\sum V_{tj}\xi_{tj}$ and $h'=\sum V_{tj}\eta_{tj}$,
\begin{equation}\label{eq:rectgram}
            \langle Bh,Ch'\rangle
             =\sum_{t,j}\langle B_t\xi_{tj},C_t\eta_{tj}\rangle .
\end{equation}
This follows by multiplying the outgoing reference matrices and
their adjoints. Equality of the two routes on the occupied
references yields equality on the full incoming space. Disjoint
support from the local rectangles and preservation of their
source and target flags verify the two column identities
in the applications below.

\paragraph{Keeping a background of checks.}
We will use the same rows with or without part of the plane
held permanently in its passing space. Let $R$ be the set of
checks held fixed and assume that all reference omissions are
outside $R$. In each $\HH_t$ write $P_t^R$ for the common
passing projection for $R$. Let $\Gamma$ be a unital completely
positive map into $B(\mathcal H)$, sending these checks to one
and multiplicative on the local $R$-invariants. All $P_j$ belong
to this last algebra by commutation. In particular the $\Gamma(P_j)$
are commuting projections. Put
$E_S=(\bigwedge_{j\notin S}\Gamma(P_j))\mathcal H$ for finite
omissions $S$ outside $R$. The invariants for the checks off $S$
are $R$-invariant, so \eqref{eq:measured-face} gives an action of
$L_S$ on $E_S$. For a raw $a$ its compression
$P_{E_S}\Gamma(a)|_{E_S}$ in \eqref{eq:reference} is
\[
       \bigoplus_t(P_{K_{t,S}}\pi_t(a)|_{K_{t,S}})\otimes 1_{M_t}.
\]
The row identifications agree under enlargement since the
extra passing flags cut out exactly the smaller space. On the
joint reference $M=\bigoplus_t h_t\otimes M_t$ this gives
\begin{equation}\label{eq:one-reference}
 P_M\Gamma(a)|_M=\bigoplus_t\langle h_t,\pi_t(a)h_t\rangle1_{M_t}.
\end{equation}
The union of the $K_{t,S}$ is dense in $P_t^R\HH_t$. Indeed
$h_t$ is cyclic, and projecting $\pi_t(a)h_t$ for local $a$
uses only the finitely many checks of $R$ meeting its support.
Consequently if $\bigcup_S E_S$ is dense, the same rows give
on the whole space
\begin{equation}\label{eq:background}
   \Gamma(a)=\bigoplus_t(P_t^R\pi_t(a)|_{P_t^R\HH_t})\otimes1_{M_t}.
\end{equation}
In particular a plane representation with dense finite
excitations is the direct sum of the $\pi_t$ with these
multiplicities, by taking $R=\varnothing$.

The corresponding cyclic comparison needs only the readings
on $M$. Let $b$ be a representation of a $*$-algebra $D$,
and $(b_t,H_t,h_t)$ cyclic triples for $D$. Suppose
\[
 P_M b(d)|_M=\bigoplus_t\langle h_t,b_t(d)h_t\rangle\,1_{M_t}
       \quad(d\in D)
\]
and $b(D)M$ spans densely. Then
\begin{equation}\label{eq:cyclic-columns}
         b_t(d)h_t\otimes\xi\longmapsto b(d)\xi,\qquad \xi\in M_t,
\end{equation}
extends to a unitary intertwiner. Indeed apply the readings
to $d^*e$ for all $d,e\in D$ and use density.

\paragraph{Two exterior tails.}\label{pr:tails}
Bols and Vadnerkar found a finite-excitation vector in each irreducible
quantum-double sector by using two exteriors \cite[Prop.~5.2]{BV}.
Bols and Kj{\ae}r used the same idea for Levin--Wen models
\cite[Prop.~8.1]{BKI}. We need density in an arbitrary selected
representation $\pi$. Choose two narrow cones at distance greater
than $r$. Every check misses at least one cone. Thus the sets
$J_i$ of checks supported in their respective complements cover
all checks. For an increasing finite exhaustion $S_n$ put
\[
 E_{i,n}=\bigwedge_{j\in J_i\setminus S_n}\pi(P_j),\qquad
 E_{1,n}E_{2,n}=\bigwedge_{j\notin S_n}\pi(P_j).
\]
Each $E_{i,n}$ increases strongly to $1$. Indeed the assertion
holds on local vacuum vectors and hence on $\HH_0$. Each meet
is a strong limit of products in one exterior, so exterior
unitary equivalence transfers the assertion to $\pi$. The two
unitaries can be different. The product still tends strongly
to $1$. Thus \eqref{eq:background} with $R=\varnothing$
exhausts $\pi$, and one exterior equivalence already implies
separability.

Throughout the rest of the proof we consider the nonscalar case. If all checks
are identities, \eqref{eq:tqo1} forces every site algebra to be scalar. The
vacuum is the sole selected representation before additive completion, its finite
completion is $\mathrm{Hilb}_{\rm fd}$ with the usual symmetric exchange, and
$A=\one$, $\F=\mathrm{Hilb}_{\rm fd}$ give both conclusions. In this case a
half-braiding on a finite Hilbert space is fixed by its unit component and
naturality on the inclusions of scalar lines.

\paragraph{Rectangles with more holes outside.}
Write $D^{+h}$ for a rectangle padded by $h$ on each side.
There is one $h$ with the following rule, also if the holes
are recorded by positions with bounded patches around them.
Represent $L_S$ inside $D^{+h}$ when $D$ contains all the
positions of $S$. Allow any further omissions $T$ outside
$D^{+2h}$, with the same convention on positions. The
representatives give a well-defined unital inclusion
\begin{equation}\label{eq:rectincl}
                          L_S\longrightarrow L_{S\cup T}.
\end{equation}
Use Theorem~\ref{th:tree}(i), taking $h$ larger than $c_0$
plus the patch radii. Part (ii) on $D^{+h}$ proves independence
of the representatives, multiplication and preservation of
the identity, even on the open test in $D^{+2h}$. In particular
the central unit of the section acts as one in the larger
quotient. For injectivity, restore $T$ with
$p=\prod_{j\in T}P_j$. Compressing the image of $a\in L_S$
to $pL_{S\cup T}p$ gives back $a$ in the corner coordinates of
\eqref{eq:def}. Nested inclusions therefore compose for nested
rectangles with these clearances, and separated rectangles
have commuting images. One may include actual local flags in
the section and take their corners. In particular the input and
output configurations can differ.
A whole word of operations supported within $D^{+h}$ can be
compared with a single representative by the very same test,
after imposing the input flags. The bound does not grow
with the number of positions or steps.

\subsection{Mobility and a neutral pair}

The empty configuration is the vacuum. Use a common patch
$s$ for the lines of \eqref{eq:reference} and write
$c_s=\prod_{j\in s}P_j$ for its vacancy. Include the syndrome
projections $F_\sigma$ in the local algebra of a section onto
$L_s$. Equation~\eqref{eq:finite-flag} lifts each nonvacuum
line $a$ of syndrome $\sigma$ to a genuine projection
$w_s^a\le F_\sigma$. These orthogonal lifts commute with
every check, since those in $s$ have definite values on
$F_\sigma$. They miss $c_s$, as all checks passing gives
only the vacuum. Use $w_s^\one=c_s$.

Choose a coarse period lattice fixing the types and
separating these patches and projections. In $L_{s,t}$
the two isolated $a$ lines at $s,t$ lie in the same
simple block. Include $w_s^a c_t$ and $c_s w_t^a$ in
the finite algebra of the section. For $a\ne\one$ lift
their matrix unit to
$M=(c_s w_t^a)M(w_s^a c_t)$.
For any partial isometry with orthogonal source and
target projections write
\[
                         S(M)=M+M^*+1-M^*M-MM^* .
\]
On $\operatorname{ran}(M^*M)\oplus\operatorname{ran}(MM^*)$
this unitary exchanges the two subspaces by $M$ and $M^*$.
It fixes their orthogonal complement. For the hop above this
includes the fully passing input, and $S(M)$ commutes with
every check off $s,t$. A finite
certificate gives the two line actions with arbitrary spectators
outside the box. We use this form of the physical hop below.

The compensating particle can be found at a cut of one
such rectangle. Put $s,t$ on the horizontal row, equally
far from the origin on opposite sides. Use the representative
of $M$ in the fixed padding of $[s,t]$ from \eqref{eq:rectincl}.
The isolated unit vector $h_s$ has vacuum state on the right
half-plane. Every finite right support fits in a square there
whose buffer misses $s$.

Expand $M=\sum_j L_j R_j$ across the vertical cut at the
origin, with independent left coefficients. Each $R_j$
satisfies $w_t^a R_j=R_j$ and commutes with every wholly
right check off $t$. Since $Mh_s\ne0$, some $R_jh_s$ is
nonzero. For this coefficient the right marginal gives
\[
      \|R_j\Omega\|^2=\omega(R_j^*R_j)=\|R_jh_s\|^2>0 .
\]
In $R_j\Omega$ new failures away from $t$ require a check
crossing the cut and reaching the padded segment. They lie
in a fixed patch $T$ at the origin, independent of $|s-t|$.
Enlarge $T$ to include the standard marker patch there.

Resolve the identity of $L_T$ into lines and take matrix
units from each to the standard line of the same type $b$
at the origin, with the other flags restored. For the vacuum
use the fully passing line. By \eqref{eq:rectincl} these
operations are available with $t$ present, taking the
initial separation large enough. Some output is nonzero.
It is a pair $b,a$ in the vacuum block. A nonvacuum
singleton cannot be in that block, so $b\ne\one$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.88cm,y=.68cm,>=Stealth,font=\small]
\fill[sea!6](-6,-1.21)rectangle(0,1.21);
\fill[linkblue!5](0,-1.21)rectangle(6.45,1.21);
\fill[rust!12](-.33,-1.21) rectangle(.33,1.21);
\draw[ink,dashed](0,-1.4)--(0,1.4);
\draw[sea,thick](-4.5,.1)--(-.07,.1);
\draw[linkblue,thick](.07,.1)--(4.5,.1);
\foreach \i/\j in {-4.5/s,4.5/t}
 {\fill[ink] (\i,.1) circle(2pt);\node[below]at(\i,.01){$\j$};}
\foreach \j in {-.76,-.27,.59}
 {\draw[rust,thick,rounded corners=1pt](-.29,\j)rectangle(.23,\j+.32);}
\node[above]at(-2.25,.13){$L_j$};
\node[above]at(2.25,.13){$R_j$};
\node[rust,anchor=west]at(.58,-.67){resolve $T$ to $b$};
\end{tikzpicture}
\caption{From $s$ to $t$ the whole matrix unit transports
one charge. On its own the right coefficient can leave
extra defects only at the cut.}\label{fig:finite-ext}
\end{figure}

\section{The marked category and physical statistics}\label{s:statistics}
We use these swaps first on configurations of finitely many marked lines. Each swap comes with a finite square on which its action on the selected lines is fixed. Section~\ref{ss:scan} then sends a line to infinity and obtains a representation of the full plane. In a neutral pair the stationary line has the charge conjugate to the one sent away.

\subsection{Configuration spaces and morphisms}
Choose a unit vector on each isolated marker line. Normalize a
forward hop to carry the source vector to the target vector and
use its adjoint for the reverse edge. Along each vertical line
choose the vectors successively so the vertical gate is periodic.
An empty elementary plaquette now has holonomy one on the isolated
line. On the finite union of possible holes, impose the source
marker and all the vacancies. The difference from the identity
vanishes in every type block with these input flags. By
\eqref{eq:rectincl} one clearance suffices for all these plaquettes.

Place a word $X=(a_1,\ldots,a_m)$ at positions
$0,L,\ldots,(m-1)L$ on a horizontal row. Choose $L$ larger than
the individual certificates. For a common finite omission $S$
containing the marker patches let $q_X$ impose the markers
$w_{s_i}^{a_i}$ and restore all other omissions in $S$. Write
\[
             V_X^t=q_X K_{t,S}.
\]
Restoring extra flags leaves this space unchanged. It records the
multiplicity of the total $t$ with one specified line at each
position. Indeed the separated full matrix algebras of the individual
cores act together on $K_{t,S}$ when $S$ is the union of the cores.
In the block of local types $(a_i)$ this action factors off the
tensor product of the individual spaces $K_{a_i,s_i}$, and the
chosen lines leave just the multiplicity factor. In particular
$V_{(a)}^t$ is a line for $t=a$ and zero otherwise. The empty word
has only the vacuum line.

For two configurations take $S$ large enough for both of them.
The rectangular corner $q_Y L_S q_X$ gives
\begin{equation}\label{eq:hom}
           \Hom_{\mathrm{mk}}(X,Y)=\bigoplus_t\Hom_{\CC}(V_X^t,V_Y^t).
\end{equation}
In particular an arrow has a physical representative and its
adjoint is represented by the adjoint matrix. A matrix unit can
replace one chosen line by another of the same type, including
a line in a cluster with that total. Its isometry on the source
line persists with any spectators outside its certificate.

\paragraph{One clearance for point motions.}
Use steps of the coarse lattice. Let $d$ bound all single-step
supports and plaquette witnesses, including the flags. Take
$L\ge 100(d+1)$, and use paths keeping this clearance
$100(d+1)$ in the sup metric, with one unit step at a time.
A homotopy with separations above $20(d+1)$ gives equality of
the transports. Indeed subdivide the parameter square until
each coordinate varies by less than one on a cell. Round its
vertices to the lattice, retaining the boundary steps up to
subdivision and backtracks. Connect neighboring vertices by
coordinate steps, one strand at a time. Around any cell the
different strands move in disjoint boxes, so reorder their
steps and fill each small loop by empty plaquettes.

In particular transport $P$ between ordered layouts on a
horizontal line is canonical, as is rigid transport $T$ by
translations. Both allowed parameter spaces are convex.
On a row one may always make the moves by shifting to the
right in order from right to left, or to the left in the
opposite order, going through a common enlargement if needed.
For translations round the simultaneous steps as above.
More generally we can use any braid homotopy. Dilate its
compact image until it has the required clearance. The
original paths compare with their dilates by scaling from
one, using ordered transport at the moving row endpoints.
This homotopy has the smaller clearance required for rounding.
We may also increase the reference spacing $L$ at any time.

\paragraph{Matrices in adjacent intervals.}
Use the columns of a row of pitch $L$ as slots. Vacant
slots impose $c_s$. On any interval all the marked matrices
of \eqref{eq:hom}, including rectangular ones with different
vacancies, are corners of its $L_S$. Take $L$ also much
larger than $h$ of \eqref{eq:rectincl}. Matrices of adjacent
intervals now act together by that inclusion. Restoring
vacancies gives the very same marked spaces on a shorter
list.

For a matrix $g:X\to Y$ let $g_s=T_Y(s)gT_X(s)^*$ in the
rigidly displaced layouts. Write $T_X(s',s)$ for one further
step. On isolated blocks, and then with spectators by
\eqref{eq:rectincl} on the padded step rectangle, we have
\[
                 T_Y(s',s)g_s=g_{s'}T_X(s',s).
\]
The input flags are those of the displaced $X$. This identity
can be iterated even when the resulting path winds around
another charge. It uses the transported matrix, whose entries
need not be the literal spatial translates of the original ones.

To tensor $f:X\to X'$ and $g:Y\to Y'$, place them in
two successive intervals, each long enough for both words
of its own matrix. Apply their product, identifying
the source and target with the concatenated words by ordered
transport. Adding slots or changing the positions within an
interval has exactly the effect of these same ordered moves
by \eqref{eq:rectincl}. Intervals can be enlarged by sliding
the right packet farther right, using the moving-matrix
identity. Thus any two choices compare in common larger
intervals. For composition use common intervals throughout.
Commutation gives interchange, and reversal gives the dagger.
For three factors, use three consecutive intervals and apply
the nested inclusion rule. Both bracketings are the product
of the same three matrices, with the same ordered endpoints.
This proves strict associativity with the empty word as unit.

\paragraph{Exchanging packets.}
For packets hold the chosen internal spacings fixed on their rigid
journeys. Separate their centers beyond the diameters and witnesses
of the packets before the exchange. Varying internal spacings on
the row, with the other packets parked farther away if needed, is
the ordered transport already proved.

Expand two packets on the row, exchange them counterclockwise and
return in the new order. This defines $c_{X,Y}$. The two hexagons
are the two ways to carry a disk past two ordered disks, opening
the double disk into the successive crossings of its constituents.
For naturality choose the disks to contain the representatives and
the moving-matrix witnesses for the given arrows. Along the rigid
paths the step identities move these arrows from the start to the
finish. Reversing the gates gives the inverse, which is the adjoint.
The construction therefore gives a unitary braiding before taking
direct sums and splitting projections.

\paragraph{From a neutral pair to two snake identities.}
In the additive projection completion of \eqref{eq:hom}, each
rank-one part of $V_X^t$ is equivalent to the singleton $t$,
with the empty word representing $\one$. A word with zero
fibers is zero. Thus we have a finite list of simples. For each
nonvacuum simple $X$ the compensating pair gives an isometry
$s:\one\to XY$ with $Y$ simple, using the exchange if necessary.
Such a map could serve as one half of a duality only if the
contraction with the other half is nonzero. We test this by
inserting the pair at many positions and counting simple
multiplicities $\ell(W)=\sum_t\dim\Hom(t,W)$.

Set $s'=c_{Y,X}^{-1}s:\one\to YX$ and
$(s^*\otimes1_X)(1_X\otimes s')=z1_X$. Into each of the $n$ slots of
$H_n=X^{n-1}$ insert $s$, then move its new $Y$ past the entire suffix, giving the isometries
\[
 T_i=1_{X^i}\otimes
     (1_X\otimes c_{Y,X^{n-1-i}})(s\otimes1_{X^{n-1-i}})
       :H_n\longrightarrow X^nY,\qquad 0\le i<n .
\]
Compute $T_i^*T_j$ for $i<j$. The first $i$ copies of $X$
factor out. The common crossings with the last $n-1-j$ copies
cancel by the hexagon and unitarity. Put $K=X^{j-i-1}$. The
remaining map $XK\to KX$ is
\begin{align*}
 &(s^*\otimes1_{KX})(1_X\otimes c_{Y,KX}^{-1})(1_{XK}\otimes s)\\
 &=(s^*\otimes1_{KX})(1_X\otimes c_{Y,K}^{-1}\otimes1_X)(1_{XK}\otimes s')\\
 &=(1_K\otimes s^*\otimes1_X)(c_{X,K}\otimes1_{YX})(1_{XK}\otimes s')
    =z\,c_{X,K}.
\end{align*}
The second equality uses $(1_K\otimes s^*)c_{XY,K}=s^*\otimes1_K$
and expands the crossing of $XY$ with $K$. This proof moves the second
strand of the neutral pair. Etingof and Penneys give a
general braid comparison and rigidity criterion \cite[Lemma~2.3, Thm.~1.1]{EP}.

If $z=0$, the $T_i$ have orthogonal ranges. Every $H_n$ is
nonzero, since $1_W\otimes s$ embeds $W$ in $WXY$ and so $WX$
cannot vanish for nonzero $W$. Put $m=\max_D\ell(DXY)$ over
the simple list. Decomposing the $H_n$ factor in $H_nXY$
would give
\[
          n\ell(H_n)\le\ell(H_nXY)
             =\sum_D\dim\Hom(D,H_n)\ell(DXY)\le m\ell(H_n),
\]
impossible for $n>m$. Thus $u=z^{-1}s'$ and $e=s^*$ satisfy
$(e\otimes1_X)(1_X\otimes u)=1_X$. For the other snake put
$t=(1_Y\otimes e)(u\otimes1_Y)$. Contracting the middle two
strands in $u\otimes u$ gives $(t\otimes1_X)u=u$ by the first
snake. Since $u\ne0$ and $Y$ is simple, $t=1_Y$. This proves
rigidity. Write $\mathscr M$ for the resulting unitary braided
fusion category.

\subsection{Taking a marked packet to infinity}\label{ss:scan}
On a marked line the hops already transport the charge. To
obtain a spin endomorphism we also need to know what the same
scan does to an arbitrary local excitation. One step with a
fresh \emph{second half} will produce the required outgoing line
whatever the input on the first half.

Fix $a\ne\one$ and use a long axial step from $p$ to $q$ with
midpoint $z$ on the coarse lattice. Let both halves be much
longer than the fixed clearances in \eqref{eq:rectincl} and
the elementary motion bounds. Use the matrix unit $M$ for
$a_p\to a_q$ on the whole interval, phased to agree with
the elementary hops on the isolated line. Thus they also
agree with any spectators outside its fixed padding.

On the second half use the vacuum column $N$ making the
normalized pair $\bar a_z a_q$. Existence on these positions
follows by ordered transport and motion of the pair. Use
\eqref{eq:finite-flag} and \eqref{eq:rectincl} to choose the
lift of $N$, and define the step $G_{pq}$ by
\[
 N=(w_z^{\bar a}w_q^a)N(c_zc_q),\qquad
 G_{pq}=S(N)S(M).
\]
The step uses just the two padded intervals, with $S(N)$ missing $p$.
Each swap commutes with all checks off its endpoints.

Suppose only that the second half with its padding passes.
Putting $e=M^*M\le c_q$ gives on the full spins
\begin{equation}\label{eq:fresh-hop}
                     S(M)c_q=M+(c_q-e).
\end{equation}
Let $F$ impose all the checks in the padded second half,
including the vacancies at $z,q$. On $MF$ the marker at $q$
has type $a$ and $z$ passes. Hence $S(N)$ is the identity
there, since $c_z w_q^a$ is orthogonal to both supports of
$N$. The component $(c_q-e)F$ still passes every check of
$F$, since $e$ commutes with them. Thus $S(N)$ acts there by
$N$ by the finite test for the pair column. We obtain
\[
        G_{pq}F=MF+N(c_q-e)F,\qquad
        w_q^aG_{pq}F=G_{pq}F .
\]
These branches are orthogonal at $z$. Outside $q$ the only
possible new failures are at $p,z$. If the entire padded step
passes away from the prescribed marker at $p$, the certificate
for $M$ gives $e=1$ on that input. The gate and its inverse
then implement marked transport in the two directions.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.93cm,y=.67cm,font=\small,>=Stealth]
 \fill[sea!9] (4.9,-1.32) rectangle (11.51,1.94);
 \fill[rust!10] (-.48,-1.32) rectangle (1.12,1.94);
 \draw[gray,thick] (0,1.21)--(11,1.21) (0,-.66)--(11,-.66);
 \draw[ink,very thick,->] (.22,1.21)--(10.73,1.21);
 \foreach \x/\l in {0/p,5.5/z,11/q}{
    \draw[ink,fill=white](\x,1.21) circle (1.9pt);
    \node[above]at(\x,1.37){$\l$};}
 \fill[sea](11,1.21)circle(2.3pt);
 \node[above]at(3.2,1.29){$M$};
 \node[below]at(3.05,-.76){$c_q-e$};
 \draw[sea,thick,->](8.25,0) to[bend right=13] (5.68,-.61);
 \draw[sea,thick,->](8.25,0) to[bend left=13] (10.82,-.61);
 \node[above,sea]at(8.25,-.06){$N$};
 \fill[sea](5.5,-.66)circle(2.3pt) (11,-.66)circle(2.3pt);
 \node[below]at(5.5,-.75){$\bar a$};
 \node[below]at(11,-.75){$a$};
 \node[right]at(11.47,1.21){$a$};
\end{tikzpicture}
\caption{The two terms in \eqref{eq:fresh-hop}. Only the
right window must be fresh. The second swap fixes the
transported charge above and supplies a pair below. No
measurement is made.}\label{fig:loader}
\end{figure}

For a prescribed cone repeat a coordinate-monotone staircase
of such steps in a rational direction strictly inside it.
For a word $X$ scan its nonvacuum letters on parallel
vertical tracks with a common step length and disjoint padded
strips. Write $V_n=V_{X,n}$ for the product of the unitary
prefixes through level $n$. On any vector
of $\mathcal D=\bigcup_T K_{\one,T}$ take a step beyond all
initial defects. Its second half is fresh. Every subsequent
step has its \emph{whole} window fresh except for the
incoming marker. Indeed the preceding midpoint stays at
least half a step behind, also at right-angle turns, and
all earlier gates commute with the checks ahead off their
endpoints. The argument applies to arbitrary superpositions
and entanglement across tracks. For pair creation and transport in
ordinary models see \cite[Sec.~6.4, Lemma~7.6]{BKI}.

\paragraph{Returning the whole spin representation.}
A local spin vector can leave defects behind the advancing charge. We first identify the entire passing space for each finite stationary omission. Its simple reference lines then determine all bounded arrows between the scans.

For local $O$, $\rho_X(O)=V_n^* O V_n$ stabilizes as the later
gates escape. This defines a unital endomorphism of the full
spin algebra fixing the tube exterior. Use the identity for
the empty word. Let $K_n(T;X)\subset\HH_0$ impose the current markers and
all checks off their patches and a fixed stationary omission
$T$. Once the moving witnesses clear $T$ each step takes this
space onto the next one. On the cleared lines the pair
swap fixes the outgoing marker, and the other swap is
marked transport in both directions. Hence
$R_X(T)=V_n^*K_n(T;X)$ is then constant. Each of these spaces
is contained in $\mathcal D$ by finiteness of the prefix.
Conversely, for $\xi\in\mathcal D$ the fresh-step argument gives
some finite $T$ containing all stationary defects left behind.
Thus $\bigcup_T R_X(T)=\mathcal D$.

Put $E_X(T)=\bigwedge_{j\notin T}\rho_X(P_j)$. It fixes $R_X(T)$,
since we can test each fixed $j$ at a level beyond it. For
$\xi\in R_X(T')$ this leaves just a finite test. Choose one
level $n$ beyond $T\cup T'$ to obtain
\[
 E_X(T)\xi
    = V_n^*\!\left(\prod_{j\in T'\setminus T}P_j\right)V_n\xi
    \in R_X(T).
\]
Hence the projection maps a dense subspace into the closed
space it fixes. This proves the equality on the whole Hilbert
space,
\begin{equation}\label{eq:retnew}
 \{\xi\in\HH_0:\rho_X(P_j)\xi=\xi\ (j\notin T)\}
          =R_X(T)=V_n^*K_n(T;X)\qquad(n\text{ beyond }T).
\end{equation}
A stationary marker at $T$ imposes the same additional projection
on both sides once its support is cleared. In particular, imposing
the reference line $h_t$ of \eqref{eq:reference} leaves a neutral
configuration consisting of $t$ and the moving packet $X$.
The multiplicity of $\pi_t$ in $\rho_X$ is therefore
$\dim\Hom(\one,tX)=\dim V_X^{\bar t}$. The stationary type is dual to
the outgoing total.

We specify the coordinates in this last identification. For
upward scans put the stationary reference to the left, bring the
outgoing packet along a path to its right, and use the inverse
path for evaluation. One may fix the path at a single clear level
and extend it by the actual upward motion at every later level.
The moving-matrix identity transports the packet arrow through
this common path. For each finite comparison take the transverse
clearance larger than its witnesses. The choices can be made in
the same homotopy class, by expanding the layout along the
ordered row. For a singleton in any other direction we will need
only the dimension of the returned pair space.

\paragraph{The moving matrix on stationary reference lines.}
Let $M_t(X)$ be the returned space with stationary reference $h_t$.
In these coordinates it is $\Hom(\one,tX)$. By
\eqref{eq:reference} the columns $|k\rangle\langle h_t|$ reach
every row of every finite omission space. Hence the vectors
$\rho_X(d)z$, for $d$ local and $z\in M_t(X)$ as $t$ varies,
span densely.

Let $b_n$ be uniformly bounded spin matrices supported outside each fixed compact for all sufficiently large $n$. For the two scan prefixes $V_{X,n},V_{Y,n}$, each local $d$ commutes with $b_n$ once cleared, and both prefix conjugations have then stabilized. Thus, eventually for each $d$,
\begin{equation}\label{eq:retarrow}
 T_n=V_{Y,n}^*b_nV_{X,n},\qquad T_n\rho_X(d)=\rho_Y(d)T_n .
\end{equation}
Thus it suffices to prove convergence on the $M_t(X)$.
Indeed, on each generating vector $\rho_X(d)z$ the sequence
equals $\rho_Y(d)T_n z$ eventually, and
$\sup_n\|T_n\|=\sup_n\|b_n\|<\infty$. The strong limit on the
whole space intertwines the representations. Apply the same
test to the adjoints on $M_t(Y)$ for strong-$*$ convergence.
If both returns stabilize on every stationary omission space,
they stabilize pointwise on $\mathcal D$.

For marked packets $X,Y$ in parallel arrays, translate the two fixed layouts together and choose the section of their whole rectangular matrix space there. Its lift of $f:X\to Y$ has norm at most $\|f\|$ and its adjoint lifts $f^*$. At a cleared level the moving-matrix identity following \eqref{eq:hom} gives its action on $M_t(X)$ as $z\mapsto(1_t\otimes f)z$. One certificate works for this section, and the moving layouts eventually clear every one of the finitely many fixed stationary markers. The reverse action is $1_t\otimes f^*$. Hence \eqref{eq:retarrow} converges in the strong-$*$ topology to $\mathscr S(f)$, in the cone algebra whenever it contains the prefixes and gates. Products, identities and adjoints have their marked values on the generating spaces.

Bend the stationary strand using the already constructed conjugate of $t$. The two actions fit in the commutative diagram
\[
 \begin{array}{ccc}
   \Hom(\one,tX)&\xrightarrow{\;1_t\otimes f\;}&\Hom(\one,tY)\\
   \big\downarrow{\scriptstyle\cong}&&\big\downarrow{\scriptstyle\cong}\\[-2pt]
   \Hom(\bar t,X)&\xrightarrow{\;u\mapsto fu\;}&\Hom(\bar t,Y).
 \end{array}
\]
For standard cups $\bar R_t:\one\to t\bar t$ the inverse
bend on $u:\bar t\to X$ is proportional to
$(1_t\otimes u)\bar R_t$. With the isometry inner product on
$\Hom(\bar t,X)$ the unitary normalization divides this last
vector by $\sqrt{d_t}$. The same scalar occurs on both sides
of the diagram.

By \eqref{eq:reference} and Schur's lemma the entire space
of bounded spin intertwiners is
\[
 \Hom(\rho_X,\rho_Y)
     \simeq \bigoplus_t 1_{\HH_t}\otimes
          \Hom_{\CC}\big(M_t(X),M_t(Y)\big).
\]
In the bottom row of the diagram, \eqref{eq:hom} supplies these
matrices independently for every $\bar t$. Thus $\mathscr S$
is fully faithful. Its $*$-map on endomorphisms is isometric at
every matrix level. Apply this to $f^*f$ for the rectangular
norms. In particular a normalized $\bar a,a$ pair is cyclic
for a simple $a$ scan. For Levin--Wen models such stabilization
gives the arrows and transporters of
\cite[Secs.~5.1--5.2,~6.1.2]{BKII}.

\paragraph{Every localization and every arrow.}
The scan of a single $a$ realizes the irreducible $\pi_{\bar a}$
in \emph{any} of the directions above. Indeed its returned
multiplicity for $t$ is $\dim\Hom(\one,ta)=\delta_{t,\bar a}$,
independent of the direction. Start far enough inside a prescribed
cone that the whole tube lies there. This proves the exterior
criterion for every simple. The realization of sums is given below.

Here are the consequences for the physical tensor construction of
\cite[Sec.~2.2]{BKII}. Fix a forbidden direction. The weak cone
algebras $\mathcal R(C)$ for cones whose angular closures miss
this direction form a directed family. One can widen the angular
interval slightly and move the apex back to contain finitely many
given cones. Write $\mathcal B_{\rm dir}$ for the norm closure
of their union, suppressing the faithful $\pi_0$.

Any selected representation has a unique extension normal on
these cone algebras. On each one use the exterior unitary for
a disjoint cone, then use weak density on inclusions. When the
representative fixes the exterior of an allowed cone, its
extension sends $\mathcal R(C)$ into $\mathcal R(C[s])$ for
each larger $C$. Indeed the images of the spins in $C$ commute
with all exterior spins and Proposition~\ref{pr:spread} applies.
Thus it defines an endomorphism $\widehat\rho$ of
$\mathcal B_{\rm dir}$. Every bounded intertwiner between
representatives localized in a common $C$ lies in
$\mathcal R(C[s])$ by the same commutation and intertwines the
extensions by normality. This includes arbitrary changes of
localized representatives. For the actual scans one may even
keep $C$ itself if it contains all gates, by the prefix formula.

\subsection{Disjoint fusion and the sense of exchange}\label{ss:returnedbraid}
Work first with upward vertical layouts and exclude the downward
direction. Use composition of the extensions for the tensor on
objects. On arrows $S:X\to X'$ and $T:Y\to Y'$ it is
$S\boxtimes T=S\widehat\rho_X(T)=\widehat\rho_{X'}(T)S$.
On disjoint tubes the prefix unitaries commute and each extension
fixes the other weak tube algebra. Thus the combined scan is the
product. The same holds for arrows supported on the two separate
tubes, by taking the two strong limits on bounded sets.

Use a common level coordinate on vertical scans. Increase
the horizontal spacing $L$ by ordered transport so that even
adjacent tracks, including a one-step sideways move, have
disjoint gate and witness neighborhoods. Write $X_r$ for the
layout starting at $r$ and $p_X=L|X|$ for its length, including
one final gap. Then $(XY)_r=X_r Y_{r+p_X}$.

Let $D_X(r,s)$ be the returned unitary for ordered displacement
from $r$ to $s$. Its remote matrix in \eqref{eq:retarrow} can
be the actual horizontal hops. For one step compare consecutive
levels by the empty plaquettes, in both directions. Longer
motions compose, with the intermediate prefixes cancelling.
In particular $D_X(s,t)D_X(r,s)=D_X(r,t)$. Disjointness for
one step and then interchange give
\[
 D_{XY}(r,s)=D_X(r,s)\boxtimes D_Y(r+p_X,s+p_X).
\]
Suppress zero starting coordinates. Slide only the second packet
to obtain the tensor comparison
\[
 J_{X,Y}=1\boxtimes D_Y(0,p_X):
        \rho_X\rho_Y\longrightarrow\rho_{XY}.
\]
Both composites for three packets are now
$1\boxtimes D_Y(0,p_X)\boxtimes D_Z(0,p_X+p_Y)$.
Empty displacements are identities.

For $f:X\to X'$ and $g:Y\to Y'$ naturality requires
\[
  \mathscr S(f\otimes g)J_{X,Y}
       =J_{X',Y'}\big(\mathscr S(f)\boxtimes\mathscr S(g)\big).
\]
Move the second packet first to $u$ beyond the matrices and
witnesses for both configurations. At that spacing disjointness
identifies the product of the returned arrows with the returned
product. Moving back from $u$ to $p_X$ on the input or $p_{X'}$
on the output misses the first packet. These moves are precisely
the ordered transports in the marked tensor, proving the identity.

The physical exchange uses the clockwise displacement of the
second localization relative to the first, avoiding the
forbidden direction. In the notation of \cite[Sec.~2.2.3,
Eq.~(1)]{BKII} it is $V^*\widehat\rho(V)$, where $V$ moves the
second charge clockwise to a cone whose spread enlargement is
disjoint from the enlarged first cone. Recall why this works.
Separated localized maps commute on each of the two sets of
spins and the remaining spins, hence on the chart by normality.
If $V,W$ end in a common separated cone, $VW^*$ belongs to its
spread enlargement and is fixed by the first map. The expression
is therefore unchanged. Smaller cones along the open clockwise
interval compare any two choices by overlapping steps, with
apices displaced to maintain the margins. The same argument
for rectangular arrows between the final localizations gives
naturality. For a composite, displacing both constituents into
that cone, or using the composition of the first two maps,
gives the two hexagons by the tensor formula
\cite[Lemmas~2.13--2.15]{BKII}.

To compare two forbidden directions, work with representatives
localized in a single narrow cone avoiding both directions. Every
object can be placed there. Products stay localized there and
are transportable, since one can move both factors by tensoring
their intertwiners into an allowed subcone of any prescribed cone.
On all larger cones common to the two choices the extensions
coincide by normality. This suffices for the products on local
spins and for the tensor of arrows, using the spread enlargement.
For the exchange take a short clockwise angular interval avoiding
both directions, and put its target cone far enough away.
The same $V$ then works in both formulas. Thus both tensor
categories, with all their bounded arrows, have the same full
braided subcategory meeting every equivalence class.

\paragraph{The sign after restoring the reference positions.}
The clockwise displacement above specifies where an auxiliary
localization is put. To read the braid on marks we must also
restore their reference order. Call the first two positions
$\mathrm L=0$ and $\mathrm R=L$. Take an upward $a$ on the left
and $b$ on the right, with $L$ large compared with the spread.
The physical exchange on this disjoint pair is the identity.
Indeed put the two vertical tracks in a common narrow upward
cone. Tilt the second to a clockwise cone beyond it, starting
far to the right. The old right track and this new cone fit in
a cone with vertical left boundary whose spread enlargement
still misses the left track. Hence the left scan fixes the
actual intertwiner $V$ by Proposition~\ref{pr:spread}.
Write $\varepsilon$ for physical exchange and
$U_a=D_a(0,L)$, $U_b=D_b(L,0)$. Naturality at this
disjoint pair gives
\[
 J_{b,a}\varepsilon(\rho_a,\rho_b)J_{a,b}^*
       =U_b\boxtimes U_a=U_b\widehat\rho_{b,\mathrm R}(U_a).
\]
Write $A_{i,n},B_{i,n}$ for the vertical prefixes of $a,b$
from $i=\mathrm L,\mathrm R$. The horizontal caps $d_{a,n}$ and
$d_{b,m}$ go from left to right at level $n$ and right to left
at level $m$. The approximants in \eqref{eq:retarrow} are
\[
  u_{a,n}=A_{\mathrm R,n}^*d_{a,n}A_{\mathrm L,n},
  \qquad u_{b,m}=B_{\mathrm L,m}^*d_{b,m}B_{\mathrm R,m}.
\]
Fix $h$ larger than the gate and cap buffers and let $m=n+h$.
All later gates miss $u_{a,n}$, so on that operator
$\widehat\rho_{b,\mathrm R}$ is conjugation by $B_{\mathrm R,m}^*$
on the left and $B_{\mathrm R,m}$ on the right. With
$B_{i,m:n}=B_{i,m}B_{i,n}^*$ we get
\begin{align*}
 u_{b,m}\widehat\rho_{b,\mathrm R}(u_{a,n})
 &=B_{\mathrm L,m}^* d_{b,m}A_{\mathrm R,n}^*
             d_{a,n}A_{\mathrm L,n}B_{\mathrm R,m}\\
 &= (A_{\mathrm R,n}B_{\mathrm L,n})^*
      \big[B_{\mathrm L,m:n}^*d_{b,m}d_{a,n}B_{\mathrm R,m:n}\big]
          (A_{\mathrm L,n}B_{\mathrm R,n}).
\end{align*}
The first equality cancels adjacent $B_{\mathrm R,m}$ factors.
In the second, $A_{\mathrm R,n}^*$ can pass the higher cap and
the opposite track. The two outer parentheses are exactly the
output and input prefixes at level $n$. As $n\to\infty$, normality
on the common upward cone and bounded strong-$*$ multiplication
give the limit $U_b\widehat\rho_{b,\mathrm R}(U_a)$.

On $z\in M_t(ab)=\Hom(\one,t\,ab)$ the bracketed rectangle
eventually lies beyond the stationary marker. Read from right
to left, $b$ rises, $a$ passes below it, and $b$ moves left and
descends. The vector from $a$ to $b$ turns counterclockwise by
a half turn (Figure~\ref{fig:two-height}). The output is
$(1_t\otimes c_{a,b})z$. By \eqref{eq:retarrow} these references
determine the full intertwiner, giving
\[
       J_{b,a}\varepsilon(\rho_a,\rho_b)J_{a,b}^*
                           =\mathscr S(c_{a,b}).
\]
Naturality and the hexagons extend the comparison to all packets.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.87cm,y=.69cm,>=Stealth,font=\small]
\draw[gray,densely dotted] (-1,0)--(4.5,0) (-1,1.65)--(4.5,1.65);
\node[left] at (-1,0){$n$}; \node[left] at (-1,1.65){$m$};
\draw[line width=1.1pt,teal!68!black,->] (0,0)--(3.55,0)
 node[midway,below] {$a$};
\draw[line width=1.1pt,orange!82!black,->] (3.7,.08)--(3.7,1.65);
\draw[line width=1.1pt,orange!82!black,->] (3.7,1.65)--(0,1.65)
 node[midway,above] {$b$};
\draw[line width=1.1pt,orange!82!black,->] (0,1.65)--(0,.13);
\fill (0,0) circle (1.6pt);\fill (3.7,0) circle (1.6pt);
\node[below] at (0,-.11){$\mathrm L$};\node[below] at (3.7,-.11){$\mathrm R$};
\end{tikzpicture}
\caption{The two prescribed caps after cancelling the common vertical
prefixes. First $b$ rises at $\mathrm R$. Then $a$ crosses below it, and $b$
returns on the upper cap and descends at $\mathrm L$. The displacement from
$a$ to $b$ turns from right to left through the upper half-plane.}
\label{fig:two-height}
\end{figure}

\paragraph{Matrix units in a spare subcone.}\label{pr:spare}
Choose disjoint translates of a proper check of footprint dimension $d$ and normalized rank $0<t<1$. Such a check exists by nonzero ground rank and \eqref{eq:tqo1} in the nonscalar periodic case. Group $k$ copies with $t^k\le1/d$. After a local unitary their joint passing space lies in $|0\rangle\otimes\CC^{d^{k-1}}$. The resulting $d$-level spin coordinates, one per group, have value zero outside finitely many groups on every local vacuum vector. Let $E$ be their joint zero projection. For every finite string $x$, an onsite permutation $U_x$ carries $E\HH_0$ onto the subspace with that string. These subspaces are orthogonal and exhaust $\HH_0$ by density. This spare-coordinate construction gives matrix units $U_xEU_y^*$ for a unital $B(\ell^2)$ in the genuine subcone. Partition the countable string basis into the required nonzero finite or countable number of infinite parts. Bijections onto these parts give isometries with orthogonal ranges of sum one.

\paragraph{Direct sums of localized charges.}\label{pr:sums}
Choose a scan $\rho_i$ for each summand, with every gate in one
cone $C$, and take the isometries $s_i$ there. For each larger
allowed cone $D$ the prefixes and normality give
$\widehat\rho_i(\mathcal R(D))\subseteq\mathcal R(D)$.
The strongly convergent sum
$\rho(B)=\sum_i s_i\widehat\rho_i(B)s_i^*$
therefore defines a normal unital endomorphism on that algebra.
On the spins it fixes the exterior of $C$. The maps agree on
inclusions and define an endomorphism of the directed chart. Transporting
each simple and choosing a new family of isometries realizes the same
Hilbert sum in any prescribed cone. In a composition with a second sum
using $t_j$, the isometries are $s_i\widehat\rho_i(t_j)$ and resolve the
identity. For two sums made from the same chosen simple representatives,
Schur's lemma gives all bounded multiplicity matrices between identical
types. Their finite rectangular truncations are sums of the cone
matrix units between those copies. Their uniformly bounded strong-$*$
limits are therefore in that cone algebra and intertwine the normal
extensions. This argument applies to any such representative family
with normal chart extensions and the indicated cone isometries.

The multiplicity formula following \eqref{eq:retnew} exhausts the
finite-defect simples by singleton scans as the dual label varies.
The two-exterior density and the rectangular reference-line
decomposition therefore identify every selected representation,
and every Hilbert-space intertwiner, with the sum realization just
described. Its tensor and exchange transport along these unitary
identifications.

\paragraph{The finite-statistics cutoff.}\label{pr:cutoff}
Suppose $X$ has conjugate maps
$R:\one\to\bar X X$ and $\bar R:\one\to X\bar X$.
Cut the snake on $X$ at both ends by a nonzero projection
$e_i\in\End(X)$. Its norm gives $1\le a_i b_i$, where
\[
 a_i=\|(1_{\bar X}\otimes e_i)R\|,\qquad
 b_i=\|(e_i\otimes1_{\bar X})\bar R\|.
\]
For any finite family of mutually orthogonal $e_i$, simplicity
of the unit and orthogonality give
$\sum_i a_i^2\le\|R\|^2$ and $\sum_i b_i^2\le\|\bar R\|^2$.
Thus $\#\{e_i\}\le\sum_i a_ib_i\le\|R\|\,\|\bar R\|$.
This excludes every infinite multiplicity. Conversely all finite
sums have conjugates via $\mathscr S$. The complete
finite-statistics category, including its projection splittings,
is therefore unitarily braided equivalent to $\mathscr M$ with
its counterclockwise braiding.

\section{The inverse of the double-exchange matrix}\label{s:transparent}
We use the canonical unitary ribbon structure
\cite[Theorem~3.5]{UCT} and its positive spherical trace. Write
$d_x$ for simple dimensions, $\mathcal D_{\mathscr M}=\sum_x d_x^2$
and
\[
 M_{x,t}=c_{t,x}c_{x,t},\qquad S_{xt}=\Tr_{xt}(M_{x,t}).
\]
Our $S$ is unnormalized. A priori it could be singular. We will
construct the inverse of $(S_{xt}/(d_xd_t))_{xt}$ by measuring
two rings of spins in the vacuum.

\subsection{The algebra on a ring}
Take a circular or square ring of radius $R$ and half-width
$h$, using the Euclidean or sup distance to the center.
We write $A_h$ for its spins and take
$w_0$ larger than $2c_0$ plus four check diameters.
Consider operators in $\A(A_h)$ commuting with all checks,
modulo those killing the passing space of $A_{h+w_0}$.
We use Haah's null ideal \cite[Def.~IV.5, Lemma~IV.6]{Haah}
with $w_0$ as an upper bound on the interaction range. Indeed, for an invariant killing that space, expand the
complement of its passing projection according to the first
failed check. Each term in the resulting sum is killed by that
check on both sides. The converse follows by compression.

\begin{corollary}\label{cor:annular}
For $w_0\le h\le R/10$ and $R$ sufficiently large, this
quotient is the algebra of functions on the types. Inclusions
at different widths are the identity in these coordinates.
\end{corollary}
\begin{proof}
Omit all checks meeting the open inner disk of radius
$R-h-w_0$, calling the omissions $F$. Their supports fit
in this disk enlarged by one range. By Theorem~\ref{th:tree}(i)
a section of $L_F$ fits strictly inside the inner rim of $A_h$.
Every ring invariant acts on the spaces $K_{t,F}$ and commutes
with that section. Its action is scalar on each $K_{t,F}$ by
\eqref{eq:def}. A single reference line at the center therefore
reads the scalar on the whole block. All types occur there, and
Proposition~\ref{pr:types} supplies each indicator function on
these lines. For a circular rim use a disk for $I$ in
Lemma~\ref{lem:collar}.

If all readings vanish, apply \eqref{eq:local-test} in the
disk of radius $R+h$. All the required retained checks lie
in $A_{h+w_0}$. Conversely, the center references pass the
ring checks. This identifies the kernel. The same references
work at every width.
\end{proof}

\subsection{Breaking one detector into two arcs}\label{ss:meridian}
Use two circles of the same large radius $R$ with centers
$0$ and $(0,R)$, taking $R$ in the coarse period lattice.
Choose fixed-width representatives $Z_b,Y_x$ of the indicator
functions of $b,x$ on the two rings, respectively. In particular
$Z_bh_a=\delta_{ba}h_a$ on a line at the first center. Split
the first ring into its western and eastern arcs, assigning
the dividing sites to one side. Use the coefficient expansion
of Section~\ref{s:disks} to write
\[
              Z_b=\sum_j A_j D_j
        \qquad(A_j\ \text{west},\quad D_j\ \text{east}).
\]
Only checks in fixed northern and southern neighborhoods
can be disturbed by either coefficient. Define
\begin{equation}\label{eq:twist-pair}
                 F_{bx}=\sum_j\langle\Omega,A_jY_xD_j\Omega\rangle .
\end{equation}
This is Haah's twist pairing \cite[Defs.~II.1--II.2]{Haah}.
At the western overlap $Z_b$ multiplies on the left and at
the eastern one on the right. The expression is independent of
the expansion by bilinearity. All entries are finite local
expectations, also obtained on a sufficiently buffered open
square by Lemma~\ref{lem:erase}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\begin{scope}
\draw[line width=3.8pt,sea!65] (0,1.52) circle(1.52);
\draw[line width=3.8pt,linkblue!80] (0,1.52) arc (90:270:1.52);
\draw[line width=3.8pt,rust!78] (0,1.52) arc (90:-90:1.52);
\foreach \x in {-1.316,1.316}{
 \draw[ink] (\x,.76) circle(.19);}
\fill[ink] (0,0) circle(.042) node[below]{$a$};
\foreach \y in {1.52,-1.52}{
 \filldraw[fill=white,draw=ink](-.125,\y-.125)rectangle(.125,\y+.125);}
\node[anchor=east,linkblue] at (-1.67,-.18){$A_j$};
\node[anchor=west,rust] at (1.67,-.18){$D_j$};
\node[sea,anchor=east] at (-1.5,2.6){$Y_x$};
\draw[sea](-1.43,2.6)--(-1.16,2.5);
\node[anchor=east] at (-1.32,.85){\scriptsize $A_jY_x\;\;$};
\node[anchor=west] at (1.32,.85){\scriptsize $\;\;Y_xD_j$};
\draw[->,thick] (0,.12)--(0,.72);
\draw[thick,linkblue,->] (0,.72)--(-.64,.72)--(-.64,2.22)--(-.12,2.22);
\draw[thick,rust,densely dashed,->] (0,.72)--(.64,.72)--(.64,2.22)--(.12,2.22);
\draw[->,thick] (0,2.22)--(0,3.42)node[above]{$p$};
\end{scope}
\begin{scope}[shift={(6.5,0)}]
\draw[gray!55,densely dashed] (0,-1.64)--(0,3.36);
\fill[ink] (0,-1.52)circle(.055)node[right]{$\bar x$};
\fill[ink] (0,1.52)circle(.055)node[right]{$x$};
\fill[ink] (0,3.34)circle(.055)node[above]{$a$ at $p$};
\draw[linkblue,thick,->](-.04,3.22)--(-.04,2.56)--(-1.07,2.56)--(-1.07,.5)--(-.05,.5);
\draw[rust,thick,->](0,.5)--(1.07,.5)--(1.07,2.56)--(.04,2.56)--(.04,3.22);
\draw[linkblue,thick,->] (-1.07,1.93)--(-1.07,1.4);
\draw[rust,thick,->] (1.07,1.16)--(1.07,1.73);
\node[linkblue,anchor=east]at(-1.21,1.62){$T_{\rm L}^*$};
\node[rust,anchor=west]at(1.21,1.62){$T_{\rm R}$};
\draw[sea,line width=.95pt](-.16,1.48)--(-.43,1.48)--(-.43,-1.52)--(-.16,-1.52);
\node[sea,anchor=east] at(-.59,-.52){$R_x/\sqrt{d_x}$};
\end{scope}
\end{tikzpicture}
\caption{The two orders of multiplication at the overlaps
(left) and the relative path after resolving the junctions
(right). The small squares are the only possible defects made
by one arc on the vacuum. The right-hand picture records just
the marked positions and the positive winding, with the cup
indicating the state of the two stationary lines.}\label{fig:north}
\end{figure}
\begin{proposition}\label{pr:inverse}
For every pair of simple labels,
\begin{equation}\label{eq:ringinverse}
               \sum_x F_{bx}\frac{S_{xa}}{d_xd_a}=\delta_{ba}.
\end{equation}
\end{proposition}
\begin{proof}
Fix the rings first. Move the isolated line $h_a$ at the center
to $h_{a,p}$ far above them. Both transports $T_{\rm L},T_{\rm R}$
send $h_a$ to that same vector, by the phase convention on isolated
lines. They follow a common path except for detours to the west
and east of the northern junction (Figure~\ref{fig:north}).
Keep the detours clear of the junctions and of the matrices
that resolve their rows. The west route misses the east arc,
and conversely. Hence
\[
 T_{\rm R} A_j^* h_a=A_j^*h_{a,p},
 \qquad T_{\rm L}D_jh_a=D_jh_{a,p}.
\]
Applying $T_{\rm R}$ to both entries of the inner product gives
\begin{align*}
 \delta_{ba}
   &=\sum_j\langle A_j^* h_a,D_j h_a\rangle\\
   &=\sum_j\langle A_j^* h_{a,p},
                    T_{\rm R}T_{\rm L}^*D_j h_{a,p}\rangle .
\end{align*}

Resolve the two junctions in orthonormal rows by
\eqref{eq:reference}. The columns $A_j^*\Omega,D_j\Omega$
have total $\one$. Thus for northern type $x$ the south has
type $\bar x$, and the marked configuration is the unit vector
$R_x/\sqrt{d_x}:\one\to\bar x x$, where $R_x$ is a standard cup.
Let $\nu$ index the pair of local rows and $e_{x\nu}$ this cup
in those rows. Write
\[
 A_j^*\Omega=\sum_{x,\nu}\alpha_{jx\nu}e_{x\nu},
 \qquad D_j\Omega=\sum_{x,\nu}\gamma_{jx\nu}e_{x\nu}.
\]
On this space $Y_x$ selects exactly the northern type $x$.
Indeed its row identities hold in the disk of the second detector
by Theorem~\ref{th:tree}(ii), whose fixed collar misses the south.
Consequently
\[
       F_{bx}=\sum_{j,\nu}\overline{\alpha_{jx\nu}}\gamma_{jx\nu}.
\]

We need these same coefficients on the input $h_{a,p}$. Impose
the passing input flags at the two junctions. In the isolated
two-junction algebra the input corner is the single vacuum line.
Thus the two vector expansions are identities of \emph{columns}
in that algebra. Choose $p$ beyond their finite witnesses, which
may depend on $R$. By \eqref{eq:rectincl} the identities hold
there with $1_a$ appended to every cup. Use the order south,
north, $p$ on a vertical line, transported to a horizontal row
by an orientation-preserving turn.

The loop from $p$ goes down on the west and up on the east.
It commutes with the two sets of local row matrices and on
the three lines it is $1_{\bar x}\otimes M_{x,a}$. Between
the two unit cups it gives
\[
 \frac{1}{d_x}(R_x^*\otimes1_a)(1_{\bar x}\otimes M_{x,a})
                   (R_x\otimes1_a)
        =\frac{S_{xa}}{d_xd_a}1_a ,
\]
since the left side is scalar on the simple $a$ and its trace
is $S_{xa}/d_x$. This also covers a vacuum label. Orthogonality
of the rows in \eqref{eq:rectgram} now gives
\[
 \delta_{ba}=\sum_x\left(\sum_{j,\nu}
       \overline{\alpha_{jx\nu}}\gamma_{jx\nu}\right)
                       \frac{S_{xa}}{d_xd_a},
\]
as claimed.
\end{proof}

Thus $S$ is invertible. A transparent simple $a$ has
$M_{x,a}=1$ for all $x$, so its normalized column is the
vacuum column and $a=\one$. Naturality on summand isometries
gives the assertion for arbitrary objects.

For later use we give the normalization explicitly.
Closing $x$ produces $\chi_t(x)=S_{xt}/d_t$ on a simple $t$.
Closing the two strands of $xy$ successively gives
$\chi_t(xy)=\chi_t(x)\chi_t(y)$ by the hexagons.
Reversing the closed strand gives
$\chi_t(\bar x)=\overline{\chi_t(x)}$ by duality and unitarity.
Also $S_{xt}=S_{tx}$ by cyclicity.
For the formal sum $r_0=\sum_x d_x x$, rigidity and the
dimension law give $r_0y=d_y r_0$. Thus
$\chi_t(r_0)(\chi_t(y)-d_y)=0$ for all $y$.
A nonzero $\chi_t(r_0)$ would make the normalized column of
$t$ equal to the vacuum column. By \eqref{eq:ringinverse} this
forces $t=\one$, where the value is $\mathcal D_{\mathscr M}$.

We will use this identity on composite strands. For any $Z$ let
$P_{\one}(Z)$ project onto \emph{all} copies of $\one$ in $Z$.
Naturality on simple summands gives
\begin{equation}\tag{5.2a}\label{ex:regularloop}
 \sum_x d_x (R_x^*\otimes1_Z)
    (1_{\bar x}\otimes M_{x,Z})(R_x\otimes1_Z)
         =\mathcal D_{\mathscr M}P_{\one}(Z).
\end{equation}
Taking the trace for $Z=x\bar y$ gives the second equality
below. The first is multiplicativity of $\chi_t$, and the last
formula is obtained by inverting the normalized matrix in
\eqref{eq:ringinverse}.
\begin{equation}\label{eq:orthS}
 \sum_t S_{xt}\overline{S_{yt}}
 =\sum_t d_t S_{x\bar y,t}
 =\mathcal D_{\mathscr M}\delta_{xy},
 \qquad
 F_{bx}=\frac{d_b d_x}{\mathcal D_{\mathscr M}}\overline{S_{bx}} .
\end{equation}
Here we extend $S$ additively. This proves modularity of
$\mathscr M\simeq\C_\omega$. The last identity proves the relation proposed in
\cite[Sec.~II.D, (7)--(10)]{Haah}. With the order of the
overlaps in Figure~\ref{fig:north}, Haah's $\widetilde S$ is
$F$ and his unitary $S$ corresponds to
$\overline S/\sqrt{\mathcal D_{\mathscr M}}$ here.
In particular $F_{\one\one}$ and $F_{b\one}$ determine the
global dimension and every $d_b$.

\section{A cut preserving every lower spin}\label{s:wall}
Keep every lower spin, with algebra $\A_-=\A(\{y<0\})$.
In the upper half-plane $y\ge0$ first impose just the checks
supported there. We need two features of the algebra that remains.
On the two sides of a gap we want to factor every operator
commuting with the gap matrices into a sum of separated products.
We also need a uniform bound on the extra degrees of freedom
such a factorization might introduce.

We obtain both by embedding the \emph{images} of the original
upper intervals in a chain of path spaces. Paths concatenate
at vertices, which will give the factorization in
\eqref{eq:ext}. The bottom strips of a finite spin
window will bound the relative commutants in \eqref{eq:phi}.
This construction of an auxiliary algebra uses no physical
boundary condition.

\subsection{Counting at the bottom of a window}
Let $B$ and $\Theta_+$ be the invariant quotient and passing map
of Section~\ref{s:disks} for the upper half-plane. For a horizontal
interval $J=[p,q]$ let $B_n(J)$ be the image of matrices supported
in $J\times[0,n)$ commuting with all upper checks, even those
extending outside the window. In every upper passing representation
the spins at heights $\ge b$ compress scalarly on the passing space.
Indeed any given finite support there fits in a square whose
$b$-buffer stays above the cut. We take $b\ge1$ in
Lemma~\ref{lem:erase}.

Extend a faithful state of $B_n(J)$ to $B$ and pull it back by
$\Theta_+$. In its GNS representation the orbit of the cyclic
vector under a finite invariant section gives a faithful copy on
a passing subspace $K$. For $n\ge b$, use the deep part of the
window as $S$ in \eqref{eq:geometric}. The whole exterior
commutant compresses into the commutant of the copy, since the
section reduces $K$. Thus
\[
            \dim_\CC B_n(J)\le (\dim h_{J\times[0,b)})^2 .
\]
For each fixed $J$ the increasing images therefore stabilize
at an algebra $B(J)$. We need no height of stabilization uniform
in $J$. These interval algebras generate $B$ and commute on
disjoint intervals.

\begin{lemma}[Bottom strips]\label{lem:slit}
Let $\pi$ be a defining block of $B(J)$. Make up to two cuts,
each either deleting a column or separating two adjacent columns.
If $\mathcal U$ is generated by $\pi B(I)$ on the resulting
component intervals $I$, then, in this block,
\begin{equation}\label{eq:bottom}
            \dim_\CC\mathcal U'\le C,\qquad
      C=d_*^{\,2b(6r+2)},\quad d_*=\max_x\dim h_x .
\end{equation}
This includes adjacent columns, a single column and the ends of $J$.
\end{lemma}

\begin{proof}
Extend a vector state of the block to $B$ and pull back as above.
The orbit under a section of $B(J)$ gives one copy $K$ of the
block. Choose a common section supported in
$D=J\times[0,n)$ with $n>b+r$. On the bottom $b$ rows set aside
the deleted columns and the first and last $r$ columns
of each remaining component. Call these sites $W$. The other
bottom sites form strips $E_i$, one for each nonempty trimmed interval.
The sites $S$ in the rest of $D$ are deep. See
Figure~\ref{fig:slit}.

Consider an arbitrary element $z$ of the commutant of the
\emph{whole} physical matrix algebra on $D$, and a product of
matrices $x_i$ on the $E_i$. For each $i$ the upper checks
touching $E_i$ have product $s_i$ supported in $D$, in the columns
of its component $I$. They miss every other $E_j$ and commute
with $z$. On compressing to $K$ we may insert all $s_i$ on both
sides, obtaining
\[
              P_Kz\prod_i x_i\big|_K
              =(P_Kz|_K)\prod_i\pi([s_i x_i s_i]).
\]
Indeed each sandwiched factor is an upper invariant in that
component and reduces $K$. The first factor commutes with the
whole defining block by the section in $D$. The right side
therefore commutes with $\mathcal U'$. These products span the
commutant of the physical matrix algebra on $S\cup W$, including
the exterior multiplicity. Apply \eqref{eq:geometric} with
$\mathcal L=\mathcal U'$ and remaining sites $W$. There are at
most $b(2+3\cdot2r)$ such sites, or $6br$ for cuts between columns.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.91cm,y=.74cm,font=\small,>=Stealth]
\fill[sea!7] (0,1.1) rectangle (13.2,3.45);
\fill[linkblue!14] (0,0) rectangle (13.2,1.1);
\foreach \x/\y in {0/.58,3.2/4.7,8.6/10.1,12.62/13.2}
 \fill[rust!24] (\x,0) rectangle (\y,1.1);
\draw[black!75] (0,0) rectangle (13.2,3.45);
\draw[black!42] (0,1.1)--(13.2,1.1);
\foreach \x in {3.95,9.35}
 \draw[rust,dashed,thick] (\x,-.12)--(\x,3.45);
\foreach \x/\i in {1.89/1,6.65/2,11.36/3}
 \node[ink] at (\x,.55) {$E_{\i}$};
\foreach \x in {.29,3.95,9.35,12.91}
 \node[rust] at (\x,.55) {$W$};
\node[sea] at (6.65,2.34) {correctable $S$};
\node[anchor=west] at (0,3.85) {$D$};
\draw[<->] (-.33,0)--node[left] {$b$}(-.33,1.1);
\draw[ink,rounded corners=2pt,densely dotted,thick] (4.37,-.08) rectangle (8.93,1.53);
\draw[->,ink] (7.83,2.86)--(8.57,1.55);
\node[anchor=east,ink] at (7.85,2.9) {support of $s_2$};
\draw[black!70,thick] (-.2,0)--(13.4,0);
\node[below] at (3.95,-.12) {$a$};
\node[below] at (9.35,-.12) {$a'$};
\node[below] at (0,-.12) {$p$}; \node[below] at (13.2,-.12) {$q$};
\end{tikzpicture}
\caption{Column deletions at $a,a'$. The bottom strips are trimmed
at the two vertical sides as well as at the deletions. Thus a check
touching a strip stays within its interval. Arbitrary exterior
operators can be included in the same compression.}
\label{fig:slit}
\end{figure}

\subsection{From prefixes to a path chain}
In a defining block $\pi$ of $B(J)$ put $M_s=\pi B([p,s])$,
with $M_{p-1}=\CC$. Resolve the restriction of each simple
$M_s$-space to $M_{s-1}$ as
\[
        K_{s,j}=\bigoplus_i K_{s-1,i}\otimes E^s_{ij}.
\]
We call $j$ a vertex at level $s$ and $E^s_{ij}$ the space
of edges from $i$ to $j$. Removing column $s$ leaves two arms.
Both $Z(M_s)$ and $M_s\cap M_{s-1}'$ commute with the arms.
Lemma~\ref{lem:slit} bounds their dimensions by $C$. These are
the number of vertices and $\sum_{i,j}(\dim E^s_{ij})^2$, respectively.
Iterating the displayed decomposition from level $a-1$ to $b$
gives the path algebra
\begin{equation}\label{eq:path}
 D_J([a,b])=M_b\cap M_{a-1}'=\bigoplus_{i,j} B(P^{[a,b]}_{ij}),\qquad
 P^{[a,b]}_{ij}=\bigoplus_{i_{a-1}=i,\ i_b=j}\bigotimes_{s=a}^b E^s_{i_{s-1}i_s}.
\end{equation}
Interval inclusions concatenate identity operators on new edges, zero paths being omitted. Locality gives $\pi B(I)\subseteq D_J(I)$.

For $I=[a,b]$ the algebra
\[
 P_I=D_J(I)\cap\pi B(I)'=M_b\cap(M_{a-1}\vee\pi B(I))'
\]
commutes with all three intervals $[p,a-1],I,[b+1,q]$,
since the last commutes with $M_b$. Hence
$\dim_\CC P_I\le C$ by the two cuts of Lemma~\ref{lem:slit}.

\paragraph{Keeping all crossing checks.}
On each true lower matrix factor the upper quotient and its passing
map are $B\otimes M_k$ and $\Theta_+\otimes\id_k$, since the matrix
entries of a local invariant are upper invariants, and their finite
kernel witnesses fit in one box. These identities agree as the
lower footprint grows. A crossing check has upper-invariant entries.
The plane vacuum, which passes all upper checks, thus gives a state
on $B\otimes\A_-$ passing every lower and crossing check, including
their finite products. Enumerate the lower and crossing checks.
Choose $J_n$ containing the upper footprints of the first $n$,
with both end margins tending to infinity. Their joint passing
projection in $B(J_n)\otimes\A_-$ is nonzero. Hence \emph{one}
defining block $\pi_n$ of $B(J_n)$ sees this entire product
as nonzero, with the lower factor intact.

Choose orthonormal bases in the edge spaces. On each fixed
interval $I$, the numbers of vertices and edges admit only
finitely many choices. Along a diagonal subsequence they are
eventually constant on every $I$. The matrix entries of the
homomorphisms $B(I)\to D_{J_n}(I)$ are bounded and can be
made convergent in these fixed finite-dimensional coordinates.
The inclusions by concatenation are now fixed as well, so the
limit maps agree under enlargement of $I$. Denote the resulting
two-sided path algebra by $D$, its interval algebras by $D(I)$,
and the homomorphism by $\phi:B\to D$.

For a finite unital matrix algebra $T=\bigoplus_i M_{n_i}$
in any unital algebra, use its matrix units to average onto the commutant,
\begin{equation}\label{eq:finite-twirl}
          \mathcal E_T(x)=\sum_{i,a,b}n_i^{-1}e^i_{ba}x e^i_{ab}.
\end{equation}
This is conjugation averaged over the central signs and the
clock and shift in each block. Apply it on $D(I)$ to the
images of matrix units of $B(I)$, with zero for any missing
summand. These averages are idempotent linear maps on the
fixed vector space $D(I)$ and converge in norm. The trace
\emph{as a linear map} equals the dimension of the range,
which for the approximants is bounded by the two-cut estimate
on $P_I$. Taking the limit gives
\begin{equation}\label{eq:phi}
              \dim_{\CC}(D(I)\cap\phi B(I)')\le C
                      \quad\text{for every interval } I.
\end{equation}

Each vertex extends one step to the left by unitality of the
prefix inclusion and one step to the right by faithfulness in
the represented images. Thus interval inclusions are faithful.
Disjoint intervals commute even when they share an endpoint
vertex, whose label both preserve. The image checks have bounded
horizontal range and retain their projection and commutation
relations. Each fixed finite product has norm one in the limit
by the choice of $\pi_n$. The corresponding closed faces of the
state space have the finite intersection property, so there is a
state satisfying all image checks in
\begin{equation}\label{eq:source}
 C_1=D\otimes\A_-,\qquad C_0=\phi(B)\otimes\A_-\subseteq C_1 .
\end{equation}
The map $\Theta=(\phi\Theta_+)\otimes\id:\A\to C_0$ is unital
and completely positive. It is the identity on lower spins.
Every upper invariant belongs to its multiplicative domain,
as do all lower and crossing checks. Write $\widehat x=\Theta(x)$.
A ground state on $C_1$ pulls back to the unique plane vacuum.
The distinction in \eqref{eq:source} matters below. We can use
the extra matrices in $C_1$ to prepare a vector, while a motion
of a physical charge is read from the original spins by $\Theta$.

\section{A boundary preparation space}\label{s:prepare}
We now use the chain to ask which configurations can be prepared
below the cut, with every other check satisfied. There are three
issues. A multiplicity in the chain representation might be
infinite. Even for finite multiplicities a preparation could
require larger and larger intervals as the target moves. Finally
the product of two preparations must be controlled together with
its adjoint. We address them in this order.

A \emph{wall realization} $y$ consists of a path chain and a map
$\phi$ satisfying Section~\ref{s:wall}, with a state on $C_1$
passing the image checks. We allow all such realizations with
the same bounds on vertices, edges and relative commutants.
Write $(\pi_y,\HH_y,\Omega)$ for the GNS triple. Horizontal shifts
by periods fixing the types preserve this class.

Take $\Gamma=\pi_y\Theta$ and let $R$ be the upper checks.
The original upper invariants are in its multiplicative domain.
For finite omissions $S$ of lower or crossing checks denote by
$E_y(S)$ the space passing all the remaining wall checks.
Their union contains the dense local wall vectors $l\Omega$.
Using the reference lines below the cut,
\eqref{eq:reference} and \eqref{eq:background} give
\begin{equation}\label{eq:mult}
 E_y(S)=\bigoplus_t K_{t,S}\otimes M_t,\qquad b_t(y)=\dim M_t .
\end{equation}
The first factor is the original physical space, the second
the multiplicity supplied by $y$. More explicitly, on
$\bigoplus_t P_t^R\HH_t\otimes M_t$ the map $\Gamma(a)$ is
the compression in \eqref{eq:background}. For an original word
$a=a_k\cdots a_1$ on a vector passing $R$, if the \emph{final}
physical vector again passes $R$, the final projection acts as
the identity. Thus $\Gamma(a)$ gives the full output even when
an intermediate vector fails an upper check. We will use this
for a path that goes up through the cut and returns. Preparations
on the wall itself may use all of $C_1$.

Put the occupied lower references $K_t=h_t\otimes M_t$
together in $K$, with projections $P_t$ and
$D_0=\sum_t\CC P_t$. By \eqref{eq:one-reference},
$P_K C_0|_K\subset D_0$, since products of original upper
invariants and lower matrices span densely in $C_0$.

\paragraph{Preparations on either side of a cut.}
For a finite marked layout $X$ on a sufficiently deep lower row, denote by $H_y(X;s)$ the wall space with these markers about horizontal site $s$ and every other check satisfied. Then
\[
       H_y(X;s)=\bigoplus_t V_X^t\otimes M_t
\]
in transported coordinates. For a singleton $t$, selecting the
line $h_t$ leaves precisely $M_t$. For the empty layout the
original zero-omission space is the vacuum line, so the wall
ground dimension is $b_{\one}(y)$. Lower physical hops identify
the singleton spaces at all horizontal period translates.

\begin{proposition}[A finite window for all references]\label{lem:frames}
In an irreducible representation of a wall ground state, one
finite window realizes the full matrix algebra on $K$, and
\[
                    \sum_t b_t(y)^2\le C .
\]
\end{proposition}
\begin{proof}
Use one section for the orthogonal reference projections $z_t$
in a common lower omission $F$. They can be placed below the
cut by translation. On the wall $K$ is the space satisfying
every check off $F$ and the additional projection
$\sum_t\widehat z_t$. It includes the ground space. In increasing
cofinal windows consider
\[
 N_I=\phi B(I)\otimes\A_-(J)
       \ \subset\ M_I=D(I)\otimes\A_-(J).
\]
Here $J$ is a finite lower footprint increasing to the lower
half-plane. For the inclusion matrix $D_I$ we have
\[
 \|D_I\|_{2\to2}^2\le\sum_{i,j}(D_I)_{ij}^2
       =\dim_\CC(N_I'\cap M_I)\le C
\]
by \eqref{eq:phi}, since the lower factor is full.

Let $\mathcal L_I$ be the image on $K$ of the matrices in $M_I$
commuting with its constraints. Include the reference projections
in the window, so $P_t\in\mathcal L_I$ for every occupied $t$.
These algebras increase. Their lifts in $M_I$ reduce $K$, so
the compression of $M_I'$ commutes with $\mathcal L_I$.
The compression of $N_I$ lies in $\sum_t\CC P_t$ by
\eqref{eq:one-reference}. These are the two hypotheses of
Lemma~\ref{lem:cuts}. With rows indexed by the defining
blocks of $\mathcal L_I$ and columns by occupied types, let
$R_I$ record the ranks of the $P_t$ in those blocks. We get
\[
           \|R_I\|_{2\to2}^2\le\|D_I\|_{2\to2}^2\le C .
\]
Passing to represented images can only remove rows and columns.
The sum of the ranks in each row is the size of the block,
since $\sum_t P_t=1_K$. For $k$ occupied types,
\[
          \dim_\CC\mathcal L_I=\|R_I\mathbf 1_k\|_2^2\le k C ,
          \qquad \mathbf 1_k=(1,\ldots,1)^{\mathsf T}.
\]
Thus the increasing images stabilize at a finite algebra
$\mathcal L$. For any local wall matrix, pinching in its
finitely many incident constraints, including the marker sum
as a single check, realizes its compression in $\mathcal L$.
In the irreducible wall representation every nonzero $\xi\in K$
is cyclic. Consequently $\mathcal L\xi$ is dense in $K$.
It is also finite dimensional, hence equal to $K$. This holds
for every such $\xi$, forcing $\mathcal L=B(K)$. The rank
matrix in this last window has one row with entries $b_t(y)$.
The bound on its squared norm gives the assertion.
\end{proof}

\paragraph{A uniform preparation radius for a fixed layout.}
For a fixed lower layout $X$ and local matrix $l$, list the
core checks and every check touching $l$ or a marker of $X$.
Let $E_0$ be the product of all the checks on this list, including
the vacancies at the cores. For $E_X$ replace the core vacancies
by the required output markers, keeping the remaining checks. For an
unmarked finite omission $S$ simply leave its checks free on output.
Writing $Q_X$ for the whole target projection, we have
\[
               F=E_XlE_0,\qquad F\Omega=Q_Xl\Omega .
\]
Every unlisted check passes and commutes through. With spectators
outside the footprint $F$ makes the endpoint and $F^*$ heals it.
The filtered vacuum vectors span the target densely by cyclicity.
\par
Among realizations whose state is pure, choose $y$ minimizing
$\sum_t b_t(y)$. The set is nonempty by taking an extreme point of
a ground face, and the integers are finite by
Proposition~\ref{lem:frames}. We show that $b_{\one}(y)=1$
and that one finite window, translated with the layout, suffices
to prepare every vector of any \emph{fixed} layout.

Take a sequence of horizontal period shifts tending to infinity
in absolute value. Apply the diagonal extraction of
Section~\ref{s:wall} also to the shifted local state matrices.
Write $z$ for the limit. For each finite list of filtered
operators in $z$, the same finite matrix coordinates and local
filters in the shifted realizations give convergent Gram
matrices. This follows because the flags involve just finitely
many local checks.

First apply the far-translation argument to the empty layout.
Back in $y$, each translated filter eventually misses the fixed
window of Proposition~\ref{lem:frames}. It preserves the ground
space and commutes there with all of $P_{\one}B(K)P_{\one}$.
Thus it is scalar on that space. The Gram matrix of any finite
list of these filtered vacuum vectors has rank at most one,
also in the limit. By density, the ground space in $z$ is the
single line through its vacuum. The GNS commutant preserves
this line, so it is scalar by cyclicity. In particular $z$ is
pure and is itself a competitor for the minimum.

For each type $t$ choose a basis of its reference space in $z$
from the filtered vectors. A positive Gram determinant stays
positive far along the subsequence. Lower transport in $y$
identifies the dimensions at the translated positions. Hence
\[
         b_t(z)\le b_t(y)\quad\text{for every }t,\qquad
         \sum_t b_t(z)\ge\sum_t b_t(y).
\]
Equality holds componentwise, in particular for the vacuum.
By \eqref{eq:mult} this fixes the dimension at the limit for
every fixed layout, even for a finite omission containing
crossing checks. A filtered basis there is therefore still a
\emph{basis} along the subsequence and uses one fixed window.
If the least preparation radii were unbounded, we could have
started with a sequence on which they tend to infinity. This
proves uniformity over the translates. We have used transport
only for lower references.

To prepare a prescribed vector on one side of a vertical cut,
move its marked layout far enough on that side for the fixed radius, prepare
the transported vector there and reverse the certified lower hops.
The field and its check collar can be kept on that side. Reapply
the endpoint filter after the return. The width and clearance may
depend on the finite layout.

\paragraph{Products of preparations.}
Write $H(X)$ for the transported ordered fiber of the chosen
wall and $H(f)$ for the action of a matrix in \eqref{eq:hom}.
Place $X$ to the left of $Y$ with a vertical cut between their
collars. Prepare $u\in H(X)$ and $v\in H(Y)$ by filtered fields
$F,D$ on the respective sides and return the joint ordered
layout. This defines
\begin{equation}\label{eq:mu}
       \mu_{X,Y}:H(X)\otimes H(Y)\longrightarrow H(XY),\qquad
       \mu_{X,Y}(u,v)=Fv=Du
\end{equation}
in separated coordinates. The equality follows by commutation. It gives independence of the choice of either field and of the cut, since two cuts permit a left field beyond the leftmost one and a right field beyond the rightmost. Changing an ordered position by a permitted move carries its field along and leaves the other field untouched on the opposite side. Parking one group before moving the other compares every two separated positions. For naturality place the finite marked matrices $f,g$ and their witnesses on the respective sides, expanding the layouts first. Then $(fg)FD\Omega=(fF)(gD)\Omega$, and these last two fields prepare the transformed vectors on those sides. The ordered returns give naturality in the reference layouts. The vacuum field supplies the unit.

Place three ordered groups $X,Y,Z$ with a cut in each gap.
Before returning the layout, prepare $u,w$ at the two outer feet
by $F=e_1 l e_0$ and $D=f_1 r f_0$. Here $e_0,e_1$ are the
passing and required left output flags, and $f_0,f_1$ the right
ones. Choose disjoint complete check collars. The joint projection
$P$ for the unchanged middle markers and all remaining checks
commutes with the two feet. Their four \emph{full} layout
projections are $Q_{ij}=Pe_i f_j$. Thus $F$ intertwines
$Q_{0j}$ with $Q_{1j}$ and $D$ intertwines $Q_{i0}$ with $Q_{i1}$.
For example $Q_{1j}F=FQ_{0j}$ since $e_1F=F=Fe_0$. This uses
only the strong intersection of commuting checks, even on an
entangled spectator.

\[
 \begin{array}{ccc}
 H(XY)=Q_{10}\HH_y&\xrightarrow{\ D\ }&Q_{11}\HH_y=H(XYZ)\\[-1pt]
 {\scriptstyle F}\!\uparrow &&\uparrow\!{\scriptstyle F}\\[-1pt]
 H(Y)=Q_{00}\HH_y&\xrightarrow{\ D\ }&Q_{01}\HH_y=H(YZ)
 \end{array}
\]
For the top edge prepare any $XY$ vector to the left of the right
cut, moving and returning the whole word on that side. For the right
edge prepare any $YZ$ vector to the right of the left cut in the same
way. Thus each edge is the product on its whole incoming fiber. By
the corner identities its adjoint is the restriction of the
adjoint field. Write $L_u$ for insertion of $u$ on the left
and $D_w$ for insertion of $w$ on the right, with the middle
object determined by the input. Disjoint supports give two
identities on different domains.
\[
 \begin{aligned}
 D_w L_u v &= L_u D_w v   &&(v\in H(Y)),\\
 L_u^* D_w z &= D_w L_u^* z &&(z\in H(XY)).
 \end{aligned}
\]
The upward square gives associativity. In the downward one
take $Y=\one$ and $z=u'\in H(X)$. Since the empty fiber is
one-dimensional, $L_u^*u'=\langle u,u'\rangle\Omega$.
Thus for every $w\in H(Z)$,
\[
       L_u^*L_{u'}w=L_u^*D_w u'
                   =D_wL_u^*u'=\langle u,u'\rangle w .
\]
This is the product Gram identity. In particular $\mu_{X,Z}$
is isometric. We will also need the downward square with
a nonempty middle object.
Conjugating by the ordered returns and restricting the finite matrices
to orthogonal summands gives the same identities on all objects.

For arbitrary unfiltered $l,r$ on the same two supports and
$v\in Q_{00}\HH_y$, the four projections also give
\[
     Q_{11}lr v=P e_1 f_1 lr e_0 f_0 v
               =(e_1l e_0)(f_1 r f_0)v=FDv.
\]
With the middle empty and the outer packets called $X,Y$ this reads
\begin{equation}\label{eq:raw-product}
 Q_{XY}lr\Omega=\mu_{X,Y}(Q_Xl\Omega,Q_Yr\Omega).
\end{equation}
A further projection onto one joint total need not split at the two feet.

For the braid, carry the left group past the right one below the entire finite support of the right field, ending beyond that support. All the moves commute with that field. On the isolated left input this path agrees with ordinary transport by empty plaquette flatness. On the product it is a half exchange, positive with the convention of the two-cap computation. In the resulting order the same right field now lies on the left side of a cut. Hence
\begin{equation}\label{eq:braidprod}
              H(c_{X,Y})\mu_{X,Y}=\mu_{Y,X}\,\mathrm{flip}.
\end{equation}
The motion can translate each packet rigidly, or one may use the hexagons on its constituent words.

\begin{proposition}[The algebra of boundary preparations]\label{pr:etale}
There is a connected commutative separable algebra $(A,m,\eta)$ in $\mathscr M$ with $H(Y)\simeq\Hom(A,Y)$ and $\mu(u,v)=(u\otimes v)m^*$. Its multiplication is a coisometry and $m^*$ is a bimodule section.
\end{proposition}
\begin{proof}
\emph{The representing object.}
Represent the finite additive $*$-functor by $A=\bigoplus_t b_t\,t$,
using the dual multiplicity spaces, and put $q=d_A$. We use
\[
     H(Y)\simeq\Hom(A,Y),\qquad
     \langle f,g\rangle=q^{-1}\Tr_A(f^*g).
\]
On a simple target $t$ this weights the row inner product by
$d_t/q$. Scaling the identifying rows by $\sqrt{q/d_t}$ gives
a natural unitary identification on simples and their orthogonal
sums. In particular $\|1_A\|_{H(A)}=1$.

Set $\delta=\mu_{A,A}(1_A,1_A):A\to AA$. Naturality gives
$\mu(u,v)=(u\otimes v)\delta$. Take $m=\delta^*$ and let
$\eta^*:A\to\one$ represent the empty preparation. The unit,
associativity and \eqref{eq:braidprod} give a unital,
associative, braided commutative multiplication. The single
ground line gives $\Hom(\one,A)=\CC\eta$. From
$\|\eta^*\|_{H(\one)}=1$ we get $\eta^*\eta=q$.

\emph{The adjoint of insertion.}
We now turn one leg of the downward square. This will give
both the Frobenius law and the metric for the charge pairings.
Let $f\in H(X)$, and choose standard cups
$R_X:\one\to\bar X X$, $\bar R_X:\one\to X\bar X$.
Put $L_f v=\mu(f,v)$ and define the antilinear map
\begin{equation}\label{eq:pairmetric}
 J_X f=L_f^* H(\bar R_X)\eta^*\in H(\bar X),\qquad
 \bar R_X^*\mu(f,g)=\langle J_X f,g\rangle\eta^* .
\end{equation}
For the second equality, take the coefficient against the unit
vector $\eta^*$ of $H(\one)$ and move $\bar R_X$ and $L_f$
across the inner product.

For $h:\bar X A\to Y$ bend the first input to get
\[
 \Psi(h)=(1_X\otimes h)(\bar R_X\otimes1_A)\in H(XY),
 \qquad
 \Psi^{-1}(k)=(R_X^*\otimes1_Y)(1_{\bar X}\otimes k).
\]
The two maps are inverse by the snakes. Closing the bent strand
gives $\langle\Psi(h),\Psi(h')\rangle=
q^{-1}\Tr_{\bar X A}(h^*h')$. In particular, set
\[
 B_f=\Psi^{-1}(L_f1_A)
    =(R_X^*\otimes1_A)(1_{\bar X}\otimes f\otimes1_A)
                      (1_{\bar X}\otimes\delta):\bar X A\to A .
\]
Then $\Psi^{-1}(L_f v)=v B_f$ for $v:A\to Y$. Cyclicity of
the trace gives $L_f^*\Psi(h)=hB_f^*$. Applying this to
$L_f1_A$ and using the product Gram identity gives
$B_fB_f^*=\|f\|^2 1_A$.

To compute $B_f^*$ a second way, use right insertion of $1_A$.
The counit law gives
$\Psi(1_{\bar X A})=D_{1_A}(H(\bar R_X)\eta^*)$.
Thus the downward square, now with middle object $\bar X$, gives
\[
     B_f^*=L_f^*\Psi(1_{\bar X A})
       =D_{1_A}L_f^*H(\bar R_X)\eta^*=D_{1_A}J_X f.
\]
Expanding the two expressions yields
\begin{equation}\label{eq:local-adjoint}
 B_f^*=(1_{\bar X}\otimes m)(1_{\bar X}\otimes f^*\otimes1_A)
                         (R_X\otimes1_A)
       =(J_X f\otimes1_A)\delta .
\end{equation}
Since right insertion of $1_A$ is isometric,
$\|J_X f\|^2=q^{-1}\Tr_A(B_f B_f^*)=\|f\|^2$.
Applying the same argument to $\bar X$ gives the reverse
dimension bound, so $J_X$ is antiunitary.

\emph{The Frobenius law.}
At $f=1_A$ write $B=B_f$ and $j=J_A1_A:A\to\bar A$.
Substituting $B^*=(j\otimes1_A)\delta$ and using coassociativity
gives
\[
           (1_{\bar A}\otimes\delta)B^*=(B^*\otimes1_A)\delta.
\]
To unbend this equality use the injective map
\[
 \mathfrak b(T)=(1_{\bar A}\otimes T)(R_A\otimes1_A),
                  \qquad T:AA\to AA .
\]
By the first expression in \eqref{eq:local-adjoint}, the two
sides are $\mathfrak b(\delta m)$ and
$\mathfrak b((m\otimes1_A)(1_A\otimes\delta))$, respectively.
Taking also the adjoint proves
\begin{equation}\label{eq:frob}
 m^*m=(m\otimes1_A)(1_A\otimes m^*)
                  =(1_A\otimes m)(m^*\otimes1_A).
\end{equation}
One can see directly how the downward square detects the
full identity. With both insertions $1_A$, its action on
the unit vector $\Psi(1_{\bar A A})/\sqrt q$ tests the difference $\Delta$ of the
first two terms of \eqref{eq:frob}. The discrepancy is
$\mathfrak b(\Delta)/\sqrt q$ and its squared physical norm is
$q^{-2}\Tr_{AA}(\Delta^*\Delta)$, by closing the bent strand.

For $a\in\End(A)$ let $\bar a=(a^*)^\vee$, the rigid dual
of $a^*$. Slide $a^*$ across $R_A$ in \eqref{eq:local-adjoint}
and apply $1_{\bar A}\otimes\eta^*$ to obtain $J_A a=\bar a j$.
Isometry then gives
\[
  \Tr_{\bar A}(\bar a^*\bar a\,jj^*)=\Tr_A(a^*a)
                            =\Tr_{\bar A}(\bar a^*\bar a).
\]
As $\bar a$ ranges over $\End(\bar A)$ the positive tests
separate matrices. Thus $jj^*=1_{\bar A}$. Equality of the
dimensions and faithfulness of the trace give $j^*j=1_A$.
It follows that $mm^*=\delta^*\delta=BB^*=1_A$. By
\eqref{eq:frob}, $m^*$ is a bimodule section.

Finally $(j\otimes1_A)m^*\eta=B^*\eta=R_A$ by the unit law.
The algebra cup $R^m=m^*\eta$ therefore has the standard
normalization. It solves both snakes with itself by
\eqref{eq:frob} and the unit law.
\end{proof}

\section{The gap measurement and the ordinary center}\label{s:screen}
A pair created on one side of a cut can be separated in two
ways. Their overlap measures exactly the part of the pair
that could have been prepared independently at the two ends.
We first apply this measurement to a vacuum pair with an
additional prepared charge. Closing just one strand then
determines the state on every charge multiplicity space.

The finite algebra of an auxiliary interval $I=I_L\,G\,I_R$ remembers its two endpoint vertices. Fix the endpoints $i,j$ and decompose its path space as
\[
 \bigoplus_{k,l}P^{I_L}_{ik}\otimes P^G_{kl}\otimes P^{I_R}_{lj}.
\]
The center of $D(G)$ distinguishes the internal pairs $k,l$, and its block on the middle factor is the whole matrix algebra. At fixed $i,k,l,j$ the commutant of this action consists of the two outside matrix factors. The product of the endpoint-pair projections on $I_L,I_R$ selects that quadruple. Summing all surviving path blocks gives the finite identity
\begin{equation}\label{eq:ext}
                 D(I)\cap D(G)'=D(I_L)\vee D(I_R).
\end{equation}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.9cm,y=.78cm,>=Stealth,font=\small]
\fill[black!4] (-5.25,0) rectangle (5.25,-2.20);
\draw[black!60] (-5.3,0)--(5.3,0);
\node[anchor=west,font=\scriptsize] at (-5.25,1.5) {original upper spins};
\node[anchor=west,font=\scriptsize] at (-5.25,-1.94) {retained lower spins};
\draw[rounded corners=5pt,densely dashed,black!65,fill=white] (-1.12,-.83) rectangle (1.12,.86);
\node[font=\small] at (0,.42) {$J$};
\fill (0,-.36) circle (2pt);\node[below,font=\scriptsize] at (0,-.34) {spectator $t$};
\draw[very thick,blue!55!black,rounded corners=6pt,-{Stealth[length=2.2mm]}] (-3.35,-.48)--(-3.35,1.1)--(3.6,1.1)--(3.6,-.43);
\draw[very thick,orange!65!black,rounded corners=6pt,-{Stealth[length=2.2mm]}] (-3.35,-.48)--(-3.35,-1.38)--(3.6,-1.38)--(3.6,-.53);
\fill (-4.13,-.48) circle (2.1pt);\node[above left,font=\scriptsize] at (-4.06,-.48) {$X$};
\fill (-3.35,-.48) circle (2.1pt);\node[above right,font=\scriptsize] at (-3.35,-.49) {$Y$};
\fill (3.6,-.48) circle (2.1pt);\node[right,font=\scriptsize] at (3.66,-.48) {$Y$};
\node[above,font=\scriptsize] at (2.15,1.1) {$U_+$};
\node[anchor=west,font=\scriptsize] at (-5.00,-2.47) {boundary path chain};
\node[below,font=\scriptsize] at (2.15,-1.38) {$U_-$};
\draw[|-|,thick] (-5.0,-2.77)--(-.70,-2.77);
\draw[|-|,thick] (-.70,-2.77)--(.70,-2.77);
\draw[|-|,thick] (.70,-2.77)--(5.0,-2.77);
\node[below] at (-2.86,-2.80) {$I_L$};\node[below] at (0,-2.80) {$G$};\node[below] at (2.86,-2.80) {$I_R$};
\end{tikzpicture}
\caption{Both paths carry $Y$ to the right while $X$ stays on the left. Their relative loop encloses the spectator $t$. The three intervals below belong to the boundary path chain. Choose $J$ to contain the physical matrices resolving all defects of the whole gap $G$, then place the endpoints. Both completed routes commute with those matrices.}\label{fig:two}
\end{figure}

\subsection{Two isometries from the same gap}
Fix a finite gap $G$ of the path chain wider than four
horizontal check ranges. We will place the lower feet of the
two endpoint operations strictly on opposite sides of $G$,
however far their supports have to extend outwards. Their
check collars are then disjoint.
Let $T$ consist of all crossing checks whose images meet $G$.
The gap matrices can disturb only these checks. In one omission
include $T$ and all the standard lower lines $h_t$. For an orthonormal
basis $k_{t,j}$ of $K_{t,T}$ take the upper-invariant physical
matrices $|k_{t,j}\rangle\langle h_t|$ in a common finite section,
with the extra flags as in \eqref{eq:reference}. Denote their
wall images by $W_{t,j}$. For the chosen wall $y$ this gives
\begin{equation}\label{eq:spectator}
        E_y(T)=\bigoplus_{t,j} W_{t,j}H(t).
\end{equation}
Each $W_{t,j}$ is isometric on its reference space and their
ranges there are orthogonal. Put the references far enough below
the cut, then choose a disk $J$ around the gap containing all
the physical representatives and witnesses. Fix these choices
once. The interval $G$ lives in the path chain. The disk $J$
is in the original spin plane.

On the left of $J$ prepare an ordered pair $v\in H(XY)$ by a
filtered field $u_v$ supported there, linear in $v$ with a
common finite footprint. Leave $X$ fixed and move $Y$ to the
right of $J$ by the upper or lower path in Figure~\ref{fig:two}.
Take the horizontal parts far above and below $J$. Let
\[
 H=H(XY),\quad \Pi=\operatorname{proj}_{\im\mu_{X,Y}},\qquad
 \Phi_v^+=\widehat{U_+}\,u_v,\qquad \Phi_v^-=U_-u_v .
\]
The hat on $U_+$ applies to the completed physical word. Taking
the image at each step would project away intermediate failures
of the upper checks. The lower word $U_-$ acts on untouched
spins. For the normalized matrix units $V_k=e^j_{ab}/\sqrt{n_j}$
of $D(G)$, $k=(j,a,b)$, set
\[
 \begin{aligned}
 S_G:\HH_y&\longrightarrow\bigoplus_k\HH_y,&
      S_Gh&=(V_kh)_k,\\
 C_\pm:H&\longrightarrow\bigoplus_k\HH_y,&
      C_\pm v&=(\Phi_v^\pm)^\oplus S_G\Omega .
 \end{aligned}
\]
Here we suppress $\pi_y$. By \eqref{eq:finite-twirl},
$\mathcal E(d)=S_G^*d^\oplus S_G$ is the gap average and
$S_G^*S_G=1$.

\filbreak
\begin{proposition}[The two-path measurement]\label{th:gap}
The columns $C_\pm$ are isometries and
\begin{equation}\label{succ:two-route-meter}
    C_-^* C_+=\Pi,\qquad
    (C_+-C_-)^*(C_+-C_-)=2(1-\Pi).
\end{equation}
Their range projections commute and their product projects
onto the common image of the separated subspace. These
statements hold with arbitrary reference factors.
\end{proposition}
\begin{proof}
\emph{Norms and relative motion.}
Both fields $\Phi_v^\pm$ commute with $W_{t,j}$ and their
adjoints. For the upper route use disjointness on the
\emph{original} spins and the multiplicative domain for
the physical rectangular matrices. Their path-chain intervals
can overlap. For $\xi\in H(t)$ the left field first makes
$\mu_{XY,t}(v,\xi)$. The completed routes end with all upper
checks passing, so \eqref{eq:background} reads both outputs
isometrically. Read the lower route forward and the upper
route backward. Then $Y$ travels from left to right below $t$
and returns above it. This is the positive turn
$1_X\otimes M_{Y,t}$ in the initial order $X,Y,t$.

Now take $\zeta=\sum_{t,j}W_{t,j}\xi_{t,j}$ in \eqref{eq:spectator}.
For either pair of signs and any $v,w\in H$,
\[
 \langle\Phi_v^\epsilon\zeta,\Phi_w^\nu\zeta\rangle
    =\sum_{t,j}\langle\Phi_v^\epsilon\xi_{t,j},
                          \Phi_w^\nu\xi_{t,j}\rangle.
\]
Indeed commute $W_{t,j}^*W_{s,l}$ back to the incoming
references as in \eqref{eq:rectgram}. For equal signs the sum
is $\langle v,w\rangle\|\zeta\|^2$ by the product Gram identity.
Apply this to $\zeta=V_k\Omega\in E_y(T)$ and sum over $k$.
This proves the two isometry assertions. On separated inputs
$v\in\Pi H$ the two routes agree. By associativity the last
two factors are a product of preparations, fixed by their
double exchange by \eqref{eq:braidprod}.

\emph{The range of the overlap.}
Let $Q_0$ be the full projection onto the final pair space.
The lower transport $T_0:v\mapsto U_-u_v\Omega$ is unitary
from $H$ onto $Q_0\HH_y$, with inverse the reverse motion.
Since the lower route and the left field miss the gap,
$C_-=S_GT_0$. Hence
\[
          C_-^*C_+v=T_0^*Q_0\,\mathcal E(\Phi_v^+)\Omega .
\]
The averaged field commutes with $D(G)$. Its lower support
consists of two finite sets on opposite sides of the gap,
including the lower part of $u_v$ on the left. Its upper
support fits in some $I=I_L G I_R$. Apply \eqref{eq:ext}
to each lower matrix coefficient. The result is a sum of
products $l_jr_j$ of separate endpoint fields. Equation
\eqref{eq:raw-product} and ordered return therefore put
$C_-^*C_+v$ in $\Pi H$. This uses the full $Q_0$, with no
restriction on the joint charge.

For every $w\in\Pi H$ we also have
\[
   \langle w,C_-^*C_+v\rangle
       =\langle C_-w,C_+v\rangle
       =\langle C_+w,C_+v\rangle=\langle w,v\rangle.
\]
Together with the range inclusion this proves $C_-^*C_+=\Pi$.
Its adjoint is the same projection. Thus the images of
$(1-\Pi)H$ are orthogonal, and the images of $\Pi H$ coincide.
This gives the remaining identities, also after tensoring
with any reference space.
\end{proof}

\begin{corollary}[Separation of the two legs]\label{pr:screen}
For a morphism $f:XY\to A$ the following conditions are equivalent.
\begin{align}
 m(f\otimes1_A)(1_X\otimes M_{Y,A})&=m(f\otimes1_A),\label{eq:central}\\
 f^*&\in\im\mu_{X,Y}.\label{eq:separated}
\end{align}
\end{corollary}
\begin{proof}
Take the adjoint of \eqref{eq:central}. Since a unitary and
its inverse have the same fixed vectors, the resulting test
is invariance of $(f^*\otimes1_A)m^*$ under $1_X\otimes M_{Y,A}$.
Postcompose the last output with each $\xi:A\to t$. These
rows separate morphisms, so naturality makes the test equivalent to
\begin{equation}\label{eq:projected}
 (1_X\otimes M_{Y,t})\mu(f^*,\xi)=\mu(f^*,\xi)
\end{equation}
for every such row and every simple $t$. It therefore gives equality
of the two columns at $f^*$ by \eqref{eq:spectator}. The measurement
gives \eqref{eq:separated}. Conversely a product satisfies
\eqref{eq:projected} by the two exchanges in \eqref{eq:braidprod}.
One may first decompose $X,Y$ into simples and then use naturality.
\end{proof}

\subsection{Reading all copies of a charge}
Keep $G,T,J$ and all the rows of \eqref{eq:spectator} fixed.
Decompose each $V_k\Omega$ in these rows, writing
\[
   \xi_{ti}=W_{t,j}^* V_k\Omega\in H(t),
       \qquad i=(j,k),\qquad b_t=\dim H(t),\quad q=d_A .
\]
These are the columns we will measure. In particular the positive
matrices $\rho_t=\sum_i|\xi_{ti}\rangle\langle\xi_{ti}|$ satisfy
\[
 \sum_t\Tr(\rho_t)=\sum_{k,t,j}\|W_{t,j}^*V_k\Omega\|^2
                 =\sum_k\|V_k\Omega\|^2=1 ,
\]
where $\Tr$ is the ordinary Hilbert-space trace. Varying the
moving packet changes the test on $\rho_t$ while leaving the
columns themselves fixed. Every path can avoid~$J$.

\begin{theorem}[The charge distribution in a gap]\label{th:matrixgap}
For every simple $t$,
\begin{equation}\label{eq:gauss-read}
     \sum_i|\xi_{ti}\rangle\langle\xi_{ti}|=
          \frac{d_t}{q}1_{H(t)},\qquad
                  q^2=\mathcal D_{\mathscr M}.
\end{equation}
In particular charge $t$ has probability $d_t b_t/q$.
The formula is on the reference multiplicities and requires
no tracial state on the algebra of the gap.
\end{theorem}

\begin{proof}
Write $D_f z=\mu(z,f)$, with $L_f$ for left
insertion. We use the antiunitaries of \eqref{eq:pairmetric}.

\emph{Pairing two preparations.}
Put $v_x=R_x\eta^*\in H(\bar x x)$ and
$p_x=\Pi_{\bar x,x}v_x$, indexing the separated projections
by their two packets. For orthonormal bases $(u_i)$ of
$H(\bar x)$ and $(v_j)$ of $H(x)$ we have
\[
   \|p_x\|^2
     =\sum_{i,j}|\langle v_x,\mu(u_i,v_j)\rangle|^2
     =\sum_{i,j}|\langle J_{\bar x}u_i,v_j\rangle|^2=b_x .
\]
The middle equality is \eqref{eq:pairmetric}, since the cups
$R_x$ and $\bar R_{\bar x}$ agree up to a phase in the chosen
dual coordinates. The last equality uses antiunitarity.

\emph{An extra strand.}
For a simple $s$ and any $f\in H(s)$ let $X=\bar x$, $Y=xs$
and take
\[
 z=D_f v_x=R_x\otimes f,\qquad z'=(1_{\bar x}\otimes M_{x,s}^{-1})z .
\]
For an orthonormal basis $(u_i)$ of $H(\bar x)$, the projection
onto separated products is $\Pi_{X,Y}=\sum_i L_{u_i}L_{u_i}^*$.
Use the downward square to move $D_f$ past the adjoints, then
the upward square to move it past the insertions.
\[
 \Pi_{X,Y}z=\sum_i L_{u_i}D_f L_{u_i}^*v_x=D_f p_x .
\]
In every term of this product of three preparations the last
two are fixed by $M_{x,s}$ by \eqref{eq:braidprod}. Thus $z'$
pairs with $\Pi_{X,Y}z$ just as $z$ does. Since
$\|D_f p_x\|^2=\|f\|^2\|p_x\|^2$, we have
\begin{equation}\label{eq:two-cup-tests}
           \langle z',\Pi_{X,Y}z\rangle=b_x\|f\|^2 .
\end{equation}

\emph{Closing the moving strand.}
Read the left side of \eqref{eq:two-cup-tests} as
$\langle C_+z',C_-z\rangle$, using $C_+^*C_-=\Pi_{X,Y}$.
With this order the lower route is followed by the reverse of
the upper one. The expansion in \eqref{eq:spectator} gives
\[
 \sum_{t,i}\langle D_{\xi_{ti}}z',
        (1_{\bar x}\otimes M_{xs,t})D_{\xi_{ti}}z\rangle .
\]
For $\xi=\xi_{ti}$, $D_\xi z=R_x\otimes\mu(f,\xi)$.
In the first entry of the inner product $D_\xi z'$ carries
the extra factor $1_{\bar x}\otimes M_{x,s}^{-1}\otimes1_t$.
Moving it to the second entry takes its adjoint. The two
factorizations of the full twist given by the hexagons are
\begin{equation}\label{eq:fulltwist}
 (M_{x,s}\otimes1_t)M_{xs,t}
       =M_{x,st}(1_x\otimes M_{s,t}).
\end{equation}
The rightmost turn fixes $\mu(f,\xi)$ by \eqref{eq:braidprod}.
Thus the only operator remaining between the $x$ cups is
$M_{x,st}$. Summing with weight $d_x$ gives by
\eqref{ex:regularloop} on $Z=st$
\[
 \sum_x d_x b_x\|f\|^2
   =\mathcal D_{\mathscr M}\sum_{t,i}
           \|H(P_{\one}(st))\,\mu(f,\xi_{ti})\|^2 .
\]
Only $t=\bar s$ contributes. There
$P_{\one}(s\bar s)=\bar R_s\bar R_s^*/d_s$, so
\eqref{eq:pairmetric} gives
\[
 q\|f\|^2=\sum_x d_x b_x\|f\|^2
       =\frac{\mathcal D_{\mathscr M}}{d_s}
              \sum_i|\langle J_s f,\xi_{\bar s i}\rangle|^2 .
\]
\emph{Recovering the matrix.}
As $f$ varies, $J_s f$ ranges over $H(\bar s)$ without changing
its norm. Put $t=\bar s$. The equation just proved determines
$\langle h,\rho_t h\rangle$ for every $h\in H(t)$. By polarization,
\[
      \rho_t=\frac{q d_t}{\mathcal D_{\mathscr M}}1_{H(t)} .
\]
This includes the zero space. Taking the sum of ordinary traces
gives $1=q\sum_t d_t b_t/\mathcal D_{\mathscr M}
          =q^2/\mathcal D_{\mathscr M}$, proving \eqref{eq:gauss-read}.
\end{proof}

For comparison, the vacuum test $s=\one$, $f=\eta^*$ before
summing over $x$ reads
$b_x=\sum_t(S_{xt}/d_t)\Tr(\rho_t)$.
It sees only traces. Substituting \eqref{eq:gauss-read} gives
$Sb=qb$ for $b=(b_t)_t$. This also fixes the Gauss sum.
Indeed $c_{A,A}R^m=R^m$, so the twist of $A$
is trivial. In the standard cup formula
$((R^m)^*\otimes1)(1\otimes c_{A,A})(R^m\otimes1)$,
slide the crossing through the cup by naturality and cancel
by the snake. Hence $\theta_t=1$ when $b_t>0$.
Balancing gives $\sum_x d_x\theta_x S_{xt}=G_+ d_t/\theta_t$
for $G_+=\sum_x d_x^2\theta_x$, since
$\sum_x d_x N_{xt}^y=d_t d_y$ for the fusion multiplicities.
Multiplying by $b_t$ and summing over $t$ gives $q^2=G_+q$,
so $G_+=q$.

\subsection{Unitary free modules and their half-braidings}\label{ss:free}
By Proposition~\ref{pr:etale} and \eqref{eq:gauss-read} the
algebra $A$ is Lagrangian. The hypotheses of
\cite[Cor.~4.1]{DMNO} now hold. We give the equivalence in
coordinates to specify its orientation, its adjoints and the
induction maps. Write $\F=\mathscr M_A$ for the category of right
modules. The functors to be compared are
\[
 \mathscr M\xrightarrow{\ B\ } Z(\F)
           \xrightarrow{\ U\ }\F,\qquad
 F=UB,\qquad F\dashv G,\qquad U\dashv I .
\]
Here $F$ is free and $G$ forgets the action, whereas $U$ forgets
a half-braiding and $I$ is central induction.

\paragraph{Free modules.}
Use the second left action of \cite[Sec.~3.3, (16)]{DMNO}.
On a right module $(N,r)$ it is
$r\,c_{N,A}^{-1}:AN\to N$. This choice will put the positive
braiding on the central lift. In the free coordinates of
\cite[Sec.~4]{JSW}, $F(V)=VA$ and a module map
$T:F(V)\to F(W)$ is determined by its generator $g$.
\[
    g=T(1_V\otimes\eta),\qquad T=(1_W\otimes m)(g\otimes1_A).
\]
Its ambient adjoint $(g^*\otimes1_A)(1_W\otimes m^*)$ is right
linear by \eqref{eq:frob}. In these coordinates the quotient
from $F(V)\otimes F(W)$ to $F(VW)$ is
\[
 q_{V,W}=(1_{VW}\otimes m)(1_V\otimes c_{W,A}^{-1}\otimes1_A).
\]
It is balanced by associativity, commutativity and the hexagon.
Putting $\eta$ in the first free $A$ slot in $V A W A$ induces
the inverse on the balanced quotient. Indeed the balancing
relation moves an arbitrary first $A$ to its action on $WA$.
Since $mm^*=1_A$, $q_{V,W}$ is a coisometry. Thus for free
arrows $T,S$ their tensor product in these coordinates is
$q'(T\otimes S)q^*$, with $q'$ the target quotient. Applying
the same formula to $T^*,S^*$ shows that the tensor product
preserves adjoints. Concatenation of free objects identifies the
associativity and unit maps with identities.

Every action $r:NA\to N$ has a right-linear section
\[
        s_N=(r\otimes1_A)(1_N\otimes m^*\eta).
\]
Right linearity follows from the two bimodule identities for
$m^*$, and $rs_N=1_N$ follows from $mm^*=1_A$ and the unit.
The range of the free-module idempotent $s_N r$ is also the
range of an orthogonal module projection. Take the support
of $(s_Nr)(s_Nr)^*$ by finite-dimensional functional calculus.
Thus projection completion gives all modules. It has the
finite generator $\bigoplus_{i\in\Irr(\mathscr M)}F(i)$ and
simple unit since
$\End_\F(A)\simeq\Hom_{\mathscr M}(\one,A)=\CC$.
The strong free functor carries duals to duals, and the dual
of a summand is a summand of the dual. This makes $\F$ a
unitary fusion category.

\paragraph{The sign of the central lift.}
The functor $F$ sends $f$ to $f\otimes1_A$. We lift $F(X)$
with the unitary half-braiding $F(c_{X,Y})$ against $F(Y)$.
To test naturality against \emph{every} free arrow, take its
generator $g:Y\to Y'A$. On generators the test reads
\[
 (1_{Y'}\otimes c_{X,A}^{-1})(g\otimes1_X)c_{X,Y}
              =(c_{X,Y'}\otimes1_A)(1_X\otimes g),
\]
since expanding $c_{X,Y'A}$ by the hexagon cancels the inverse
crossing on the left. Thus the half-braidings restrict to
orthogonal module summands. Their two hexagons descend from
those of $c$, giving the strong braided unitary lift $B$.
Our convention for a half-braiding is
$X\otimes V\longrightarrow V\otimes X$ as in
\cite[(5)]{BKI} and \cite[(2)--(3)]{BKII}.

\paragraph{The ordinary right adjoint.}
Recall the induction calculation for the center, cf.\
\cite[Thm.~8.2]{Kir} in the spherical case. We give the
argument for any fusion category $\mathcal E$ over $\CC$.
Put $U:Z(\mathcal E)\to\mathcal E$ for forgetting the
half-braiding. Choose left duals with evaluation $i^\vee i\to\one$.
The right adjoint $I$ has
\begin{equation}\label{eq:ordinary-induction}
                  UI(N)=\bigoplus_{i\in\Irr\mathcal E} iN i^\vee .
\end{equation}
Indeed, denoting the right side by $D$, we have
\[
  \Hom(T,YD)
   \simeq\bigoplus_i\Hom(Ti,YiN)
   \simeq\operatorname{Nat}_{X}(TX,YXN).
\]
The first map evaluates the last $i^\vee i$ on the $i$-summand.
The second uses that a natural family is determined freely
on simple representatives. For $Y=\one$ and $T=D$ let
$\lambda_X:DX\to XN$ correspond to $1_D$. The family
$X\mapsto\lambda_{YX}$ now specifies a unique
$\sigma_Y:DY\to YD$ by
\[
           (1_Y\otimes\lambda_X)(\sigma_Y\otimes1_X)=\lambda_{YX}.
\]
This equation gives naturality and the unit by uniqueness.
Applying it first to $Y$ and then to $Z$ gives the same
family $\lambda_{YZX}$ as applying it to $YZ$, proving the hexagon.
For a right dual $Y^r$ the inverse on $YD$ inserts
$Y^rY$ on the right, applies $1_Y\otimes\sigma_{Y^r}\otimes1_Y$
and evaluates $YY^r$. The hexagon and naturality at the two
duality maps give the two inverse identities.
For $W\in Z(\mathcal E)$, a map $h:UW\to N$ now gives a
central map $W\to I(N)$ by the family
$(1_X\otimes h)\sigma_X^W$. The half-braiding square is
exactly the defining identity for this family, by the hexagon
of $W$. Conversely for any central $g:W\to I(N)$,
\[
 \lambda_X(g\otimes1_X)=(1_X\otimes e_N)\sigma_X(g\otimes1_X)
             =(1_X\otimes e_N g)\sigma_X^W,\qquad e_N=\lambda_{\one}.
\]
Thus the inverse is $g\mapsto e_N U(g)$. In particular $W$
embeds in $I(UW)$ by transposing $1_{UW}$.

\begin{proof}[Conclusion of Theorem~\ref{th:main}]
\emph{Full faithfulness.}
Consider a central arrow $B(X)\to B(Y)$ with free generator
$g:X\to YA$. Test the square on $F(Z)$ and evaluate on the
unit of the last $A$. Cancelling $c_{Y,Z}\otimes1_A$ by
naturality gives
\[
 (1_Y\otimes c_{Z,A}^{-1})(g\otimes1_Z)
          =(1_Y\otimes c_{A,Z})(g\otimes1_Z).
\]
Compose with $1_Y\otimes c_{Z,A}$ and bend $Y$ to the source.
The resulting $a:Y^\vee X\to A$ satisfies
$M_{A,Z}(a\otimes1_Z)=a\otimes1_Z$ for every $Z$.
Its image is therefore transparent. By Section~\ref{s:transparent}
it is a sum of vacuum lines. Connectedness gives a unique
factorization through $\eta$, so $g=f\otimes\eta$ for a unique
$f:X\to Y$. This proves full faithfulness of $B$.

\emph{Comparing dimensions.}
Every module is a summand of a free one, so $F$ is dominant.
For any dominant tensor functor between fusion categories
and its right adjoint, denoted here by $F,G$, the
Frobenius--Perron dimensions satisfy
\[
 d_{Fx}=d_x,\qquad d_{GN}=d_{G\one}d_N .
\]
Indeed $Fx\ne0$ for $x\ne0$ by the unit summand of $\bar x x$.
The first ratio on a nonzero object and its tensor
powers stays between the extreme ratios on simples. Since
the ratios take powers, they are one. For the second use
$G(Fx\otimes N)\simeq x\otimes GN$ by adjunction and rigidity.
Put $a_N=d_{GN}/d_N$ for nonzero $N$. If
$Fx\otimes N\simeq\bigoplus_D n_D D$ then
\[
         a_N=\sum_D \frac{n_D d_D}{d_xd_N}\,a_D .
\]
At either extreme over the simples, choose $x$ with $Fx$
containing a dual of $N$. The average then has a strictly
positive weight at the tensor unit. Both extrema must equal
$a_{\one}$.

Here $d_{G\one}=q$. Counting each free multiplicity by
adjunction gives
\[
 q\FPdim\F=\sum_N d_N d_{GN}
   =\sum_x d_x d_{Fx}=\mathcal D_{\mathscr M}=q^2
\]
with the sums on simples, by \eqref{eq:gauss-read}.

\emph{Essential surjectivity.}
Transpose the action $r_N:FGN\to N$ under $U\dashv I$ to get
\begin{equation}\label{uc:marked-center}
          h_N:B(GN)\longrightarrow I(N),\qquad
                       e_N U(h_N)=r_N.
\end{equation}
By full faithfulness, postcomposition with $h_N$ on arrows
out of $B(x)$ is the composite bijection
\[
 \Hom_{\mathscr M}(x,GN)\simeq\Hom_\F(Fx,N)
               \simeq\Hom_{Z(\F)}(B(x),I(N)).
\]
For clarity, the first map sends $f$ to $r_N F(f)$. We can
detect the kernel using just these domains. Let $p$ be the
orthogonal kernel projection of $U(h_N)$. Tensoring preserves
kernels, so the source half-braiding carries the kernel tensored
on one side onto the kernel tensored on the other. Since the
source half-braidings are unitary, they also carry the orthogonal
complements onto each other. Thus $p$ is an endomorphism of
$B(GN)$ in the center. Taking $x=GN$ in the bijection,
$h_Np=0$ implies $p=0$.

The underlying dimensions on the two sides of
\eqref{uc:marked-center} are $q d_N$ and $\FPdim(\F)d_N$
by \eqref{eq:ordinary-induction}. They agree, so $h_N$ is an
isomorphism. We have used unitarity only on the source.

Every ordinary central object now embeds into one in the image
of $B$. The orthogonal projection onto the embedded object
again intertwines the half-braidings, hence splits already in
$\mathscr M$. This proves
essential surjectivity with the stated orientation, giving
the center conclusion of \cite[Cor.~4.1]{DMNO} directly.

The equivalence uses unitary half-braidings and preserves
adjoints in the free coordinates and on orthogonal summands.
Every object of the ordinary center is isomorphic to one of
these unitary representatives. This last assertion concerns
isomorphism classes \cite[arXiv v3, Remark~3.1]{UCT}.
An isomorphism between unitary representatives has a central
polar unitary since its adjoint intertwines the half-braidings.
Together with $\mathscr M\simeq\C_\omega$ this proves
\eqref{p:eq:target}.
\end{proof}

The same measurement detects all local modules. A right
module $(Y,r)$ is local when $rM_{Y,A}=r$.
\begin{corollary}\label{lem:split-local}
Every local module is a finite sum of the regular module.
\end{corollary}
\begin{proof}
For the relative evaluation, take a right-linear
section $j:Y\to YA$ of $r$ for a simple local module. Bending
its output $Y$ to the source gives $f:Y^\vee Y\to A$ satisfying
\[
   m(f\otimes1_A)=f(1_{Y^\vee}\otimes r).
\]
Since $rM_{Y,A}=r$, this is invariant under precomposition
with $1_{Y^\vee}\otimes M_{Y,A}$, giving \eqref{eq:central}.
By \eqref{eq:separated}, write
$f=\sum_i m(g_i\otimes h_i)$ with $g_i:Y^\vee\to A$ and
$h_i:Y\to A$. If $\widetilde g_i:\one\to YA$ is the bent
$g_i$, then
\[
       j=\sum_i G_i h_i,\qquad
       G_i=(1_Y\otimes m)(\widetilde g_i\otimes1_A):A\to YA .
\]
Since $rj=1_Y$, at least one $rG_i$ is a nonzero module map
from $A$ to $Y$, an isomorphism by simplicity. The regular
module is local by commutativity, and locality passes to summands.
\end{proof}

\filbreak
\section{A fixed magnetic slit without a lattice period}\label{s:aper}
In the fixed-ray construction we keep the observable algebra of the entire
plane, including both sides of the slit. Group the two outgoing
edge qubits at their common base site. A square of side $k$ has
$k$ consecutive site coordinates on each axis. A buffer adds
site layers in the sup metric. We test selection on the same
ambient cones as in Theorem~\ref{th:main},
\begin{equation}
 \pi|_{\A(\Lambda^c)}\simeq\pi_0|_{\A(\Lambda^c)}
 \quad\text{for every translated ambient cone }\Lambda .
 \label{r:e:selection}
\end{equation}
\begin{theorem}\label{r:t:main}
There is a range-one commuting-projector interaction with site dimension four on \(\ZZ^2\), obtained by fixing one end of a magnetic-flux-condensing slit, with the following properties.
\begin{enumerate}
\item Its square-torus regularizations \(L=4n\ge40\) agree eventually on every fixed buffered plane chart. Each has rank-four ground projector. Equations \eqref{eq:tqo1} and \eqref{eq:tqo2} hold for every coordinate square of side at most \(L/10\) with a three-site buffer.
\item All choices of torus ground states have the same local limit, the unique frustration-free plane state, which is pure. The selected representations are the nonzero at most countable Hilbert sums of the vacuum and one inequivalent irreducible \(e\). The latter has a localized involutive automorphism in every cone.
\item The full finite-statistics fusion category is the category of finite-dimensional \(\ZZ/2\)-graded Hilbert spaces under the graded tensor product. Its Frobenius--Perron dimension is two. It has no object of dimension \(\sqrt2\) and cannot be the ordinary Drinfeld center of any fusion category. Electric strings have ordered self-exchange \(+1\) above the slit. In any localization-independent braiding agreeing with these physical exchanges, \(e\) is transparent.
\item A cone has exact Haag duality precisely when it
contains a tail of exactly one bank. The criterion with
any finite spread is \eqref{eq:slit-criterion}. In particular
for a westward cone of opening $\pi/2$ no finite spread works.
\end{enumerate}
\end{theorem}

The scale $L/10$ and the three-site buffer put the example
within the two uniform square estimates of the bulk question.
For these regulators the sharp all-position scale is $L/2$.
Through this size the normalized reduction of $P_L$ equals
$P_K/\Tr P_K$ even with no buffer. At side $L/2+1$ two
different squares separate the failures of the two tests
(Corollaries~\ref{r:c:reduction} and~\ref{r:c:sharp}).

Without homogeneity the center conclusion can fail already
at the level of fusion. Assigning a Witt class would require
a nondegenerate braiding. The physical distinction is that
removing a single flux requires reaching the slit, which
may be arbitrarily far away.
Haah observed that a gapped boundary can change the dimension
of the logical algebra seen by an annulus and thereby obstruct
a homogeneity-free deduction of modularity
\cite[Secs.~II and V]{Haah}.

Surface codes with boundaries go back to Bravyi and Kitaev
\cite{BK}. The finite slit is the magnetic version of a
Cheshire string \cite[Sec.~I and App.~A]{TC}. Zhao and Chen
discuss both versions and study endpoints and their fusion
in detail for the electric string
\cite[Secs.~2.1--2.3 and 3.1]{ZC}. For a half-plane, Wallick
obtains two simple sectors using cones along the boundary
\cite[Defs.~5.2--5.3, Prop.~8.2, Thm.~12.9]{Wal}. For the
uncut toric-code plane Naaijkens obtains four
\cite[Thm.~4.9]{Nindex}. Here the observables on both banks
remain at neighboring sites in the full plane. We can test
the uniform finite-volume conditions and determine all
representations passing \eqref{r:e:selection} in the limit.

\subsection{One boundary vertex and two sign classes}\label{r:s:model}

Put $m=L/2$ on $T_L$. Index a face by its lower left site.
Delete the faces $(i,0)$ for $0\le i<m$ and the vertical
edges based at $(i,0)$ for $1\le i<m$ from the active lattice.
The horizontal banks at heights zero and one, the vertical
cap edges at $0,m$ and all vertices remain.

Keep every qubit. The commuting involutions are
\[
  A_v=\prod_{e\ni v,\ e\ \mathrm{active}}X_e,\qquad
  B_f=\prod_{e\in\partial f}Z_e\quad(f\ \mathrm{surviving}),
       \qquad Z_q\quad(q\ \mathrm{inactive}).
\]
For each involution $s$ impose $(1+s)/2$. Stars and surviving
faces have zero or two edges in common, and the pins act on
separate factors. Each check has site diameter at most one.
An unpinned site meets at most three stars and three faces.
A pinned site meets two stars, one face and its pin.

On the plane delete faces for $i\ge0$ and vertical edges for
$i\ge1$. The cap at $0$ stays fixed. The omitted row has a
unique finite endpoint, so the interaction has no nonzero
translation period. In centered charts the second cap and the
periodic seams escape every fixed square and its buffer.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.60cm,y=.53cm,>=Stealth,font=\small]
\fill[orange!14] (0,0) rectangle (7,1);
\foreach \i in {-3,-2,...,7}{\draw[gray!55] (\i,-2)--(\i,0) (\i,1)--(\i,3);}
\foreach \i in {-3,-2,-1,0}{\draw[gray!55] (\i,0)--(\i,1);}
\foreach \j in {-2,-1,0,1,2,3}{\draw[gray!55] (-3,\j)--(7,\j);}
\draw[orange!75!black,very thick] (7,0)--(0,0)--(0,1)--(7,1);
\foreach \x in {1,2,3,4,5,6}{\draw[orange!80!black,dotted] (\x,.11)--(\x,.89);}
\draw[blue!65!black,very thick,->] (-1.5,2.5)--(.5,2.5)--(.5,.68);
\fill[blue!65!black] (-1.5,2.5) circle (2pt);
\node[above=2.2pt,inner sep=1.2pt,fill=white,text=linkblue] at (-1.5,2.5) {flux};
\draw[teal!65!black,very thick,->] (2,-1)--(4,-1)--(4,-2)--(6.7,-2);
\fill[teal!65!black] (2,-1) circle (2pt);
\node[below=2.5pt,inner sep=1.2pt,fill=white,text=sea] at (2,-1) {\(e\)};
\node[anchor=west,rust] at (7.12,.52) {slit to infinity};
\end{tikzpicture}
\caption{The active banks meet at the fixed left cap. An \(X\)-string on dual edges can leave one magnetic flux by ending at a bank. An electric \(Z\)-string follows active edges and must end at vertices or run to infinity. Dotted edges carry pinned qubits.}\label{r:f:slit}
\end{figure}

A \emph{syndrome} is a set of checks with sign \(-1\). We compute how a finite Pauli changes it, in finite and infinite volume at once. Let \(G\) be the graph of active edges. In the full dual grid contract all the missing faces to a single vertex \(*\) and discard the joins between consecutive missing faces. Call the resulting graph \(G^*\). Both graphs are connected. The horizontal rows of \(G\) are joined along an intact column. In \(G^*\) the contracted row was connected in the full dual graph, and every discarded join became a loop. Each active edge has one dual edge, including the edges incident to the banks or caps.

In a connected graph the boundaries of finite $\FF$-chains
are exactly the finite even sets of vertices. Pair the vertices
and join each pair by a path. If one vertex is ignored, an
odd set can be completed by adding that vertex. Thus, writing
$Z(c)$ and $X(c^*)$ for Paulis on active chains, we have
\[
 \begin{array}{c|c|c}
  \text{operation} & \text{signs changed} & \text{possible changes}\\ \hline
  Z(c)   & \text{stars in }\partial_G c & \text{finite, even}\\
  X(c^*) & \text{faces in }\partial_{G^*}c^*\setminus\{*\}
                                            & \text{any finite set}\\
  X_q    & \text{pin at }q & \text{independent at each pin}.
 \end{array}
\]
A single flux can therefore be removed by a finite string to
$*$. A single electric charge cannot be removed by any finite
Pauli.

On the torus \(V=L^2\), \(E=2L^2-(m-1)\), \(F=L^2-m\) and there are \(m-1\) pins. The product of all stars is the identity, so every joint eigenspace has even star parity. The preceding calculation permutes all \(2^{V-1+F+m-1}\) allowed sign patterns transitively by unitaries. Commutativity gives at least one nonzero eigenspace, hence all are nonzero with the same dimension. Dividing the full dimension \(2^{2L^2}\) by their number gives ground dimension four. Equivalently, the star and face incidence ranks on the active edges are \(V-1\) and \(F\), so its first homology has dimension \(E-(V-1)-F=2\). Bridgeman \emph{et al.} also exhibit a four-dimensional
ground space for two adjacent missing-qubit defects on a
torus \cite[Fig.~1(b) and accompanying text]{BHOW}.

\subsection{Two tests on a rectangle}\label{r:s:local}

The two square conditions can be read on the same local Pauli
space. Modulo phases, let $V_K$ denote the supported Paulis,
$S$ the global stabilizer group and $S_D$ the subgroup generated
by involutions wholly in $D$. Orthogonality denotes Pauli
commutation. For $K\subseteq D$ compare
\begin{equation}\label{eq:local-stabilizers}
       S_D\cap V_K\ \subseteq\ S\cap V_K\ \subseteq\ S^\perp\cap V_K .
\end{equation}
Ground-space existence fixes the phase of each stabilizer label.
For a realized sign character $\chi$ the normalized code density on
any finite set $F$ of sites is
\begin{equation}\label{eq:signed-density}
 \rho_{\chi,F}=4^{-|F|}\sum_{s\in S:\,\mathrm{supp}(s)\subseteq F}
                         \chi(s)\,s|_F .
\end{equation}
Indeed the signed group average gives the character projector,
and partial trace retains precisely the terms supported in $F$.
An open code uses $S_D$ in this sum. A group of $k$ independent
signs on $F$ fixes $2^{2|F|-k}$ dimensions. Thus equality in the
first inclusion of \eqref{eq:local-stabilizers} is support
consistency, and codimension $d$ gives global support of
relative rank $2^{-d}$ in the local support. A Pauli outside
$S^\perp$ compresses to zero. In
$S^\perp$ it acts unitarily on the signed code, with trace zero
unless its label belongs to $S$. Thus equality in the second
inclusion is equivalent to scalar compression, in which case
every vector state on the code reads \eqref{eq:signed-density}. For a footprint with
gaps, a product supported in $F$ may use checks outside $F$.

Let $K=I\times J$ for nonempty proper cyclic intervals $I,J$.
Lift each to a list of consecutive integers, even across the seam.
With $i_0$ the first entry of $I$, form the column list
\[
 Q=
 \begin{cases}
  (i_0-1,I)& 0\in J,\\
  I&0\notin J,\ 1\in J,\\
  \varnothing&\text{otherwise}.
 \end{cases}
\]
Coordinates are read modulo $L$. In the dual lattice an edge
based at $(x,y)$ runs from that face either west or south.
Thus row zero can supply a missing endpoint at column $x-1$
as well as at $x$, which explains the extra column at the
west end. Row one can reach row zero only at $x$.
Mark the entries of $Q$ equal to $0,\ldots,m-1$ modulo $L$.
Count runs in this ordered list \emph{without} joining its ends.
There are at most two.

\begin{lemma}[Which local test fails]\label{r:l:local}
For $K\subseteq D\subsetneq T_L$ the two inclusions in
\eqref{eq:local-stabilizers} have the following codimensions
over $\FF$.
\begin{enumerate}[(i)]
\item The first has codimension one if $I$ contains $[0,m]$
and $J$ contains $0,1$. Otherwise it is an equality.
\item The second has codimension one if $Q$ has two marked
runs. Otherwise it is an equality.
\end{enumerate}
For every square of side at most $m$, every commuting Pauli
is therefore a product, up to phase, of checks' involutions
wholly supported in that square.
\end{lemma}
\begin{proof}
First restore all edges and faces of the uncut lattice.
In either the primal or dual graph the edges based in $K$
give the rectangular grid and leaves. Indeed the primal edges
point east and north and the dual ones west and south. Delete
the leaves. The binary cycle dimension of the remaining grid
is $(|I|-1)(|J|-1)$ by edges minus vertices plus one. Its
elementary squares are independent by reading successive
horizontal rows. Thus every cycle is a sum of wholly supported
face boundaries or, on the dual side, stars.

A commuting Pauli uses only pin factors on the inactive edges.
Its active $Z$-chain is a cycle also in the uncut lattice.
Express it in the full face boundaries inside $K$ and give
every other face coefficient zero. Along each deleted vertical
edge the two coefficients must agree. Thus the $m$ missing
faces have a single common coefficient. It can be one precisely
when all $m$ boundaries fit, the condition in (i). The extra
product is the loop around the slit. It is a global stabilizer,
the product of all surviving faces. This expression in surviving
faces is unique by the independence of their signs. Every site
meets some surviving face, so a proper $D$ misses at least one
of these generators. Stars and pins cannot change the active
$Z$-component.

On the uncontracted dual lattice the active $X$-chain has
boundary only at missing faces, in even total number. All these
ends occur among the marked entries of $Q$ by the base convention.
Pairing consecutive ends within a run reduces to pairing adjacent
marked entries $x-1,x$, by summing the intervening steps.
If $0\in J$, add the deleted join, which disappears on
restriction to active edges. If $0\notin J$, we must have
$1\in J$ and both columns in $I$. Use the three active
edges of the star at $(x,1)$. The missing fourth edge is
the deleted join, so the active star lies in $K$ and
changes just these two ends. Thus even parity on each
run reduces to an uncut
dual cycle in $K$. Its full stars restrict to active stars
in $K$.

If there are two runs, the list crosses the intact stretch
from $m-1$ through $m$ to $2m\equiv0$. An odd pair is realized
by the horizontal dual path from $m-1$ to $2m$ in row zero
when $0\in J$. Otherwise use row one and the two steps down
at the ends. All its edge bases belong to $K$. This $X$-word
anticommutes with the intact vertical $Z$-circle at $m$, so
cannot be a stabilizer. Adding it to any other chain with odd
parity on each run leaves even parities, already treated above.
This proves (ii) and shows that the $X$-component contributes
no defect in (i). Two runs would require at least the $m+2$
entries $m-1,\ldots,2m$ in the lifted list. For a square of
side at most $m$ we have $|Q|\le m+1$ and $|I|\le m$, excluding
both exceptions.
\end{proof}

\begin{corollary}\label{r:c:reduction}
For every square $K$ of side at most $m$ and every $K\subseteq D\subseteq T_L$,
\[
 \frac{\Tr_{D\setminus K}P_D}{\Tr P_D}
 =\frac{P_K}{\Tr P_K}
 =\frac{\Tr_{T_L\setminus K}P_L}{\Tr P_L}.
\]
The standard buffer of three sites and the zero-buffer assertion both follow.
\end{corollary}
\begin{proof}
Lemma~\ref{r:l:local} with $D=K$ gives equality in both inclusions
of \eqref{eq:local-stabilizers}. This persists for all $D$ since $S_K\subseteq S_D\subseteq S$.
Equality in the first inclusion gives identical normalized group sums
for all three reductions. Equality in the second inclusion gives \eqref{eq:tqo1}.
\end{proof}

\begin{corollary}\label{r:c:sharp}
At side \(m+1\), uniform local indistinguishability fails. The support condition also fails at this side, even with the prescribed three-site buffer. Each witness satisfies the other condition.
\end{corollary}
\begin{proof}
At $K=[m,2m]\times[0,m]$ modulo $2m$, the two marked runs
are the singletons $m-1$ and $2m$. The $X$-arc crosses both
caps and acts nonscalarly. The lower bank is incomplete in this
square, so even the unbuffered supports agree.

At $K=[0,m]\times[0,m]$ there is only one marked run, giving
scalar compression. Now the full $Z$-loop around the slit is
present. The global support has relative rank $1/2$ in the
local support even with three extra layers, since the enlarged
square is still proper. See Figure~\ref{r:f:sharp}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.83cm,y=.53cm,>=Stealth,font=\small]
\fill[orange!14] (0,0) rectangle (4,1);
\fill[orange!14] (8,0) rectangle (8.75,1);
\foreach \i in {4,5,6,7,8}{\draw[gray!50] (\i,0)--(\i,1);}
\foreach \j in {0,1}{\draw[gray!50] (4,\j)--(8,\j);}
\foreach \i in {1,2,3}{\draw[orange!75!black,dotted] (\i,.08)--(\i,.92);}
\draw[orange!80!black,line width=1.5pt] (0,0) rectangle (4,1);
\draw[orange!80!black,line width=1.5pt] (8.75,0)--(8,0)--(8,1)--(8.75,1);
\draw[teal!70!black,line width=1.5pt,densely dashed] (3.5,.5)--(8.5,.5);
\foreach \i in {3.5,8.5}{\fill[teal!70!black] (\i,.5) circle (2.2pt);}
\node[below] at (0,-.06) {\(0\)};
\node[below] at (4,-.06) {\(m\)};
\node[below] at (8,-.06) {\(2m\equiv0\)};
\node[above,orange!80!black] at (1.9,1.08) {primal \(Z\)-loop};
\node[above,teal!70!black] at (6.22,1.08) {dual \(X\)-arc};
\end{tikzpicture}
\caption{One lifted period of the slit row, drawn schematically. The retained cap at \(2m\) repeats the cap at zero. The solid loop encloses the entire slit. The dashed arc crosses both caps by going the other way around the torus. Each fits in a square with \(m+1\) sites per side. The intact vertical circle at column \(m\) detects the arc by a single crossing.}\label{r:f:sharp}
\end{figure}

\subsection{Syndrome multiplicities in the plane}\label{r:s:reps}

On a plane square $K$ the dephasing of \eqref{eq:pinch} maps
$\A(K)$ onto the algebra of stabilizers generated wholly in $K$.
Indeed a Pauli anticommuting with a touching check averages to
zero. Lemma~\ref{r:l:local} in a matching torus chart identifies
every survivor with a phased product of these checks. A one-range
collar contains all the tests.

For any plane signs $r$, including infinitely many negative ones,
prescribe them in growing centered torus windows and complete
the star parity at one unassigned exterior star.
Section~\ref{r:s:model} gives true eigenspaces, so $r$ determines
a consistent character $\chi_r$ on every such local group.
By \eqref{eq:signed-density} every matching regulator state has
the same reduction on $K$. On the exact space $M_r$ of any plane
representation, dephasing gives the compression
\[
       P_{M_r}\pi(a)|_{M_r}
         =\chi_r(\mathscr P(a))\,1_{M_r}
         =\operatorname{Tr}(\rho_{\chi_r,K}a)\,1_{M_r},
                        \qquad a\in\A(K).
\]
The compatible regulator readings therefore define the unique
state $\omega_r$ with these signs, including the limit of every
choice of torus ground states at positive signs. Write
$(\pi_r,\HH_r,\Omega_r)$ for its cyclic triple.

A finite Pauli sends
$M_r$ unitarily onto the space with its changed signs. The cyclic
span of $M_r$ is precisely the orthogonal sum of these translates.
Thus \eqref{eq:cyclic-columns} identifies the whole orbit with
$\pi_r\otimes1_{M_r}$. Projecting the dense local vectors in the state
representation gives just its reference line $\CC\Omega_r$.
An intertwiner preserves the exact reference, so all arrows on
this orbit are precisely the identity on the cyclic factor
times arbitrary bounded maps of multiplicities. In particular
the state is pure also with infinitely many negative signs.

For every reached $s$ choose one finite Pauli $U_s$ taking $r$
to $s$, with $U_r=1$. For local Pauli $P$ the operator
$U_{Ps}^* P U_s$ preserves all signs, so it has an actual
stabilizer phase $\lambda_r(P,s)$ on $M_r$. Thus the physical
action in these coordinates is
\begin{equation}\label{r:e:phase}
  \pi(P)\,\pi(U_s)\xi=\lambda_r(P,s)\,\pi(U_{Ps})\xi ,
        \qquad \xi\in M_r .
\end{equation}
Write $\omega_+$ and $(\pi_0,\HH_0,\Omega_0)$ for the all-positive state and its vacuum triple.
For an
active simple edge ray $\gamma$ from $v$ to infinity put
\[
 \alpha_\gamma(O)=\lim_N Z(\gamma_{[0,N]})\,O\,Z(\gamma_{[0,N]}).
\]
The conjugation is eventually constant on each local matrix and gives
an involutive automorphism. The state $\omega_+\circ\alpha_\gamma$
has just the negative star at $v$. Uniqueness identifies the states of
all rays from $v$. A finite $Z$-path changes their starting vertex by
inner conjugation. The cyclic triple
$(\pi_0\alpha_\gamma,\HH_0,\Omega_0)$ realizes their irreducible
class $e$.
Vrana and Farkas describe the equivalence and localization of string
states homologically \cite[Props.~8.2 and 8.7]{VF}. In any cone of
\eqref{r:e:selection} choose an interior direction with nonzero
vertical component. A staircase starting sufficiently far along it
stays on one side of the slit with all its edge bases in the cone.
Its string fixes the exterior, proving selection for $e$.

\begin{lemma}\label{r:l:sum}
Take $r_0=\varnothing$ and $r_1=\{A_v\}$, with cyclic triples
$(\pi_a,\HH_a,\Omega_a)$ given by the vacuum and the string. They are
inequivalent. In a selected $\pi$, let $M_a$ be its exact space at
$r_a$. These spaces are separable and either may vanish. In the
coordinates of \eqref{r:e:phase} one has
\begin{equation}\label{r:e:sum}
  \pi\simeq\bigoplus_{a=0,1}\pi_a\otimes1_{M_a},\qquad
  \Hom(\pi,\pi')=\bigoplus_{a=0,1}1_{\HH_a}\otimes B(M_a,M'_a).
\end{equation}
\end{lemma}
\begin{proof}
By the graph boundaries of Section~\ref{r:s:model} the finite
syndromes form precisely two orbits, distinguished by star parity.
This separates the two cyclic representations. The
\hyperref[pr:tails]{two-exterior argument} uses only finite range and
the exterior equivalences. Resolving the finitely many omitted signs
shows that the finite-syndrome spaces span densely in every
selected representation. The two orbit actions therefore exhaust
$\pi$, with the reference lines of $\pi_a$ replaced by $M_a$.
One exterior equivalence gives separability. In particular, for all
local $p,q$ and $\xi,\eta\in M_a$, \eqref{eq:cyclic-columns} gives the
stabilizer Gram formula
\begin{equation}\label{r:e:gram}
 \langle\pi(p)\xi,\pi(q)\eta\rangle
  =\langle\pi_a(p)\Omega_a,\pi_a(q)\Omega_a\rangle
       \langle\xi,\eta\rangle .
\end{equation}
\end{proof}

\begin{lemma}\label{r:l:amplification}
Every nonempty finite or countable sum in \eqref{r:e:sum} satisfies \eqref{r:e:selection}. Its multiplicities can be realized by isometries in any specified cone algebra.
\end{lemma}
\begin{proof}
Every cone contains infinitely many separated ordinary surviving faces
on one side of the slit, along a staircase strictly inside the cone.
Their satisfied plaquette checks are identical proper projections on
equal finite footprints. The \hyperref[pr:spare]{subcone matrix units} of Section~\ref{ss:returnedbraid}
therefore give isometries $s_i$ in this cone with
$s_i^*s_j=\delta_{ij}1$ and $\sum_i s_i s_i^*=1$ strongly.
Since each simple can be realized in this cone, its restriction to the
exterior agrees with the vacuum there. The isometries then identify
the direct sum of these exterior representations with the single
vacuum exterior, for each cone separately.
\end{proof}

\subsection{Which cones admit Haag duality}\label{r:s:duality}
Write $\mathcal R$ for the weak algebras of the slit vacuum.
A region contains a \emph{tail} of a bank if it contains
$(x,j)$ for all sufficiently large $x$, with $j=0$ or $1$.
For a straight cone let $b(C)\in\{0,1,2\}$ count these tails.
Membership is eventually constant on each bank.

\begin{proposition}\label{pr:slitduality}
For every translated straight cone $C$ and $s\ge0$,
\begin{equation}\label{eq:slit-criterion}
 \mathcal R(C^c)'\subseteq\mathcal R(C[s])
       \quad\Longleftrightarrow\quad b(C)\le1\le b(C[s]).
\end{equation}
Thus exact duality holds precisely for $b(C)=1$.
If no finite spread works, a single unitary witnesses the
failure for all finite $s$.
\end{proposition}

\begin{proof}
\emph{One bank on each side.}
Suppose $b(C)=1$. For $D=C,C^c$ form the two graphs using
only active bonds based in $D$, keeping all vertices and
using the same contracted vertex $*$ on the dual side.
We need just two facts. The primal graph has at most one
infinite component. Every infinite dual component contains $*$.

Indeed a side of the angular sector must point due east.
All sufficiently distant lattice sites in $D$ can be joined
in $D$ by lattice paths staying outside any prescribed fixed
disk. To see this, first take a few coordinate steps inward
near a bounding ray, choosing a direction with inward normal
component at least $1/\sqrt2$. Away from a large disk only one of two nonparallel
lines can need this adjustment. For a reflex angle use
either half-plane containing the point, and for a straight
angle use the single half-plane. Now join the points in the
sector inset by four units, using radial and circular arcs
about its shifted apex. Round to a nearest-neighbor path,
staying within two units. The original points can be taken
far enough to absorb all these fixed margins.

On these paths no missing vertical bond is needed, since
far to the east only one bank belongs to $D$. The same
paths of base coordinates on the dual grid still connect after identification
of the missing faces. Deleted joins there have identical
endpoints. Each active bond in either graph has an endpoint
at its base coordinate, with the dual contraction understood.
The distant dual sites meet $*$, directly at the lower bank
or by crossing an upper bank bond. This proves the two facts.

For $U\in\mathcal R(D^c)'$ consider a syndrome occurring
in $U\Omega_0$. On each finite primal component it has even
star parity. Indeed the product of those stars is supported
in $D^c$, because every bond based in $D$ cancels. The
same argument gives even face parity on every finite dual
component missing $*$. By total even star parity the one
possible infinite primal component has even parity too.
We can therefore realize this syndrome by a \emph{finite}
Pauli in $D$, pairing within components and sending any
unpaired flux to $*$. Failed pins are changed on their
own sites.

Consequently for $U\in\mathcal R(C^c)'$, $V\in\mathcal R(C)'$
the two vectors have orthogonal syndrome expansions
\[
       U\Omega_0=\sum_a u_a P_a\Omega_0,\qquad
       V\Omega_0=\sum_b v_b Q_b\Omega_0
\]
using Paulis based in $C,C^c$ respectively. Let $E_r$ be the
projection onto one vacuum syndrome $r$. Applying $U$ to the
second expansion and commuting through $Q_b$ gives
\[
 E_r UV\Omega_0
       =\sum_{a+b=r}u_a v_b Q_b P_a\Omega_0,\qquad
 \sum_a|u_a v_{r+a}|\le\|U\Omega_0\|\,\|V\Omega_0\|,
\]
where missing coefficients are set to zero. Absolute convergence
is used only at fixed $r$. Reversing $U,V$ gives the same vector
because the two Paulis commute. The syndrome projections sum
strongly to one in this vacuum. Replacing $U,V$ by $Ux,Vy$ for
local $x,y$ in $C,C^c$ respectively proves $[U,V]xy\Omega_0=0$.
Density gives exact duality.

If $b(C)\le1\le b(C[s])$, some $C[t]$, $0\le t\le s$,
contains exactly one tail. Indeed only an eastward bounding
ray can change the count. Its line moves continuously past
the two distinct heights. This also works with either
boundary convention. By exact duality on $C[t]$,
\[
       \mathcal R(C^c)'\subseteq\mathcal R(C[t]^c)'
         =\mathcal R(C[t])\subseteq\mathcal R(C[s]).
\]

\emph{Both banks on one side.}
If the criterion fails, one of $C,C[s]^c$ contains both
tails. In it start two eastward $Z$-rays at $(M,0),(M,1)$,
$M>2$, with joint automorphism $\gamma$. In the other region
take an infinite dual $X$-ray starting at a face $f$, with
automorphism $\beta$. Choose an interior direction with
nonzero vertical component. Start sufficiently far out
that all its bond bases lie in this region, entirely above
row one or entirely below row zero.

Let $Q$ join the two electric starts through the cap along
the banks. Let $P$ go from $f$ horizontally on the dual
grid to column one and then vertically to $*$. They are
finite words with the same respective sign changes as
$\gamma,\beta$. Uniqueness at fixed signs gives
$\omega_Q=\omega_+\circ\gamma$ and
$\omega_P=\omega_+\circ\beta$, writing $\omega_Q,\omega_P$
for the states of $Q\Omega_0,P\Omega_0$. As both automorphisms
are involutions, the following maps preserve inner products.
Their ranges are dense by cyclicity, giving unitaries
\[
      V a\Omega_0=\gamma(a)Q\Omega_0,\qquad
      U a\Omega_0=\beta(a)P\Omega_0 .
\]
Each commutes with the spins outside its infinite rays.
The rays miss the opposite finite words, but $P$ crosses
$Q$ once at a bank (Figure~\ref{fig:bank-obstruction}). Hence
\[
       UV\Omega_0=QP\Omega_0=-PQ\Omega_0=-VU\Omega_0 .
\]
If $b(C)=2$ then $V\in\mathcal R(C^c)'$ and
$U\in\mathcal R(C[s])'$. If $b(C[s])=0$ the roles are
reversed. In either case the proposed inclusion would force
commutation. In the first case the electric rays can be fixed
for every $s$. When $b(C[s])=0$ for all finite $s$, fix the
dual ray in $C$ once and move only the electric rays.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.77cm,y=.67cm,>=Stealth,font=\small]
 \fill[orange!12] (0,0)rectangle(11,1);
 \foreach \i in {-2,-1,0,1,...,10}{
  \draw[gray!48] (\i,1)--(\i,4) (\i,-.67)--(\i,0);}
 \foreach \j in {0,1,...,4}{\draw[gray!48](-2.75,\j)--(11,\j);}
 \foreach \i in {-2,-1,0}{\draw[gray!48](\i,0)--(\i,1);}
 \draw[sea,line width=1.35pt] (6,0)--(0,0)--(0,1)--(6,1);
 \draw[rust,line width=1.2pt,preaction={draw=white,line width=3pt}]
   (-1.5,3.5)--(1.5,3.5)--(1.5,.5);
 \fill[rust](-1.5,3.5)circle(2.2pt) (1.5,.5)circle(2.1pt);
 \node[above,rust] at (-1.5,3.5){$f$};
 \node[right,rust] at (1.5,.52){$*$};
 \node[right,rust] at (1.52,2.54){$P$};
 \node[above,sea] at (4.5,1.03){$Q$};
 \draw[rust,very thick,dashed,->](-1.5,3.5)--(-3.85,3.5);
 \node[left,rust]at (-3.85,3.5){$\beta$};
 \foreach \j in {0,1}{
  \fill[sea](6,\j)circle(2.4pt);
  \draw[sea,very thick,dashed,->](6,\j)--(10.85,\j);}
 \node at (6,.51){$M$};
 \node[sea] at (10.04,.51){$\gamma$};
\end{tikzpicture}
\caption{A test for failure of cone duality. The dashed
rays can be chosen in the two specified regions. The solid
finite replacements need no support restriction. They
cross on the upper bank once. The lower side gives the
reflected test.}\label{fig:bank-obstruction}
\end{figure}
\subsection{One quadrant for physical fusion}\label{r:s:physical}
All the selected representations can be localized in
$B=\{(x,y):x\ge1,\ y\ge1\}$. This quadrant contains the
upper tail only. Thus $\mathcal R(B^c)'=\mathcal R(B)$.
Compare \cite[Theorem~10.1]{Wal} for cones along an actual
boundary. Here the exterior includes the entire other bank
and the spins across the cap.

A selected representative fixing the exterior of $B$ extends
normally on $\mathcal R(B)$ by selection in a disjoint cone.
It maps this algebra into itself by Proposition~\ref{pr:slitduality}.
Every bounded arrow between two such representatives belongs
to the same algebra. Compose the extensions there, acting by
the identity on exterior spins, and use the arrow formula of
Section~\ref{ss:returnedbraid}. The actions define a representation
on the full spin algebra by the finite tensor products.

Choose $\alpha_0=\id$ and $\alpha_1=\alpha_\gamma$ with
the ray in $B$. Then $\alpha_a\alpha_b=\alpha_{a+b}$ exactly.
The full arrows are scalar on each simple and vanish between
them. For sums use Lemma~\ref{r:l:amplification} and the
\hyperref[pr:sums]{sum formula}. Products are the corresponding
sums of simple products, hence are selected. This also proves
closure and independence under arbitrary changes of representatives
in $B$, by tensoring the changing unitaries. In particular one
may use disjoint cones there. Two disjoint electric strings give
two negative stars and the even class, as expected.
The identity solves both snakes for $\alpha_1$. Finite sums
have conjugates by summing the simple solutions.

The \hyperref[pr:cutoff]{two-snake bound} of Section~\ref{ss:returnedbraid} depends only
on the simple unit and full bounded endomorphism projections. Every
infinite multiplicity in \eqref{r:e:sum} admits arbitrarily many
orthogonal nonzero such projections. The simple conjugacies above therefore leave precisely the
finite sums.

To compute the physical exchange, use two staircase rays
$\gamma,\gamma'$ bounding a wedge of surviving faces with a
bottom path $b$. For instance at row $Y+j$, $j\ge0$, take
the faces with $2+j\le x<2+d+2j$. For large $Y,d$ the rays
lie in disjoint cones with disjoint angular closures within
$B$. Write $\mathcal W$ for these faces. In the vacuum representation put
\begin{equation}
 W=\pi_0 Z(b)\prod_{f\in\mathcal W}\pi_0(B_f)
\ \in\ \mathcal R(B) . \label{r:e:wedge}
\end{equation}
This is the \(Z\)-string specialization of the locally finite filling transporter of Vrana--Farkas \cite[Fig.~9 and Prop.~9.1]{VF}. On a vacuum orbit vector $\pi_0(P)\Omega_0$ for a finite Pauli
$P$, the face product in a finite approximant is eventually the
sign of the finitely many negative faces in the wedge.
These vectors span densely. The commuting self-adjoint unitaries
therefore converge strongly with their adjoints along every
exhaustion, to a unitary in the indicated cone. For each fixed
edge only its incident faces enter the eventual boundary of
the product. The factor $\pi_0 Z(b)$ cancels the bottom path,
so conjugation by $W$ on every local Pauli is
$\pi_0(\alpha_{\gamma'}\alpha_\gamma(P))$. Thus $W$ intertwines
the two physical localizations.

The normal extension of $\alpha_\gamma$ to $\mathcal R(B)$
fixes every finite approximant in \eqref{r:e:wedge}, since all
are of $Z$ type. Hence it fixes $W$. The ordered exchange is
\[
               W^*\widehat\alpha_\gamma(W)=1
\]
as in the transport formula before \cite[Lemma~4.8]{Naa}.
Interchange the rays and use $W^*$ for the opposite order,
again obtaining one. In any localization-independent physical
braiding these exchanges give trivial self-exchange and, by
additivity and the unit law, trivial monodromy of $e$ with
every finite object. In fact the hexagon of any abstract
braiding on this strict two-simple skeleton already forces
$c_{e,e}^2=c_{e,e^2}=1$. The physical calculation determines
the sign of $c_{e,e}$ itself.

\paragraph{The distance obstruction.}
Finally, the sites nearest across a bank need not be close in the active graph. Any active path from \((N,0)\) to \((N,1)\), \(N\ge1\), must visit a column \(x\le0\). Its shortest possible length is \(2N+1\), attained by going along the two banks through the cap. A finite Pauli flipping just those two stars must contain such a path in its \(Z\)-component. In the dual graph one isolated flux at \(f\) requires a finite chain with odd endpoints \(f,*\), hence a path from \(f\) to a bank or cap. In particular its support diameter is at least the lattice distance from the face to the slit minus two sites for the endpoint convention. A local operator with a nonzero matrix element between two prescribed exact syndromes has a Pauli component with that sign difference. These distance bounds hold for arbitrary local operations with such a matrix element, although each single flux belongs to the vacuum sector.

\paragraph{The obstruction at the level of fusion.}
Every finite object has integral Frobenius--Perron dimension and the
total dimension is $1^2+1^2=2$. In particular there is no object of
dimension $\sqrt{2}$ that could be a Lagrangian algebra.
Suppose this were the ordinary center of a fusion category
$\mathcal E$ over $\CC$. Use the ordinary adjunction
$U\dashv I$ of \eqref{eq:ordinary-induction}, which did not
use translation symmetry. For a central simple $z$, invertibility
makes $Uz$ invertible, so
\[
 [I(\one):z]=\dim\Hom_{\mathcal E}(Uz,\one)\le1,\qquad
 \sum_i\FPdim(i)^2=\FPdim(UI(\one))\le2.
\]
If $\mathcal E$ is nontrivial, equality is forced since every
simple has dimension at least one. Both central simples then
occur in $I(\one)$ and both forget to $\one$. This is impossible
since each simple $i$ is a summand of $UI(i)$, from the unit
term of \eqref{eq:ordinary-induction}. The trivial category
has only the trivial center. This proves the fusion obstruction
in Theorem~\ref{r:t:main} without requiring a choice of braiding
on a general nonperiodic model.

\paragraph{Why a finite exterior correction can coexist with odd parity.}
On the plane a product of the stars in a growing box reads
the enclosed star parity. Its support eventually misses any
fixed finite correction. Now fix one cone and
put the start $v'$ of a new electric ray far enough inside it
that the whole remaining ray stays inside. Join the original
endpoint $v$ to $v'$ by a finite path $\delta$ in the active
graph. The odd state at $v$ is the state at $v'$ conjugated
by $Z(\delta)$, by uniqueness for those signs. On the exterior
the latter odd state before conjugation agrees with the vacuum,
and $Z(\delta)$ preserves the support of each matrix under
conjugation. Thus on this entire exterior the reference at
$v$ is the vacuum conjugated by that one finite string.
The correction can depend on the cone. It cannot erase the
global odd parity.

\section*{Declaration of generative AI use}
The author directed the research. Generative AI contributed to the
development of the mathematical arguments and the preparation of
the manuscript.

\phantomsection

\end{document}